\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=23mm]{geometry}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{inkblue}{RGB}{24,64,112}
\definecolor{teal}{RGB}{0,107,103}
\definecolor{rust}{RGB}{164,67,26}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A proof of the Bollobás–Eldridge–Catlin conjecture},
  pdfsubject={Graph packing and stability},bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\I}{\mathcal I}
\newcommand{\C}{\mathcal C}
\newcommand{\parhead}[1]{\par\needspace{3\baselineskip}\medskip\noindent\textbf{#1}\enspace}
\title[A proof of the Bollob\'as--Eldridge--Catlin conjecture]{A proof of the Bollob\'as--Eldridge--Catlin conjecture}
\author{Dong Yeap Kang}
\author{Jaehoon Kim}
\thanks{J.~Kim and D.~Y.~Kang are supported by the National Research Foundation of Korea (NRF) grant funded by the Korea government (MSIT) No. RS-2023-00210430.}
\date{December 2026}

\begin{document}
\raggedbottom

\begin{abstract}
Bollob\'as and Eldridge (1978) and, independently, Catlin (1976) conjectured that two graphs $H$ and $F$ on $n$ vertices \emph{pack}, that is, have edge-disjoint copies on the same set of $n$ vertices, whenever
\[
   (\Delta(H)+1)(\Delta(F)+1)\le n+1.
\]
This bound would be best possible, since disjoint unions of cliques give counterexamples of arbitrarily large order if $n+1$ is replaced by $n+2$. We prove the conjecture for all sufficiently large~$n$.

Along the way, we prove the following stability result. Suppose that $\Delta(H)\Delta(F)\le n$ and that $H$ and $F$ do not pack. Then, as $\min\{\Delta(H),\Delta(F)\}\to\infty$, we have $\Delta(H)\Delta(F)={(1-o(1))}n$. Moreover, all but $o(n)$ vertices of one of the two graphs, say $H$, have a neighborhood spanning ${(1-o(1))}\Delta(H)^2/2$ edges, and at least one vertex of $F$ has a neighborhood spanning ${(1-o(1))}\Delta(F)^2/2$ edges.

We also answer a question of Kim and Liu. They proved that for every $0<\eps<1$ there is an integer $d_0$ such that, for every $n$, two graphs $H$ and $F$ on $n$ vertices pack whenever $\Delta(H),\Delta(F)\ge d_0$ and $\Delta(H)\Delta(F)\le(1-\eps)n$, and they asked whether one can take $d_0=O(1/\eps)$. We determine the least such $d_0$ for all sufficiently small $\eps$ and show that it is $2/\eps+O(1)$ as $\eps\to0$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents

\section{Introduction}\label{sec:intro}

Two finite simple graphs $H$ and $F$ of order $n$ \emph{pack} if they have edge-disjoint copies on the same set of $n$ vertices. Equivalently, $H$ embeds in the complement $\overline F$ of $F$. We call a bijection $\pi\colon V(H)\to V(F)$ a \emph{packing} if $\pi(x)\pi(y)\notin E(F)$ whenever $xy\in E(H)$. A \emph{partial packing} is an injection from a subset of $V(H)$ into $V(F)$ with this property for the edges with both ends in its domain.

Bollob\'as and Eldridge~\cite{BE78} and independently Catlin~\cite{Cat76} conjectured that the following bound suffices for every $n$. We prove it for all sufficiently large $n$.

\begin{theorem}\label{thm:main}
There exists a positive integer $n_0$ such that any two graphs $H$ and $F$ on $n\ge n_0$ vertices pack if
\[
                     (\Delta(H)+1)(\Delta(F)+1)\le n+1.
\]
\end{theorem}

Let $d=\min\{\Delta(H),\Delta(F)\}$ and $b=\max\{\Delta(H),\Delta(F)\}$. The following \emph{clique example} shows that the bound $n+1$ cannot be replaced by $n+2$. It is a variant of~\cite[Example~2.8]{KKY09}. For any integers $1\le d\le b$, let $H$ and $F$ be the disjoint unions
\[
               H=bK_{d+1}\cup(d-1)K_1,\qquad F=dK_{b+1}\cup(b-1)K_1 .
\]
Both have $n=(d+1)(b+1)-2$ vertices. To see that they do not pack, consider a packing $\pi$ and enter each assignment $x\mapsto\pi(x)$ with both ends in cliques into the table whose rows are the $b$ cliques of $H$ and whose columns are the $d$ cliques of $F$. Two assignments in one cell would send an edge onto an edge, so each cell holds at most one. Each remaining assignment uses an isolated vertex, so a packing would have at most $db+(d-1)+(b-1)=n-1$ assignments. Thus the graphs do not pack, although $(d+1)(b+1)$ is only $n+2$. The order is arbitrarily large even for fixed $d$.

If we add one isolated vertex to each graph, $(d+1)(b+1)$ equals the new order plus one. Then the graphs pack, as we can fill each cell once and match the one remaining vertex of each clique to an isolated vertex of the other graph. We will use the same table with nearly complete parts in place of cliques.

The conjecture includes the Hajnal--Szemer\'edi theorem~\cite{HS70}. Indeed, let $H$ consist of $n/k$ disjoint copies of $K_k$, where $k\ge2$ divides $n>0$. As $k\ge2$ divides $n$, it does not divide $n+1$, so the degree condition $k(\Delta(F)+1)\le n+1$ reduces to $k(\Delta(F)+1)\le n$, that is, to minimum degree at least $(1-1/k)n$ in $\overline F$, and a packing gives a $K_k$-factor in $\overline F$.

For general graphs, Sauer and Spencer~\cite{SS78} and independently Catlin (see~\cite[p.~300]{SS78}) proved that $2db<n$ suffices. For $d\ge300$, Kaul, Kostochka and Yu~\cite{KKY08} showed that \mbox{$(d+1)(b+1)\le0.6n+1$} suffices.

Kim and Liu~\cite{KL} proved that for each fixed $0<\eps<1$ the bound $(d+1)(b+1)\le(1-\eps)n$ suffices for all sufficiently large $n$. For each fixed integer $K\ge0$ they proved the conjecture when $d\le K$ and $n$ is sufficiently large in terms of $K$.

\subsection{Stability}
The remaining difficulty lies where $d$ is large and $(d+1)(b+1)$ is close to $n+1$. At equality $(d+1)(b+1)=n+1$, we have $n-db=d+b\le2b\le2n/d$, a vanishing fraction of $n$ as $d$ grows. What can prevent a packing under the weaker assumption $db\le n$, which even the clique example satisfies?

As $d$ grows in the clique example, almost every vertex of each graph has a neighborhood which is a clique of maximum possible order. To measure the departure from this situation, let $N_G(v)$ be the open neighborhood of $v$ in $G$, let $d_G(v)=|N_G(v)|$ and let $e_G(S)$ count the edges spanned by $S$. For $0<\eta\le1$, we define
\[
 t_G(v)=2e_G(N_G(v)),\qquad L_\eta(G)=\{v\in V(G):t_G(v)\le(1-\eta)\Delta(G)^2\}.
\]
Here $t_G(v)$ counts the ordered edges in the neighborhood of $v$. For small $\eta$, every vertex outside $L_\eta(G)$ has a neighborhood that is nearly a clique of order $\Delta(G)$. Indeed, it has more than $\sqrt{1-\eta}\,\Delta(G)$ neighbors, and the number of nonedges among them is less than $\eta\Delta(G)^2/2$. A vertex with at most $\sqrt{1-\eta}\,\Delta(G)$ neighbors lies in $L_\eta(G)$ even if its neighborhood is complete.

\needspace{9\baselineskip}
\begin{theorem}\label{thm:stability}
There is a positive integer $d_*$ such that any two graphs $H$ and $F$ on $n$ vertices with $d=\min\{\Delta(H),\Delta(F)\}\ge d_*$ and $b=\max\{\Delta(H),\Delta(F)\}$ pack in each of the following cases, where $\delta=d^{-1/100000}$.
\begin{enumerate}[label=\upshape(S\arabic*)]
\item\label{it:gap} $db\le (1-\delta)n$.
\item\label{it:both} $db\le n$ and $|L_\delta(H)|,|L_\delta(F)|\ge\delta n$.
\item\label{it:one} $db\le n$ and $|L_\delta(G)|=n$ for one of the two graphs $G$.
\end{enumerate}
\end{theorem}

We use this value of $\delta$ throughout the paper for $d>0$, and we have made no attempt to optimize the exponent. Theorem~\ref{thm:stability} describes the pairs with large $d$ and $db\le n$ that do not pack. If $d\ge d_*$, $db\le n$ and the graphs do not pack, then $db>(1-\delta)n$ by~\ref{it:gap}. In one graph $G$ more than $(1-\delta)n$ vertices lie outside $L_\delta(G)$ by~\ref{it:both}, and in the other graph at least one vertex does by~\ref{it:one}.

For instance, if one graph $G$ is triangle-free, then $t_G$ vanishes, so $L_\delta(G)=V(G)$ and~\ref{it:one} applies for $d\ge d_*$ and $db\le n$. In the clique example with $d\ge2$, a clique vertex has $t_G(v)=\Delta(G)(\Delta(G)-1)>(1-\delta)\Delta(G)^2$, as $\delta>1/d$. Hence $L_\delta(G)$ consists precisely of the isolated vertices, and for large $d$ the clique example, which does not pack, satisfies none of~\ref{it:gap}--\ref{it:one}.

\subsection{A question of Kim and Liu}\label{subsec:threshold}
For $0<\eps<1$, let $d_0(\eps)$ be the least nonnegative integer such that $d\ge d_0(\eps)$ and $db\le(1-\eps)n$ guarantee a packing for \emph{every} $n$. Kim and Liu~\cite{KL} proved that such an integer exists. For $0<\eps\le1/2$ they showed that the least bound valid for all sufficiently large $n$ is $\lfloor1/\eps\rfloor$, and they asked whether a bound of $O(1/\eps)$ suffices for every~$n$. The answer is yes, but for small $\eps$ requiring every $n$ nearly doubles the bound.

\needspace{9\baselineskip}
\begin{corollary}\label{rem:threshold}
For $1/2<\eps<1$, we have $d_0(\eps)=0$. For $0<\eps\le1/2$, let
\[
       x=\frac{1}{1-\sqrt{(1-2\eps)/(1-\eps)}},\qquad r=\lfloor x\rfloor+1.
\]
Then, with $n_0$ as in Theorem~\ref{thm:main},
\[
                 r\le d_0(\eps)\le\max\{r,\lceil\sqrt{n_0}\rceil\}.
\]
In particular, $d_0(\eps)=r$ for all sufficiently small $\eps>0$, and $d_0(\eps)=2/\eps+O(1)$ as $\eps\to0$.
\end{corollary}

For $1/2<\eps<1$ and $n>0$, the bound $db\le(1-\eps)n$ gives $2db<n$, so the graphs pack by a theorem of Sauer and Spencer~\cite[Theorem~3]{SS78}. Graphs of order zero pack trivially. For $0<\eps\le1/2$, the lower bound comes from the clique example with $b=d$, which has $n=d^2+2d-1$. For real $d\ge1$, the inequality $d^2\le(1-\eps)(d^2+2d-1)$ holds exactly when $d\le x$. Thus for each integer $1\le d\le x$ this example satisfies $db\le(1-\eps)n$ and does not pack, so $d_0(\eps)\ge\lfloor x\rfloor+1=r$. We prove the upper bound in Section~\ref{subsec:calculation}.

\subsection{Notation}
We write $\overline G$ for the complement of a graph $G$ and $\overline S=V(G)\setminus S$ for $S\subseteq V(G)$. The closed neighborhood of $v$ is $N_G[v]=N_G(v)\cup\{v\}$. For a vertex set $S$, we write $N_G(S)$ for the union of the open neighborhoods of the vertices in $S$, and $N_G[S]$ for the union of their closed neighborhoods. Let $d_G(v,S)=|N_G(v)\cap S|$ and let $e_G(S,T)$ count edges between disjoint sets $S$ and $T$. For $G$ of positive order, we write $\bar t_G$ for the average of $t_G(v)$ over $v\in V(G)$. We omit the subscript when the graph is clear. The graph of order zero has maximum degree zero.

We write $\one_E$ for the indicator function of a set or event $E$, $[k]=\{1,\ldots,k\}$ with $[0]=\varnothing$, $a_+=\max\{a,0\}$, and $a=(1\pm\eta)c$ for $(1-\eta)c\leq a\leq(1+\eta)c$. An empty sum is zero and an empty product is one. All logarithms are natural.

Estimates as $d\to\infty$ are uniform in $b\ge d$ and $n$. We often treat large numbers as integers by omitting floors and ceilings when this does not affect the argument. Many lemmas have a large parameter, such as $s$ or $d$, and we write $0<1/s\ll1$ to mean that $s$ is sufficiently large, and similarly for other parameters. In each such lemma, we fix its constants, including the exponents in hypotheses of the form $s^{O(1)}$, before taking $s$ sufficiently large. The threshold for $s$ and the implicit constants may depend on these choices.

\subsection{Organization}
Section~\ref{sec:outline} outlines the proofs.

Theorem~\ref{thm:stability} is proved in Sections~\ref{sec:reduction}--\ref{sec:choice}. Section~\ref{sec:reduction} deduces it from one inequality (Lemma~\ref{lem:obstruction}). Section~\ref{subsec:paired} derives the inequality from a packing lemma, Lemma~\ref{lem:graphs}. The rest of Section~\ref{sec:arrayproofs} reduces that lemma to a problem on arrays, and Section~\ref{sec:choice} solves it by random rounds and switches.

For Theorem~\ref{thm:main}, Section~\ref{sec:reduction} also reduces the large-degree case to Propositions~\ref{prop:both} and~\ref{prop:many}. Section~\ref{sec:table} forms the table from nearly complete parts, Sections~\ref{sec:both} and~\ref{sec:many} prove the propositions, and Sections~\ref{sec:bijections} and~\ref{sec:color} supply the deferred proofs on bijections and colorings. A reader who wants the constructions first may go from Section~\ref{subsec:paired} directly to Section~\ref{sec:table}, taking Lemma~\ref{lem:graphs} for granted.

Section~\ref{sec:conclusion} completes the proof of Corollary~\ref{rem:threshold} and discusses further questions.

\subsection{Independent work}\label{subsec:independent}
While we were preparing this paper, Wu and Peng~\cite{WP} announced proofs of Theorem~\ref{thm:main} and of the formula $d_0(\eps)=r$ in Corollary~\ref{rem:threshold} for all sufficiently small $\eps>0$. We obtained our results independently of their work.

For bounded $d$, Wu and Peng give their own proof~\cite[Theorem~10.1]{WP}, while we use a theorem of Kim and Liu~\cite[Theorem~1.3]{KL}, proved independently by Lin and Yang~\cite[Theorem~1.1]{LY}. For large $d$, the two proofs have a similar overall structure, and both use that in a partial packing two neighbors of a vertex can rule out the same image for this vertex (Section~\ref{subsec:twice}). One difference is in how proper colorings with prescribed class sizes are found. For large average class sizes, we obtain them from Lemma~\ref{lem:graphs}, which also implies Theorem~\ref{thm:stability}, whereas Wu and Peng treat large classes by repeatedly splitting the set of colors into two parts~\cite[Sections~5 and~6]{WP}. Another difference is in the case where we also need a partial packing (Section~\ref{sec:many}). We obtain this partial packing together with a proper coloring of the remaining vertices of an auxiliary graph from a single application of Lemma~\ref{lem:graphs} (Sections~\ref{subsec:omissions} and~\ref{subsec:joint}), whereas Wu and Peng first fix a partial packing and then find such a coloring~\cite[Section~7]{WP}.

Parts of Theorem~\ref{thm:stability} also follow from other recent results, which our proof does not use. Kang, Kim and Zhang~\cite[Theorem~1.4]{KKZ} proved that $db\le(1-d^{-1/100})n$ suffices for a packing if $d$ is sufficiently large, which implies case~\ref{it:gap}. With any constant $0<\eta\le1$ in place of $\delta$, and for $d$ sufficiently large in terms of $\eta$, cases~\ref{it:both} and~\ref{it:one} follow from a result announced by Wu and Peng~\cite[Proposition~A.1(ii)]{WP} (see also~\cite[Section~1.2]{WP}).

\section{Proof outline}\label{sec:outline}

We prove Theorem~\ref{thm:stability} by choosing most assignments in random rounds and covering the remaining vertices by small switches. The argument uses that an image ruled out twice for the same vertex leaves one more image available. For Theorem~\ref{thm:main}, failure to pack then gives nearly complete neighborhoods at almost all vertices of one graph, and we build the packing on the table of the clique example.

\subsection{Images ruled out twice}\label{subsec:twice}
Let $d\le b$ be the maximum degrees, with $d$ large and $db\le n$. In the matrix $V(H)\times V(F)$ the entry $(x,u)$ stands for the assignment $x\mapsto u$, and the rows and columns are \emph{lines}. Two entries \emph{conflict}, and each \emph{rules out} the other, if together they send an edge of $H$ onto an edge of $F$. A packing is a set of entries, one on each line, no two of which conflict.

In a partial packing the placed neighbors of $x$ rule out at most $db$ images of $x$, so at least $n-db$ images remain, although their columns may be in use. Starting from this bound, Sauer and Spencer~\cite{SS78} swap the images of two vertices when $2db<n$, and Kim and Liu~\cite{KL} use random rounds and then rotate three images when $db\le(1-\eps)n$ for a fixed $\eps>0$ (see also~\cite{KKY08}). At $db=n$ the bound gives nothing, but an image ruled out twice is counted twice, which leaves one more image not ruled out.

In the clique example no image is ruled out twice, as two placed neighbors of $x$ ruling out the same image $u$ are adjacent and are sent into the clique $N_F(u)$, so they conflict. In general, the entries ruling out $e=(x,u)$ form the rectangle $\I(e)=N_H(x)\times N_F(u)$ (Figure~\ref{fig:twice}), and exactly $t_H(x)t_F(u)$ ordered pairs of its entries conflict, one ordered edge in each neighborhood. As only $O(n^2/d)$ pairs share a line, if $t_H(x)t_F(u)\le(1-\delta)n^2$, then $|\I(e)|$ is noticeably less than $n$, or many pairs of its entries share no line and do not conflict. Such a pair rules out $e$ twice in a partial packing.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=7mm,font=\small]
\draw[inkblue,thick] (0,2)--(2,2.32)--(4,2) (0,0)--(2,-.32)--(4,0);
\foreach \x/\y/\name in {0/2/y_1,2/2.32/x,4/2/y_2}{
 \fill[inkblue] (\x,\y) circle(2.1pt) node[above=2pt] {$\name$};
}
\foreach \x/\y/\name in {0/0/v_1,2/-.32/u,4/0/v_2}{
 \fill[inkblue] (\x,\y) circle(2.1pt) node[below=2pt] {$\name$};
}
\draw[teal,thick,-Stealth] (0,1.85)--(0,.15);
\draw[teal,thick,-Stealth] (4,1.85)--(4,.15);
\draw[rust,densely dashed] (2,2.17)--(2,-.17);
\draw[rust,thick] (1.87,.84)--(2.13,1.16) (1.87,1.16)--(2.13,.84);
\node[left=4pt] at (0,2) {$H$};
\node[left=4pt] at (0,0) {$F$};
\begin{scope}[xshift=55mm]
\draw[inkblue!45] (0,-.65) rectangle (4,2.65);
\fill[teal!12] (.8,.1) rectangle (2.95,1.95);
\draw[teal] (.8,.1) rectangle (2.95,1.95);
\node[teal] at (2.5,1.56) {$\I(e)$};
\foreach \x/\y/\a/\b in {1.3/1.48/y_1/v_1,2.35/.58/y_2/v_2,3.5/-.3/x/u}{
\draw[inkblue!40,densely dotted] (0,\y)--(\x,\y)--(\x,2.65);
\node[left] at (0,\y) {$\a$};
\node[above] at (\x,2.65) {$\b$};
}
\fill[teal] (1.3,1.48) circle(2.3pt) (2.35,.58) circle(2.3pt);
\draw[rust,thick] (3.37,-.46)--(3.63,-.14) (3.37,-.14)--(3.63,-.46);
\end{scope}
\end{tikzpicture}
\caption{Both assignments $y_i\mapsto v_i$ rule out $x\mapsto u$ (cross), and they do not conflict since $y_1y_2$ is a nonedge. On the right they lie in $\I(e)$, where $e=(x,u)$.}\label{fig:twice}
\end{figure}

\subsection{Random rounds}
We place the vertices in random rounds, in the spirit of the R\"odl nibble~\cite{Rod85}, and describe them first on the whole matrix. A line is \emph{covered} once it contains a retained entry. In each round, we propose, independently with small probabilities, the entries whose row and column are uncovered and which no retained entry rules out. In a fixed order of the entries, we retain a proposal unless an earlier proposal of the round, retained or not, shares a line or conflicts with it. As retention depends on proposals and not on other retentions, we can prescribe the probability that each entry is retained.

For an entry $e$, let $\hat J(\I(e))$ be the number of retained entries of $\I(e)$ plus the probabilities with which we plan to retain its other entries in later rounds. We adjust the plans after each round without changing the expectation of $\hat J(\I(e))$ given the earlier rounds. It starts at $\lambda|\I(e)|/n$ for some $\lambda$ slightly smaller than one. We track
\[
       X_e=(1-\hat J(\I(e)))_+=1-\hat J(\I(e))+(\hat J(\I(e))-1)_+ ,
\]
which at the end indicates that no retained entry rules out $e$, even if the lines of $e$ are covered. By convexity the expectation of $X_e$ never decreases.

In the first round, $1-\hat J(\I(e))$ keeps its expectation $1-\lambda|\I(e)|/n\ge1-db/n$, the bound $n-db$ divided by $n$, while the second term, $(\hat J(\I(e))-1)_+$, increases when $e$ is ruled out twice. Indeed, each unordered pair of entries of $\I(e)$ that share no line and do not conflict has probability $\Omega(1/n^2)$ of being the only proposals among the $O(n)$ entries that lie in $\I(e)$, share a line or conflict with either of them. Then both are retained, and the second term is at least one. As these events are disjoint, it follows from the two alternatives for $\I(e)$ above that after the first round, and hence at the end, the expectation of $X_e$ is at least a constant times $1-t_H(x)t_F(u)/n^2$ whenever this number is much larger than $1/d$.

\subsection{Switches and blocks}
Suppose that after the rounds only row $x$ and column $u$ are uncovered and that $(x,u)$ is ruled out. Let $Y$ be the set of rows $y$ of retained entries $(y,w)$ with $(x,w)$ not ruled out, and define the set $V$ of columns similarly through retained entries $(z,v)$ with $(z,u)$ not ruled out. A rotation of three images, replacing $(y,w),(z,v)$ by $(x,w),(y,v),(z,u)$, needs an entry of $Y\times V$ not ruled out.

The estimate on $X_e$ is useful only where $t_H(x)t_F(u)$ is noticeably smaller than $n^2$, and we do not know in advance which lines will be uncovered. We therefore call a column $u'$ \emph{good} if $t_H(x')t_F(u')\le(1-\delta^2/2)n^2$ for every row $x'$, and similarly for rows. Then the expectation of $X_e$ is at least a constant times $\delta^2$ for every entry $e$ on a good line, and so on average over every rectangle of good columns or of good rows. In each case of Theorem~\ref{thm:stability} both $(\max_x t_H(x))\bar t_F$ and $\bar t_H(\max_u t_F(u))$ are at most $(1-\delta^2)n^2$, so at least $\delta^2n/2$ columns and as many rows are good.

But $Y$ and $V$ need not contain a single good line. We therefore use a \emph{switch} through a \emph{middle entry} $(p,a)$, a retained entry on a good row and a good column (Figure~\ref{fig:switch}),
\[
         (y,w),\ (p,a),\ (z,v)
            \quad\longrightarrow\quad (x,w),\ (y,a),\ (p,v),\ (z,u),
\]
replacing three distinct retained entries by four entries that do not conflict with one another and that no retained entry rules out. The switch lets us look for $y$ and $v$ separately, in $Y\times\{a\}$ and $\{p\}\times V$. By the rectangle estimate, all but a small number of good columns $a$ have many rows $y\in Y$ with $(y,a)$ not ruled out, and similarly for good rows and $V$. Thus most entries retained in the first round on two good lines can serve as middle entries.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10.5mm,y=8mm,font=\small]
\draw[inkblue!45] (0,-.65) rectangle (3.6,2.65);
\foreach \y/\r in {2.2/x,1.4/y,.6/p,-.2/z}{
 \node[left] at (0,\y) {$\r$};
 \draw[inkblue!40,densely dotted] (0,\y)--(3.6,\y);
}
\foreach \x/\c in {.45/w,1.35/a,2.25/v,3.15/u}{
 \node[above] at (\x,2.65) {$\c$};
 \draw[inkblue!40,densely dotted] (\x,-.65)--(\x,2.65);
}
\foreach \x/\y in {.45/1.4,1.35/.6,2.25/-.2}{
 \draw[rust,thick,fill=white] (\x,\y) circle(2.35pt);
 \draw[inkblue,-{Stealth[length=1.55mm]},thick] (\x,\y+.18)--(\x,\y+.6);
 \draw[inkblue,-{Stealth[length=1.55mm]},thick] (\x+.16,\y)--(\x+.74,\y);
}
\foreach \x/\y in {.45/2.2,1.35/1.4,2.25/.6,3.15/-.2}{
 \fill[teal] (\x,\y) circle(2.3pt);
}
\end{tikzpicture}
\caption{A switch for the uncovered row $x$ and column $u$. The four dots replace the three hollow circles, the middle one being the middle entry $(p,a)$, and the arrows show how the new entries reuse the rows and columns of the removed ones.}\label{fig:switch}
\end{figure}

As $Y$ and $V$ depend on the rounds, we need the estimate in all rectangles at once. In the whole matrix one retained entry can rule out up to $db$ entries, as many as a line has when $db=n$, too many for concentration over exponentially many rectangles. We therefore split both vertex sets at random into paired blocks of equal sizes, polynomial in $d$, and allow only assignments within the square arrays between paired blocks. Each entry conflicts with only $o(m)$ entries of any array of order $m$, so the estimates are concentrated, and the lopsided local lemma~\cite{ES91} lets us choose the rounds, and then the switches, for all arrays together.

Lemma~\ref{lem:graphs} states this argument for two graphs $G$ and $G'$ of the same order $N$, with large degree bounds whose product is at most slightly larger than $N$. Its main hypothesis is that $(\max_x t_G(x))\bar t_{G'}$ and $\bar t_G(\max_v t_{G'}(v))$ are somewhat smaller than $N^2$, which is what makes many lines good.

\subsection{A table of nearly complete parts}
Now suppose that $DA\le n+1$ for $D=\Delta(H)+1$ and $A=\Delta(F)+1$, and that $H$ and $F$ do not pack. By Kim and Liu~\cite{KL}, we may assume that $d$ is large, and then the main hypothesis of Lemma~\ref{lem:graphs} fails for $H$ and $F$. By Lemma~\ref{lem:obstruction}, $n=(1+o(1))DA$ and, after renaming the graphs, almost every vertex of $H$ has a nearly complete neighborhood of order nearly $D$.

In a graph $G$ with $B=\Delta(G)+1$, we call $1-t_G(v)/B^2$ the \emph{deficit} of $v$. Taking the vertices $z$ of small deficit in increasing order of deficit, and skipping those already in a part, we form disjoint \emph{parts}, each consisting of all vertices with nearly $B$ neighbors in $N_G(z)$ (Lemma~\ref{lem:parts}). Unlike $N_G(z)$, which leaves $z$ outside with no nonneighbor in it, such a part leaves every vertex outside it many nonneighbors in it. The parts of $H$ have about $D$ vertices and cover almost all of $H$, and those of $F$ have about $A$ vertices but may cover much less of $F$. We call the other vertices \emph{outside vertices}.

We use the table of the clique example with the parts of $H$ as its rows and the parts of $F$ as its columns. From here on, rows and columns are those of this table. The table needs two changes. First, parts may have the wrong size. A row with more than $D$ vertices contains a disjoint nonadjacent pair for each extra vertex (Lemma~\ref{lem:parts}), and such a pair can go to two vertices of one column without conflict, so that its cell uses two vertices of the row. We may also omit cells, for example in a row of size less than $D$, and we call the other cells \emph{open}. Columns use pairs and omitted cells in the same way (Figure~\ref{fig:parts}). Second, the outside vertices must be placed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9.7mm,y=6.6mm,font=\small]
\foreach \shift in {0,7.3}{
 \begin{scope}[xshift=\shift cm]
 \foreach \j in {1,...,4}{
   \node at (\j,3.88) {$C_{\j}$};
 }
 \foreach \i in {1,...,3}{
   \node at (0,4-\i) {$P_{\i}$};
 }
 \draw[inkblue!45,line width=.45pt] (.5,.5) rectangle (4.5,3.5);
 \foreach \k in {1.5,2.5,3.5} \draw[inkblue!35] (\k,.5)--(\k,3.5);
 \foreach \k in {1.5,2.5} \draw[inkblue!35] (.5,\k)--(4.5,\k);
 \foreach \j in {1,2,4} \foreach \y in {1,2,3} \fill[inkblue] (\j,\y) circle (2.2pt);
 \fill[inkblue] (3,1) circle (2.2pt);
 \end{scope}
}
\foreach \y in {2,3} \fill[inkblue] (3,\y) circle (2.2pt);
\foreach \y in {1,2,3} \node at (5.05,\y) {$4$};

\begin{scope}[xshift=7.3cm]
 \fill[teal!11] (2.53,2.54) rectangle (3.47,3.46);
 \draw[teal!85,thin] (3,3) ellipse [x radius=3.4mm,y radius=1.75mm];
 \foreach \x in {2.82,3.18} \fill[teal] (\x,3) circle (2.5pt);
 \draw[rust,line width=1.2pt] (2.88,1.83)--(3.12,2.17) (3.12,1.83)--(2.88,2.17);
 \foreach \y/\t in {1/4,2/3,3/5} \node at (5.05,\y) {$\t$};
\end{scope}
\end{tikzpicture}
\caption{Rows of unequal sizes (numbers on the right) use all their vertices, while every column still receives three vertices. Each dot is an assignment, $F$ consists of four disjoint triangles, the columns, and $D=4$. The rows are three disjoint copies of $K_4$ on the left and disjoint copies of $C_5,K_3,K_4$ on the right, where a nonadjacent pair of the cycle goes to $C_3$ and the cell below it is omitted.}\label{fig:parts}
\end{figure}

\subsection{Outside vertices}
Two adjacent outside vertices of $H$ sent to one column could conflict, as the column is nearly complete. We therefore send outside vertices of $H$ to columns by a proper coloring of some vertices of an \emph{auxiliary graph} $G_H$, with the columns as colors. Its vertices are the outside vertices of $H$ and one representative for each of the disjoint nonadjacent pairs in the rows that we may use, the \emph{candidate pairs}. We join two of them if an edge of $H$ joins the sets they represent, so each color class represents an independent set. A colored pair becomes a \emph{chosen pair} and occupies the cell of its row and color. Likewise we color some vertices of $G_F$, with the rows as colors.

If the cells holding chosen pairs are distinct and open, each open cell uses one vertex of its row and one of its column, each colored outside vertex one vertex of the part of its color, and each chosen pair one more vertex on each side. Thus every vertex in a part is used if each row $P$ satisfies
\[
 |P|=\#\{\text{open cells in }P\}+\#\{\text{chosen pairs from }P\}+\#\{\text{representatives of color }P\},
\]
and similarly each column. In Figure~\ref{fig:parts}, $P_1$ on the right has size $4+1+0$ and $C_3$ size $2+0+1$. In the clique example the rows would need one open cell more than there are cells, and adding one isolated vertex to each graph, which gives $DA=n+1$, makes the equations hold. In general, we use $DA\le n+1$ to satisfy them.

If an outside vertex $x$ of $H$ goes to a column $C$, then at an open cell $(P,C)$ without a pair, we avoid conflicts by sending to $C$ a nonneighbor of $x$ in $P$, as $C$ is nearly complete. We call $x$ \emph{heavy} for $P$ if it has many neighbors in $P$. One heavy vertex sent to $C$ still leaves many choices, as every vertex outside $P$ has many nonneighbors in $P$, but two might leave none. We therefore also join in $G_H$ any two representatives heavy for a common part, a pair being heavy if either of its vertices is. If a vertex of $H$ heavy for $P$ is sent to $C$ and a vertex of $F$ heavy for $C$ receives a vertex of $P$, then many choices of the image of the first and the preimage of the second conflict, so we color $G_H$ first and then forbid some colors in $G_F$. Given the colorings, we complete the packing by random bijections within the parts and the lopsided local lemma (Lemma~\ref{lem:finish}). This needs bounds on the edges between two classes and on the edges that light vertices of a class send to a part. When some outside vertices stay uncolored, it also needs a partial packing between those of $H$ and $F$ that rules out only a small fraction of the remaining assignments.

\subsection{Finding the colorings}
How we find the colorings depends on how much of $F$ the columns cover.

\parhead{Parts covering almost all vertices (Section~\ref{sec:both}).}
If the average deficit of $F$ is also small, the columns cover almost all of $F$, and we color both auxiliary graphs in full. If many vertices of $G_H$ are heavy for a part $P$, the color of its row could be forbidden at too many vertices of $G_F$, so we fix all class sizes before coloring and give such a row an empty class, and similarly for columns. This is possible because the edges that make other vertices heavy for a part make its size less than $D$ or force disjoint nonedges inside it, which become pairs, and together these reduce the number of open cells the row needs.

We obtain the open cells by rounding, along even cycles, a real matrix with the desired row and column sums, keeping the total exactly, as the clique example requires. For $DA\le n$ we can choose real class sizes for which all entries are at most one. At $DA=n+1$ some entries may exceed one, but by less than one in total, and the rounding does not increase this excess, so it gives a zero-one matrix. It also keeps empty classes empty.

\parhead{Many vertices outside the columns (Section~\ref{sec:many}).}
Otherwise the number $m$ of columns can be much smaller than $D$, even zero, and as $G_H$ may not be colorable with $m$ colors, we let some outside vertices of $H$ go directly to outside vertices of $F$. If about $A$ rows of size $D$ each send one vertex to every column, $g=D-m$ vertices of each row remain, matching the roughly $gA$ vertices of $F$ outside the columns. We color a random sample of about a fraction $m/D$ of $G_H$, so that the uncolored outside vertices of $H$ form a set $X_0$ with $\Delta(H[X_0])$ at most about $g$. For very small positive $m$, we take a larger sample and discard the extra classes. By Lemma~\ref{lem:graphs}, we then pack against $G_F$ the disjoint union of $H[X_0]$ and one clique for each row, with one vertex for each representative the row needs, sending $X_0$ only to outside vertices of $F$ with only a small number of neighbors in the columns (Figure~\ref{fig:joint}). The images of $X_0$ give the assignments between outside vertices, and the image of each clique, an independent set of $G_F$, gives the class of its row. The lemma applies mainly because most of the deficit of $F$ lies outside the columns and at least half of it remains in $G_F$ (Lemma~\ref{lem:units}).

\parhead{Prescribed class sizes (Section~\ref{sec:color}).}
Lemma~\ref{lem:palettes} gives proper colorings with prescribed class sizes, almost all of them the largest size or one less. Such a coloring is a packing with a disjoint union of cliques of these sizes, which Lemma~\ref{lem:graphs} gives when the average class size is large. For a small average the lemma can require larger degree bounds than the cliques have, which can make the product of the bounds too large. Instead we first choose the classes of the rarely occurring sizes, and a disjoint clique with one new vertex for each remaining class of the smaller size reduces the rest to independent sets of one common size $\ell$. For $\ell=2$ they form a perfect matching in the complement, after we change a class of a rarely occurring odd size if necessary, and for $\ell\ge3$ we draw them at random, one at a time, and finish with a reserve by Hall's theorem.
\section{What failure to pack implies}\label{sec:reduction}

The following lemma implies Theorem~\ref{thm:stability} and, at the conjectured bound, splits the proof of Theorem~\ref{thm:main} into two cases.

\begin{lemma}\label{lem:obstruction}
Suppose $H$ and $F$ have order $n$, $0<1/d\ll1$, $db\le n$ and $H$ and $F$ do not pack. Then, after interchanging the graphs if necessary, some $v\in V(F)$ satisfies
\begin{equation}\label{eq:failedaverage}
           (1-\delta^2)n^2<\bar t_H t_F(v)\le (db)^2\le n^2 .
\end{equation}
\end{lemma}

We prove the lemma in Section~\ref{subsec:paired}. The graph called $H$ here is the one with the large \emph{average}, and it may have either the smaller or the larger maximum degree.

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
Let $d_*$ be large enough for Lemma~\ref{lem:obstruction}, and suppose that $d\ge d_*$, $db\le n$ and there is no packing. We name the graphs $H$ and $F$ and the vertex $v$ as in the lemma. By~\eqref{eq:failedaverage}, $db>\sqrt{1-\delta^2}\,n\ge(1-\delta)n$, so~\ref{it:gap} fails. Dividing the middle product in~\eqref{eq:failedaverage} by $(db)^2=\Delta(H)^2\Delta(F)^2$ gives two factors in $[0,1]$ whose product exceeds $1-\delta^2$. Hence
\[
       \bar t_H>(1-\delta^2)\Delta(H)^2,\qquad
       t_F(v)>(1-\delta^2)\Delta(F)^2 .
\]
The first bound implies $|L_\delta(H)|<\delta n$, since $n\Delta(H)^2-\sum_{x}t_H(x)<\delta^2n\Delta(H)^2$ and each vertex of $L_\delta(H)$ contributes at least $\delta\Delta(H)^2$ to this difference. This rules out~\ref{it:both}. Some vertex of $H$ lies outside $L_\delta(H)$, and $v$ lies outside $L_\delta(F)$ by the second bound. Thus~\ref{it:one} fails as well.
\end{proof}

\subsection{The two cases}\label{subsec:cases}
For the rest of the proof of Theorem~\ref{thm:main}, we write
\[
  D=\Delta(H)+1,\qquad A=\Delta(F)+1,\qquad s=\min\{D,A\},
\]
so that $s=d+1$ and $\delta=(s-1)^{-1/100000}$. For a graph $G$ of positive order with $B=\Delta(G)+1$, we call
\[
           r(v)=1-\frac{t_G(v)}{B^2},\qquad
           r(G)=\frac1{|V(G)|}\sum_{v\in V(G)}r(v)
               =1-\frac{\bar t_G}{B^2}
\]
the \emph{deficit} of $v$ and the \emph{average deficit} of $G$. We divide by $B^2$ rather than $\Delta(G)^2$ because the parts in the table will have about $B$ vertices, the order of a clique of maximum degree $B-1$.

Lemma~\ref{lem:obstruction} shows that $\bar t_H$ is large but singles out only one vertex of $F$, so we distinguish two ranges of $r(F)$. We use two further small parameters,
\begin{equation}\label{eq:parameters}
        \psi=\exp(-(\log s)^{2/5}),\qquad
        \eps=\exp(-(\log s)^{1/5}).
\end{equation}
The parts of Section~\ref{sec:table} are defined using $\eps$. In the list $\delta,\psi,\eps,1/\log s$, each term is little-oh of every fixed positive power of the next. In Sections~\ref{sec:reduction}--\ref{sec:color}, $\eps$ has the meaning in~\eqref{eq:parameters}, not that of Corollary~\ref{rem:threshold}.

\needspace{8\baselineskip}
\begin{proposition}\label{prop:both}
Let $0<1/s\ll1$, and let $H$ and $F$ be graphs on $n$ vertices with $DA-1\le n\le(1+2\delta)DA$ and $r(H),r(F)<3\psi^8$. Then $H$ and $F$ pack.
\end{proposition}

\begin{proposition}\label{prop:many}
Let $0<1/s\ll1$, and let $H$ and $F$ be graphs on $n$ vertices with $DA-1\le n\le(1+2\delta)DA$, $r(H)\le\delta$ and $r(F)\ge3\psi^8$. Then $H$ and $F$ pack.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first choose an integer $s_0$ so large that for $s>s_0$ we can use Lemma~\ref{lem:obstruction} and both propositions, and $\delta\le\min\{1/2,\psi^8\}$. By Kim and Liu~\cite[Theorem~1.3]{KL} with the fixed bound $K=s_0$, there is a positive integer $n_0$ such that the theorem holds for $n\ge n_0$ and $d\le s_0$.

Suppose that $H$ and $F$ are graphs of order $n\ge n_0$ with $DA\le n+1$ that do not pack. Then $d>s_0$ by the choice of $n_0$, and $db\le DA-1\le n$. We name the graphs and $v$ as in Lemma~\ref{lem:obstruction}. As in the proof of Theorem~\ref{thm:stability}, we have $db>(1-\delta)n$. Since $\delta\le1/2$, it follows that
\[
       DA-1\le n<\frac{DA}{1-\delta}\le(1+2\delta)DA .
\]
Also $t_F(v)\le(A-1)^2$ and $n\ge DA-1\ge D(A-1)$, and so~\eqref{eq:failedaverage} implies
\[
           \bar t_H>(1-\delta^2)\frac{n^2}{(A-1)^2}
                        \ge(1-\delta^2)D^2 .
\]
Hence $r(H)<\delta^2$. If $r(F)<3\psi^8$, then Proposition~\ref{prop:both} applies, as $\delta^2<3\psi^8$. Otherwise Proposition~\ref{prop:many} applies, as $\delta^2\le\delta$. Either way $H$ and $F$ pack, a contradiction.
\end{proof}

\section{From graphs to arrays}\label{sec:arrayproofs}
We deduce Lemma~\ref{lem:obstruction} from a packing lemma for two graphs, Lemma~\ref{lem:graphs}, and reduce that lemma to a problem on square arrays, which Section~\ref{sec:choice} solves.

\subsection{A packing lemma}\label{subsec:paired}
In Lemma~\ref{lem:graphs} and its proof, $b$ and $b'$ are degree bounds for $G$ and $G'$. For Lemma~\ref{lem:obstruction} we allow every assignment and need only the conditions~\ref{it:graphs-deg} and~\ref{it:graphs-tri}.

\begin{lemma}\label{lem:graphs}
Let $0<1/s\ll1$ and suppose
\[
   0<\zeta,\zeta'\le(\log s)^{-2},\qquad q=\min\{\zeta,\zeta'\}^5\ge s^{-1/1000}.
\]
Let $G$ and $G'$ be graphs of the same positive order $N$, and let some assignments from $V(G)$ to $V(G')$ be forbidden, at most $\zeta^5N/4$ of them from each vertex of $G$ and at most $\zeta'^5N/4$ to each vertex of $G'$. Suppose that the following hold.
\begin{enumerate}[label=\upshape(Z\arabic*)]
\item\label{it:graphs-deg} There are bounds $b\ge\Delta(G)$ and $b'\ge\Delta(G')$ with
\[
       q^{-1000}\le b,b',\qquad b\le s^{O(1)},\qquad bb'\le(1+q/4)N .
\]
\item\label{it:graphs-tri} Every $x\in V(G)$ and $v\in V(G')$ satisfy
\[
       t_G(x)\bar t_{G'}\le(1-\zeta)N^2,\qquad
       t_{G'}(v)\bar t_G\le(1-\zeta')N^2.
\]
\item\label{it:graphs-tests} $\mathcal Z$ is a family of pairs $(S,Z)$ in which $S\subseteq V(G)$ has at most $2b$ vertices and the second coordinate is either a set of at most $2b'$ vertices of $G'$ or a vertex $z\in V(G)$. Each vertex of $G$ lies in $S$ or equals $z$ for at most $s^{O(1)}$ pairs of $\mathcal Z$.
\item\label{it:arcs} In one of the two graphs, whose bound in~\ref{it:graphs-deg} we call $b_E$, each vertex $x$ has a set $E_x$ of at most $q^{1000}b_E$ other vertices of that graph, and each vertex lies in at most $b_E/q$ of these sets. Conditions~\ref{it:graphs-deg}--\ref{it:graphs-tests} refer to the original graphs $G$ and $G'$, before the edges $xy$ with $y\in E_x$ are added.
\end{enumerate}
Then there is a packing $\pi\colon V(G)\to V(G')$ with the following properties.
\begin{enumerate}[label=\upshape(\roman*)]
\item $\pi$ avoids the forbidden assignments.
\item $\pi$ remains a packing after adding all the edges $xy$ with $y\in E_x$ of~\ref{it:arcs}.
\item Every $(S,Z)\in\mathcal Z$ satisfies
\begin{equation}\label{eq:graphs}
                          |\pi(S)\cap Z|\le(\log s)^2 ,
\end{equation}
where for a pair with a vertex $z$ we take $Z=N_{G'}(\pi(z))$ in the original graph $G'$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:obstruction} from Lemma~\ref{lem:graphs}]
Let $G$ be the graph of smaller maximum degree, breaking ties arbitrarily, and let $G'$ be the other graph. We apply Lemma~\ref{lem:graphs} with the maximum degrees as the bounds in~\ref{it:graphs-deg}, $N=n$, $s=d+1$ and
\[
          \zeta=\zeta'=\delta^2,\qquad q=\delta^{10}=d^{-1/10000},
\]
with no forbidden assignments, $\mathcal Z=\varnothing$ and all $E_x=\varnothing$. Then $\delta^2\le(\log s)^{-2}$ and $q\ge s^{-1/1000}$. Condition~\ref{it:graphs-deg} holds, since the bound for $G$ is $d<s$, the product of the bounds is $db\le n$, and $q^{-1000}=d^{1/10}\le d$.
As the graphs do not pack, one inequality in~\ref{it:graphs-tri} fails. We call the graph whose average appears in that inequality $H$, and the other graph $F$. This yields the strict inequality in~\eqref{eq:failedaverage}, and the other two follow from the maximum degrees and $db\le n$.
\end{proof}

The lower bounds on $b$ and $b'$ in~\ref{it:graphs-deg} cannot be dropped. For large even $N$ the star $K_{1,N-1}$ and a perfect matching of order $N$ do not pack, although both graphs are triangle-free, so that~\ref{it:graphs-tri} holds, and the maximum degrees have product $N-1$. Indeed, the image of the center has a partner in the matching, and the vertex sent to this partner is a neighbor of the center.

Sections~\ref{sec:many} and~\ref{sec:color} also use the forbidden assignments and~\ref{it:graphs-tests}, and only Section~\ref{sec:many} uses~\ref{it:arcs}. The forbidden assignments and the family $\mathcal Z$ allow us to obtain colorings. If $G'$ consists of disjoint cliques of prescribed sizes, then the preimages of the cliques under a packing are independent sets of these sizes in $G$. Forbidding all assignments from a vertex to a clique then forbids a color at the vertex, and for a clique $Z$, $|\pi(S)\cap Z|$ counts the vertices of $S$ of its color. In Section~\ref{sec:many} one packing gives both a partial packing and a coloring, and the sets $E_x$ prevent conflicts between these two choices.

The bound~\eqref{eq:graphs} is weak compared with a random bijection. For a pair of $\mathcal Z$ with a given set $Z$, a uniform random bijection $\pi$ has $\E|\pi(S)\cap Z|=|S||Z|/N\le4bb'/N\le5$. For a pair with a vertex $z$, \eqref{eq:graphs} bounds the intersection with a neighborhood that depends on $\pi$. We may discard pairs with $S=\varnothing$ throughout.

To prove Lemma~\ref{lem:graphs}, we split $V(G)$ and $V(G')$ into paired blocks of equal sizes and allow only assignments within the square arrays between paired blocks. As edges may join distinct blocks, we choose the entries of all arrays together.

\subsection{The problem on arrays}
Consider finitely many square arrays. An array of order $m$ has $m$ rows and $m$ columns, and each entry lies on two \emph{lines}, its row and its column. Distinct arrays have no common line.

Some entries are \emph{forbidden}, and the remaining entries are \emph{allowed}. We are also given a symmetric \emph{incompatibility} relation on entries sharing no line. For each entry $e$, let $\I(e)$ be the set of entries incompatible with $e$.

A uniform permutation in each array, chosen regardless of forbidden entries and incompatibilities, contains each entry $i$ of an array of order $m$ with probability $\mu_i=1/m$. For a set $S$ of entries, we write $\mu(S)=\sum_{i\in S}\mu_i$, the expected number of chosen entries in $S$ in this unrestricted experiment. Thus $\mu(L)=1$ for every line $L$. We also want only a small number of chosen entries in each member of a given family $\mathcal T$ of sets of entries.

Two chosen entries rule out the same entry $e$ only if both lie in $\I(e)$, share no line and are compatible. We give each ordered pair $(i,i')$ of entries the weight $\mu_i\mu_{i'}$. The ordered pairs of entries of $\I(e)$ that share no line and are compatible then have total weight $\mu(\I(e))^2$ minus the weight of the pairs sharing a line, which will be negligible, and minus the weight
\begin{equation}\label{eq:gain}
  \Lambda_e=\sum_{i\in\I(e)}\mu_i\,\mu(\I(e)\cap\I(i))
\end{equation}
of the incompatible pairs, forbidden entries included.

For example, for graphs $H$ and $F$ on $n>0$ vertices, consider a single array with rows $V(H)$ and columns $V(F)$, in which $(y,v)$ and $(y',v')$ are incompatible when $yy'\in E(H)$ and $vv'\in E(F)$. Then for $e=(x,u)$,
\[
  \I(e)=N_H(x)\times N_F(u),\qquad \Lambda_e=\frac{t_H(x)t_F(u)}{n^2}.
\]
If $\Delta(H)\Delta(F)\leq n$, then $\Lambda_e\leq 1$, and $\Lambda_e\leq 1-\delta$ for $d>0$ whenever $x\in L_\delta(H)$ or $u\in L_\delta(F)$. Averaging $\Lambda_{(x,u)}$ over $u\in V(F)$ gives $t_H(x)\bar t_F/n^2$, and averaging over $x\in V(H)$ gives $\bar t_Ht_F(u)/n^2$. These are the two averages bounded in~\ref{it:graphs-tri}, with $H$ and $F$ in place of $G$ and $G'$.

For the entry $e$ in row $x$ and column $v$, we write $\Lambda_{xv}=\Lambda_e$. As the lines left uncovered by the random rounds in Section~\ref{sec:choice} may be any rows and columns, we need many columns $v$ of each array with $\Lambda_{xv}\le1-\zeta/4$ for every row $x$ at once, and likewise many rows. In~\ref{it:array-gain}, we therefore take, within each array, the maximum over the rows \emph{before} averaging over the columns, and vice versa.

\begin{lemma}\label{lem:placement}
Let $0<1/s\ll1$, let $0<\zeta,\zeta'\le(\log s)^{-2}$, and suppose that $q=\min\{\zeta,\zeta'\}^5\ge s^{-1/1000}$. Consider finitely many square arrays with forbidden entries, an incompatibility relation and $\mu$ as above, and a finite family $\mathcal T$ of sets of entries. Suppose that the following hold.
\begin{enumerate}[label=\upshape(A\arabic*)]
\item\label{it:array-size} Every array has order at least $q^{-100}$ and at most $s^{O(1)}$. Each entry belongs to at most $s^{O(1)}$ members of $\mathcal T$.
\item\label{it:array-T} For every $S\in\mathcal T$ and every line $L$,
\[
                    \mu(S)\le 10,\qquad \mu(S\cap L)\le q^{100}.
\]
\item\label{it:array-forbid} The fraction of forbidden entries is at most $\zeta^5/2$ on each row and $\zeta'^5/2$ on each column.
\item\label{it:array-inc} For every entry $e$ and every array $B$, viewed as the set of its entries,
\[
            \mu(\I(e))\le1+q/2,\qquad
            \mu(\I(e)\cap B)\le q^{100}.
\]
\item\label{it:array-gain} In every array of order $m$, the quantities $\Lambda_{xv}$ of~\eqref{eq:gain} satisfy
\begin{equation}\label{eq:linegain}
    \frac1m\sum_v\max_x\Lambda_{xv}\le1-\zeta/2,\qquad
    \frac1m\sum_x\max_v\Lambda_{xv}\le1-\zeta'/2 .
\end{equation}
\end{enumerate}
Then there is a set of allowed entries with exactly one entry on each line, no two incompatible, and at most $(\log s)^2$ entries in each member of $\mathcal T$.
\end{lemma}

Counting the forbidden entries along the rows or along the columns in~\ref{it:array-forbid} shows that at most a fraction $\min\{\zeta^5,\zeta'^5\}/2=q/2$ of each array is forbidden. The first bound in~\ref{it:array-inc} limits the expected number of chosen entries incompatible with $e$ over \emph{all} arrays in the unrestricted experiment. The second says that for each array $B$ of order $m$, at most $q^{100}m$ entries of $B$ are incompatible with $e$, whichever array contains $e$. It is this second bound that allows us to estimate all rectangles of $B$ at once.

\subsection{Random bijections}\label{subsec:events}
We choose the blocks, and later a sample and the colors, by random bijections. As the number of arrays may exceed every fixed power of $s$, a union bound over the bad events is too weak. Instead we bound, for each position or value of a random bijection, the sum of bounds on the probabilities of the bad events that use it, and the next two lemmas show that this suffices. We give the argument of the lopsided local lemma of Erd\H{o}s and Spencer~\cite{ES91} with a separate bound $p_E$ for each event, which may exceed the unconditional probability of $E$.

\begin{lemma}\label{lem:lll}
Let a graph be given on a finite family of events, and write $E'\sim E$ when $E'$ and $E$ are adjacent. Suppose that for every event $E$, conditional on avoiding any collection of events distinct from $E$ and not adjacent to $E$, the probability of $E$ is at most $p_E$ whenever this conditional probability is defined. If
\begin{equation}\label{eq:lll}
  p_E\leq 1/4,\qquad \sum_{E'\sim E}p_{E'}\leq 1/4\qquad\text{for every } E,
\end{equation}
then with positive probability none of the events occurs.
\end{lemma}
\begin{proof}
Write $A_S$ for the event that none of the events in $S$ occurs. For $E\notin S$ with $\Pr(A_S)>0$, we show by induction on $|S|$ that $\Pr(E\mid A_S)\le 2p_E$. Let $T$ consist of the nonneighbors of $E$ in $S$. If $T=S$, the hypothesis gives the bound $p_E$, including when $S$ is empty. Otherwise $\Pr(A_T)>0$, and induction applied to each $E'\in S\setminus T$ yields
\[
   \Pr(A_S\mid A_T)\ge 1-\sum_{E'\in S\setminus T}\Pr(E'\mid A_T)
                        \ge 1-2\sum_{E'\sim E}p_{E'}\ge 1/2 .
\]
Thus $\Pr(E\mid A_S)\le\Pr(E\mid A_T)/\Pr(A_S\mid A_T)\le 2p_E$. Taking the events in any order, we avoid each with probability at least $1-2p_E\ge1/2$ given that the earlier ones are avoided. Hence each conditional probability is defined and the final probability is positive.
\end{proof}
For events determined by independent random variables, joining two events that depend on a common variable gives the conditional bound of Lemma~\ref{lem:lll} with $p_E=\Pr(E)$.

For bijections, even events that specify disjoint sets of assignments may be dependent. The following swap argument gives the conditional bound we need, also with the restrictions on individual positions that arise in Section~\ref{sec:bijections}.

\begin{lemma}\label{lem:swap}
Let independent random bijections be given, one for each of several pairs of equally large sets of positions and values, each uniform among the bijections that assign to every position $p$ a value in its list $L_p$. In each bijection let $r$ be the number of restricted positions, those whose lists omit some values, and suppose that all lists have more than $r$ values.

Let each event of a finite family specify partial bijections respecting the lists, and let two events be adjacent if they share a position or a value in the same bijection. Let the assignments of each event $E$ be ordered, and for an assignment $p\mapsto v$ of $E$ let $t$ be the number of earlier assignments of $E$ in the bijection of $p$. If all denominators are positive, then
\[
              p_E=\prod_{p\mapsto v}\frac{1}{|L_p|-r-t},
\]
with $r$ for the bijection of $p$, bounds the conditional probability of $E$ as required in Lemma~\ref{lem:lll}. For unrestricted lists, $p_E$ is the probability of $E$.
\end{lemma}
\begin{proof}
Such bijections exist, as we can fill the restricted positions first. We impose the assignments of $E$ one at a time, conditioning on avoiding the given events not adjacent to $E$ and on the assignments imposed so far. If no outcome remains, the required bound for $E$ is immediate. Otherwise the remaining outcomes are equally likely. Let $p\mapsto v$ be the next assignment and consider an outcome in which it holds. Of the $|L_p|$ positions holding a value allowed at $p$, at most $r$ are restricted and at most $t$ are fixed by earlier assignments. We choose any of the remaining positions and swap its value with $v$, allowing the identity swap if the chosen position is $p$.

The new outcome still respects the earlier assignments, and also the lists, as the chosen position is unrestricted unless it is $p$. Each changed assignment uses $p$ or $v$, which no avoided event uses, so the new outcome still avoids these events. The new position of $v$ identifies the choice, and reversing the swap recovers the original outcome. This injection shows that at most a fraction $1/(|L_p|-r-t)$ of the remaining outcomes satisfy $p\mapsto v$, and we multiply these bounds over the assignments.
\end{proof}
For a related use of swaps in random perfect matchings of dense bipartite graphs, see Coulson and Perarnau~\cite{CP19}.

\subsection{A bound for random permutations}\label{subsec:moments}
The following moment bound for a random permutation needs only a bound on the conditional expectation when further values are prescribed.

\begin{lemma}\label{lem:moments}
Let $\sigma$ be a uniform random permutation and let $X$ be a sum of nonnegative terms, each determined by the values of $\sigma$ at one or two fixed positions. Let $0<\eta\le 1/2$ and $\ell=\lceil\eta^{-2}\rceil$. Suppose that the conditional expectation of $X$ is at most $\nu$ whenever the values in a set of at most $3\ell$ positions are prescribed, consistently with a permutation. Then, conditional on any prescription of the values in a set of at most $\ell$ positions, consistent with a permutation,
\[
           \Pr\bigl(X>\nu+\eta(1+\nu)\bigr)\le \exp(-1/(2\eta)).
\]
\end{lemma}

\begin{proof}
We expand $X^\ell$ as a sum of products of $\ell$ terms of $X$, chosen in order with repetitions allowed. A product of at most $\ell-1$ terms is determined by the values at the positions of these terms, at most $2(\ell-1)$ of them. Together with the initial prescription these are at most $3\ell$ positions, so given their values the conditional expectation of $X$, the sum over the next term, is at most $\nu$. As the terms are nonnegative, this yields $\E X^\ell\le \nu\,\E X^{\ell-1}$, with both expectations conditional on the initial prescription. Repeating the argument, we obtain $\E X^\ell\le \nu^\ell$. If $\nu=0$ then $X=0$ almost surely. Otherwise, since $\nu+\eta(1+\nu)\ge(1+\eta)\nu$ and $(1+\eta)^{-\ell}\le \exp(-1/(2\eta))$, Markov's inequality yields the bound.
\end{proof}

To check the hypothesis on the expectation, we may impose a prescribed value by swapping it into its position. The result is a uniform permutation with that prescription, since the other values remain in uniform random order. Doing this successively for distinct positions and values keeps each earlier prescription.

\subsection{Choosing the blocks}\label{subsec:graphsproof}

\begin{proof}[Proof of Lemma~\ref{lem:graphs}]
We choose the blocks at random so that the arrays between corresponding blocks satisfy Lemma~\ref{lem:placement} with the same $\zeta,\zeta'$ and $q$. As the number of blocks is not bounded in terms of $s$, we first show that it suffices to check the bounds one block at a time. The main estimates then compare $\mu$ of rectangles and the quantities $\Lambda_e$ with their values for the single array $V(G)\times V(G')$. Finally we forbid a few more entries to prevent conflicts involving the extra edges.

Let $G^+$ and $G'^+$ be obtained from $G$ and $G'$ by adding the edges $xy$ with $y\in E_x$ of~\ref{it:arcs}, where we take the $E$-sets to be empty in the graph for which~\ref{it:arcs} supplies none. Set $c=\lceil q^{-200}\rceil$. As $N\ge bb'/(1+q/4)\ge q^{-2000}/2$ by~\ref{it:graphs-deg}, we may partition $[N]$ into $\lfloor N/c\rfloor$ intervals of sizes $m_j\in[c,2c]$. We call the elements of $[N]$ \emph{positions}. We choose independent uniform bijections $\sigma\colon[N]\to V(G)$ and $\sigma'\colon[N]\to V(G')$, and let $U_j$ and $V_j$ be the images of the $j$-th interval under $\sigma$ and $\sigma'$. The arrays are the sets $U_j\times V_j$, and only their entries are possible assignments. An entry is forbidden if it is a forbidden assignment of Lemma~\ref{lem:graphs}. Two entries $(x,v)$ and $(y,w)$ are incompatible if $xy\in E(G)$ and $vw\in E(G')$. The family $\mathcal T$ consists of the sets of entries of $S\times Z$ in the arrays, for each pair $(S,Z)\in\mathcal Z$ with a given set $Z$, and for each pair with a vertex $z\in U_{j'}$ and each $v\in V_{j'}$, with $Z=N_{G'}(v)$.

\parhead{Linked blocks.}
To apply Lemma~\ref{lem:lll}, we record the dependencies between blocks in a graph $G^*$. Let $G^*$ be the graph on $V(G)$ obtained from $G^+$ by making $S$ a clique for each pair $(S,Z)\in\mathcal Z$ with a given set $Z$, and $S\cup\{z\}$ a clique for each pair with a vertex $z$. The extra neighbors in $G^+$ contribute at most $(q^{1000}+1/q)b$ to each degree. Each vertex is in only $s^{O(1)}$ of the cliques just added, each of order at most $2b+1$. Thus $\Delta(G^*)\le s^{O(1)}$ by~\ref{it:graphs-deg}--\ref{it:arcs}. We call indices $j$ and $j'$ \emph{linked} if $j=j'$ or an edge of $G^*$ joins $U_j$ to $U_{j'}$. Whatever the blocks, each index is linked to $s^{O(1)}$ others.

\parhead{The bounds at a block.}
For $S\subseteq V(G)$ and $Z\subseteq V(G')$, the sum of $\mu_i$ over the entries $i$ of $S\times Z$ in the arrays is
\begin{equation}\label{eq:blockmass}
        \sum_{j'}\frac{|S\cap U_{j'}|\,|Z\cap V_{j'}|}{m_{j'}}.
\end{equation}
We interpret each $O(q^2)$ in a one-sided bound as a sufficiently large fixed constant times $q^2$. The bounds at $j$ are as follows.
\begin{enumerate}[label=\upshape(J\arabic*),leftmargin=*]
\item\label{it:blocklinear} The average of $t_G/b^2$ over $U_j$ exceeds its average over $V(G)$ by at most $O(q^2)$, and likewise for $t_{G'}/(b')^2$ over $V_j$. For each vertex of $U_j$, the fraction of forbidden assignments to $V_j$ exceeds that to $V(G')$ by at most $O(q^2)$, and likewise for the vertices of $V_j$.
\item\label{it:blockedges} For every $j'$ linked to $j$, each of $G^+[U_j\cup U_{j'}]$ and $G'^+[V_j\cup V_{j'}]$ has at most $q^{-10}$ edges.
\item\label{it:blocktest} For every pair of $\mathcal Z$ whose set $S$ intersects $U_j$, we have $|S\cap U_j|\le q^{-10}$, and if the pair has a given set $Z$, also $|Z\cap V_j|\le q^{-10}$.
\item\label{it:blockrect} Let $(S,Z)$ be one of the following:
\begin{itemize}[leftmargin=*]
 \item a pair of $\mathcal Z$ with a given set $Z$, with $S$ intersecting $U_j$;
 \item the set $S$ of a pair of $\mathcal Z$ with a vertex $z\in U_{j'}$, with $S$ intersecting $U_j$, and $Z=N_{G'}(v)$ for some $v\in V_{j'}$;
 \item $S=N_G(x)$ and $Z=N_{G'}(v)$ for some $(x,v)\in U_j\times V_j$.
\end{itemize}
If $|S\cap U_{j''}|\le q^{-10}$ for every $j''$, then~\eqref{eq:blockmass} is at most $|S||Z|/N+O(q^2)$.
\item\label{it:blockpairs} Every $(x,v)\in U_j\times V_j$ such that $|N_G(x)\cap U_{j''}|\le q^{-10}$ for every $j''$ satisfies $\Lambda_{xv}\le t_G(x)t_{G'}(v)/N^2+O(q^2)$.
\item\label{it:blockextra} Suppose that some $E_x$ is nonempty. For $x\in V(G)$ let $L(x)=E_x$ if the sets $E_x$ lie in $G$, and $L(x)=N_G(x)$ otherwise. We define $L'(v)$ for $v\in V(G')$ in the same way, and let $L(U_j)=\bigcup_{x\in U_j}L(x)$ and $L'(V_j)=\bigcup_{v\in V_j}L'(v)$. Then at most $q^{-10}$ indices $j'\ne j$ satisfy both
\[
                 U_{j'}\cap L(U_j)\ne\varnothing,\qquad
                 V_{j'}\cap L'(V_j)\ne\varnothing .
\]
\end{enumerate}

\parhead{One block at a time.}
The bounds at $j$ are determined by the blocks $U_{j'}$ and $V_{j'}$ with $j'$ linked to $j$. Indeed, each set $S$ in~\ref{it:blockrect}, or $S\cup\{z\}$, is $N_G(x)$ with $x\in U_j$, as in~\ref{it:blockpairs}, or a clique of $G^*$ intersecting $U_j$, and $L(x)\subseteq N_{G^*}(x)$ in~\ref{it:blockextra}. These blocks also determine which indices are linked to $j$, since they contain all $G^*$-neighbors of the vertices of $U_j$. Let $F_j$ be the event that at least one of the bounds at $j$ fails. A \emph{prescription} fixes the value of $\sigma$ or of $\sigma'$ at one position. We claim that it suffices to show that
\begin{equation}\label{eq:rootfail}
  \Pr(F_j\mid\text{at most three prescriptions})=s^{-\omega(1)}
\end{equation}
uniformly in $j$ and in the consistent prescriptions. Here $s^{-\omega(1)}$ denotes a bound smaller than every fixed inverse power of $s$.

To prove the claim, we split $F_j$ into disjoint events, each specifying $\sigma$ and $\sigma'$ on the intervals of the indices linked to $j$, and join two events if they share a position or a value of the same bijection, as in Lemma~\ref{lem:swap} with unrestricted lists. Each event uses at least one and at most $s^{O(1)}$ positions and values. By Lemmas~\ref{lem:swap} and~\ref{lem:lll} with $p_E=\Pr(E)$, it therefore suffices that the events using any given position or value have total probability $s^{-\omega(1)}$. The events that use a given position in the $j'$-th interval come from the events $F_j$ with $j$ linked to $j'$, so their probabilities sum to
\[
                     \sum_j \Pr(F_j\text{ and $j$ is linked to $j'$}).
\]
For a given value, we prescribe its position, bound the same sum conditionally on this prescription and average over the position, which uses one of the three prescriptions allowed in~\eqref{eq:rootfail}.

The term $j=j'$ is $s^{-\omega(1)}$ by~\eqref{eq:rootfail}. For $j\ne j'$, we sum over the edges of $G^*$ that may join $U_j$ to $U_{j'}$, prescribing the positions of their two ends, which uses the other two prescriptions. By~\eqref{eq:rootfail}, the probability that such a prescription holds and $F_j$ occurs is at most $s^{-\omega(1)}$ times the probability of the prescription. Summed over $j\ne j'$, the probabilities of these prescriptions give the expected number of edges of $G^*$ leaving $U_{j'}$, which is at most $m_{j'}\Delta(G^*)=s^{O(1)}$ even given the first prescription. Hence the events using any position or value have total probability $s^{-\omega(1)}$, and with positive probability no event $F_j$ occurs. This proves the claim.

\parhead{Bounds within and between blocks.}
To prove~\eqref{eq:rootfail}, we fix at most three consistent prescriptions. To determine the sets or functions in a bound, we may expose a bounded number of further positions or values, which we keep fixed when we estimate conditional expectations. We apply Lemma~\ref{lem:moments} with $\eta=q^2$, which needs bounds on the expectation after $O(q^{-4})$ prescriptions. Since $1/q\ge(\log s)^{10}$, the failure probability is $s^{-\omega(1)}$ even after a union bound over $s^{O(1)}$ choices. We use the lemma in the following two forms, each with failure probability $s^{-\omega(1)}$.
\begin{enumerate}[label=\upshape(\alph*),leftmargin=*]
\item A sum of nonnegative terms, each determined by one or two positions, is at most $q^{-10}$ if its conditional expectation after any $O(q^{-4})$ prescriptions is $O(q^{-8})$.
\item A sum of nonnegative contributions of single positions, each at most $q^{100}$, whose expectation under a uniform bijection is $O(1)$, exceeds this expectation by at most $O(q^2)$. Indeed, a swap changes the sum by at most $2q^{100}$, so imposing the prescriptions changes its expectation by $o(q^2)$.
\end{enumerate}

The averages and fractions in~\ref{it:blocklinear} are sums of contributions of single positions, each at most $1/m_j\le q^{100}$, so (b) yields~\ref{it:blocklinear}. For the fraction at a vertex, we first expose the value at its position.

For~\ref{it:blockedges}, to find the indices $j'\ne j$, we expose $\sigma(p)$ for a position $p$ in the $j$-th interval and the position of the $G^*$-neighbor of $\sigma(p)$ of a given rank in a fixed ordering, which determines $j'$. We take a union bound over the $s^{O(1)}$ choices of $p$ and of the rank, with the same bound for every outcome of these exposures. We express the number of edges as a sum over pairs of positions. After $O(q^{-4})$ prescriptions, only $O(q^{-8})$ pairs have both values prescribed. For every other pair, the two values are adjacent with probability $O(q^{999})$, since $b,b'\le2q^{1000}N$ by~\ref{it:graphs-deg}, so that the maximum degrees of $G^+$ and $G'^+$ are $O(q^{999}N)$ by~\ref{it:arcs}, and $q^{-4}=o(N)$. These $O(c^2)$ pairs therefore contribute $O(c^2q^{999})=o(1)$ to the expectation, and (a) yields~\ref{it:blockedges}.

For~\ref{it:blocktest}, we take each position in the $j$-th interval, expose only its value under $\sigma$, sum the failure probabilities over the $s^{O(1)}$ pairs of $\mathcal Z$ whose set $S$ contains this value, and then average over the value. After the prescriptions, for each such pair, the conditional expectation of either intersection size is $O(q^{-4})+O(cq^{1000})$, since $|S|$ and $|Z|$ are $O(q^{1000}N)$ by~\ref{it:graphs-deg} and~\ref{it:graphs-tests}, and (a) yields~\ref{it:blocktest}.

\parhead{Rectangles.}
We now prove~\ref{it:blockrect} by comparing~\eqref{eq:blockmass} with its expectation $|S||Z|/N$ under a uniform $\sigma'$, and then derive~\ref{it:array-T} and~\ref{it:array-inc}. We fix $\sigma$ for the remaining bounds. The restriction on $S$ in~\ref{it:blockrect} depends only on $\sigma$, so $\sigma'$ is still uniform subject to its prescriptions. Under this restriction, each position contributes at most $q^{-10}/c\le q^{100}$ to~\eqref{eq:blockmass}. As also $|S||Z|/N\le4bb'/N=O(1)$, (b) yields~\ref{it:blockrect}, also when we first expose a value of $\sigma'$ to determine $Z$. There are $s^{O(1)}$ pairs and positions to consider.

Once $\sigma$ and $\sigma'$ avoid every event $F_{j'}$, the restriction in~\ref{it:blockrect} holds by~\ref{it:blocktest} for the sets $S$ of $\mathcal Z$ and by~\ref{it:blockedges} for $S=N_G(x)$ with $x\in U_j$. For a member of $\mathcal T$ given by $S\times Z$, if $S$ intersects $U_{j''}$, then $|S\cap U_{j''}|\le q^{-10}$ by~\ref{it:blocktest}, and $|Z\cap V_{j''}|\le q^{-10}$ by~\ref{it:blocktest} for a given set $Z$ and by~\ref{it:blockedges} for $Z=N_{G'}(v)$ with $v\in V_{j'}$, since $j''$ is linked to $j'$. Thus $\mu$ is at most $4bb'/N+O(q^2)\le 5$ on each member of $\mathcal T$ and at most $q^{-10}/c\le q^{100}$ on its intersection with each line, which gives~\ref{it:array-T}. Each pair of $\mathcal Z$ gives at most $2c$ members of $\mathcal T$, so by~\ref{it:graphs-tests} each entry belongs to $s^{O(1)}$ members of $\mathcal T$.

For each entry $e=(x,v)$ of $U_j\times V_j$, the entries of $N_G(x)\times N_{G'}(v)$ in the arrays form $\I(e)$. Whenever $N_G(x)$ intersects $U_{j'}$, \ref{it:blockedges} gives $|N_G(x)\cap U_{j'}|\le q^{-10}$ and $|N_{G'}(v)\cap V_{j'}|\le q^{-10}$. Thus~\ref{it:blockrect} and~\eqref{eq:blockmass} yield
\[
    \mu(\I(e))\le bb'/N+O(q^2)\le1+q/2,\qquad
    \mu(\I(e)\cap (U_{j'}\times V_{j'}))\le q^{-20}/c\le q^{100},
\]
which gives~\ref{it:array-inc}.

\parhead{Ordered pairs.}
We now prove~\ref{it:blockpairs} and then derive~\ref{it:array-gain}. Let $x\in U_j$ and $S=N_G(x)$, and assume the restriction on $S$ in~\ref{it:blockpairs}. We fix $v\in V(G')$ for now and let $Z=N_{G'}(v)$, and we define $\Lambda_e$ for $e=(x,v)$ by~\eqref{eq:gain} with the entries of $S\times Z$ in the arrays in place of $\I(e)$, also for permutations in which $v$ lies outside $V_j$. For a position $p$ in the $j'$-th interval, let $a_p=|S\cap U_{j'}|/m_{j'}$ if $\sigma'(p)\in Z$, and $a_p=0$ otherwise, so that $a_p\le q^{-10}/c\le q^{100}$ is the contribution of $p$ to~\eqref{eq:blockmass}. The contribution of an ordered pair of positions $p,p'$ to $\Lambda_e$ depends only on $\sigma'(p)$ and $\sigma'(p')$, and lies between zero and $a_pa_{p'}$.

Under a uniform $\sigma'$ the expectation of $\Lambda_e$ is at most
\[
                    \frac{t_G(x)t_{G'}(v)}{N(N-1)} .
\]
Indeed, consider an ordered edge $yy'$ of $G[S]$, with $y\in U_{j'}$ and $y'\in U_{j''}$. The entries of the rows $y$ and $y'$ correspond to the positions in the $j'$-th and $j''$-th intervals, and the products $\mu_i\mu_{i'}$ of an entry $i$ of row $y$ and an entry $i'$ of row $y'$ sum to one, as $\mu(L)=1$ for every line $L$. Equal positions contribute zero, and the values at two distinct positions form an ordered edge of $G'[Z]$ with probability $t_{G'}(v)/(N(N-1))$.

The $O(q^{-4})$ prescriptions change the expectation of $\Lambda_e$ by $o(q^2)$. Indeed, we impose them by swapping values into place as described after Lemma~\ref{lem:moments}. Only pairs containing one of the changed positions change their contribution, and before and after the swaps these pairs contribute at most
\[
            2\left(\sum_{p\ \mathrm{changed}}a_p\right)\sum_p a_p
                         \le O(q^{-4}q^{100})\sum_p a_p.
\]
The last sum has expectation $O(1)$ before and after the prescriptions, since its unconditioned expectation is $|S||Z|/N$ and each swap changes it by at most $2q^{100}$. Hence the change is $O(q^{96})=o(q^2)$, and as also $1/N=o(q^2)$, Lemma~\ref{lem:moments} yields
\[
                 \Lambda_{xv}\le t_G(x)t_{G'}(v)/N^2+O(q^2).
\]
The estimate holds also when we first expose the value $v$ at a position of the $j$-th interval. A union bound over the $m_j$ positions and the $m_j$ choices of $x$ then loses only a factor polynomial in $s$, even though $N$ can be arbitrarily large. This proves~\ref{it:blockpairs}.

Once $\sigma$ and $\sigma'$ avoid every event $F_{j'}$, the restriction in~\ref{it:blockpairs} holds for every $x\in U_j$ by~\ref{it:blockedges}. We take the maximum over $x\in U_j$ first and then average over $v\in V_j$, using~\ref{it:blocklinear} to bound the average of $t_{G'}(v)$ over $V_j$ by $\bar t_{G'}+O(q^2)(b')^2$. As $bb'/N=O(1)$, the error remains $O(q^2)$, and~\ref{it:graphs-tri} yields
\[
 \frac1{m_j}\sum_{v\in V_j}\max_{x\in U_j}\Lambda_{xv}
 \le\frac{(\max_{x\in V(G)}t_G(x))\bar t_{G'}}{N^2}+O(q^2)
 \le 1-\zeta/2.
\]
The same argument with the maximum over $v$ taken first yields the second inequality in~\eqref{eq:linegain}.

\parhead{Extra edges.}
We now prove~\ref{it:blockextra}, which bounds the number of entries that we forbid at the end to prevent conflicts involving the extra edges. An extra edge $xy$ with $y\in E_x$ lies in $G^+$ or $G'^+$, but the incompatibility relation of the arrays uses only the original graphs, as a vertex may lie in up to $b_E/q$ sets $E_x$ and its degree in the augmented graph may far exceed its bound in~\ref{it:graphs-deg}.

Suppose that some $E_x$ is nonempty, and let $\kappa=\max_x|L(x)|$ and $\kappa'=\max_v|L'(v)|$ for the sets of~\ref{it:blockextra}. By~\ref{it:graphs-deg} and~\ref{it:arcs}, we have $\kappa\kappa'\le q^{1000}bb'\le 2q^{1000}N$. At most $2c\kappa$ indices satisfy the first condition in~\ref{it:blockextra}, all of them linked to $j$. We expose the whole block $V_j$ and use $\sigma'$ on the remaining positions, uniform subject to their prescriptions. The intervals of these indices have at most $4c^2\kappa$ positions, and $L'(V_j)$ has at most $2c\kappa'$ vertices. After $O(q^{-4})$ prescriptions, the expected number of these positions whose value lies in $L'(V_j)$ is at most $O(q^{-4})+O(c^3\kappa\kappa'/N)=O(q^{-4})$. By (a), this number is at most $q^{-10}$, and so is the number of such indices $j'$.

We fix $\sigma$ and $\sigma'$ such that no event $F_j$ occurs. If some $E_x$ is nonempty, we also forbid $(x,v)\in U_j\times V_j$ if some array contains an entry of $L(x)\times L'(v)$. By~\ref{it:blockextra}, only $U_j\times V_j$ and at most $q^{-10}$ other arrays contain such entries. For such an entry $(y,w)$ of $U_{j'}\times V_{j'}$, the pairs $xy$ and $vw$ are edges of $G^+[U_j\cup U_{j'}]$ and of $G'^+[V_j\cup V_{j'}]$. Hence, by~\ref{it:blockedges}, the number of entries of $U_j\times V_j$ forbidden in this way is at most
\[
                       (1+q^{-10})(2q^{-10})^2=o(qc),
\]
a fraction $o(q)$ of each line. Avoiding these entries prevents every conflict that involves an extra edge: if $xy\in E(G^+)$ and $vw\in E(G'^+)$ with $y\in E_x$ or $w\in E_v$, after interchanging the two entries if necessary, then $(y,w)\in L(x)\times L'(v)$.

By~\ref{it:blocklinear}, the assignments forbidden in Lemma~\ref{lem:graphs} form a fraction at most $\zeta^5/4+O(q^2)$ of each row and $\zeta'^5/4+O(q^2)$ of each column. Together with the fraction $o(q)$ above, this gives~\ref{it:array-forbid}, since $q\le\zeta^5,\zeta'^5$. As also $q^{-100}\le m_j\le2c=s^{O(1)}$, all the hypotheses of Lemma~\ref{lem:placement} hold.

Lemma~\ref{lem:placement} yields allowed entries, one on each line and no two incompatible. They form a packing $\pi$ that avoids the forbidden assignments and, by the entries forbidden above, remains a packing after adding the edges of~\ref{it:arcs}. For each pair of $\mathcal Z$ the entries of $S\times Z$ in the arrays form a member of $\mathcal T$, with $Z=N_{G'}(\pi(z))$ for a pair with a vertex $z$. Thus the bound $(\log s)^2$ on the members of $\mathcal T$ yields~\eqref{eq:graphs}.
\end{proof}

\section{Choosing one entry on each line}\label{sec:choice}

To prove Lemma~\ref{lem:placement}, we first choose by random rounds a set $M$ of allowed entries with at most one entry on each line and no two incompatible. Then we cover the remaining lines by switches, each replacing three members of $M$ by four new entries.

\subsection{What we need from the random rounds}\label{subsec:placementproof}

If there are no arrays, the conclusion is immediate. We assume the hypotheses of Lemma~\ref{lem:placement} with at least one array, and we discard the empty members of $\mathcal T$, for which all our bounds hold trivially. Recall that $q=\min\{\zeta,\zeta'\}^5$ and $\zeta,\zeta'\le(\log s)^{-2}$, and that by~\ref{it:array-size}, $\mu_i=1/m\le q^{100}$ and $1/\mu_i\le s^{O(1)}$ for each entry $i$ of an array of order $m$.

We add to $\mathcal T$ every nonempty set $\I(i)$ and, for each array, the set of entries of a fixed permutation matrix. The sets $\I(i)$ will let us bound the incompatibilities between switches, and the permutation matrices the number of uncovered lines. These sets satisfy~\ref{it:array-T}, the sets $\I(i)$ by~\ref{it:array-inc} and the permutation matrices as $1/m\le q^{100}$. Every member $S$ of $\mathcal T$ has $\mu(S)=O(1)$, and hence $s^{O(1)}$ entries. By~\ref{it:array-size} and symmetry, each entry belongs to $s^{O(1)}$ members of $\mathcal T$.

We call a column $v$ \emph{good} if $1-\Lambda_{xv}\ge\zeta/4$ for every row $x$ of its array, and a row $x$ \emph{good} if $1-\Lambda_{xv}\ge\zeta'/4$ for every column $v$ of its array, with $\Lambda_{xv}$ as in~\eqref{eq:gain}. An array of order $m$ has at least $\zeta m/4$ good columns and $\zeta'm/4$ good rows. Indeed, by~\ref{it:array-gain} the average of $\min_x(1-\Lambda_{xv})$ over the columns $v$ is at least $\zeta/2$, and each term is at most one. The same holds for rows.

Given a set $M$ of entries, we call a line \emph{covered} if it contains a member of $M$, and we let $\mathcal A(M)$ consist of all allowed entries, on covered lines or not, incompatible with no member of $M$. We need entries of $\mathcal A(M)$ even on two covered lines, as each switch adds two such entries, and members of $M$ on a good row and a good column, as each switch removes one such member.

\begin{lemma}\label{lem:retain}
Under the hypotheses of Lemma~\ref{lem:placement}, with $\mathcal T$ enlarged by the nonempty sets $\I(i)$ and, for each array, the set of entries of a fixed permutation matrix, there is a set $M$ of allowed entries, no two sharing a line or incompatible, with at most $(\log s)^2/2$ entries in each member of $\mathcal T$, such that the following hold.
\begin{enumerate}[label=\upshape(\roman*),leftmargin=*]
\item\label{eq:uncovered} For every $S\in\mathcal T$,
\[
    \sum_{\text{uncovered rows }L}\mu(S\cap L)=O(\zeta^5),\qquad
    \sum_{\text{uncovered columns }L}\mu(S\cap L)=O(\zeta'^5).
\]
\item\label{it:outerfree} In each array of order $m$, each row contains $\Omega(\zeta m)$ and each column $\Omega(\zeta'm)$ entries of $\mathcal A(M)$, and $\Omega(\zeta\zeta'm)$ members of $M$ lie in a good row and a good column.
\item\label{it:cutfree} In each array of order $m$, every rectangle $P\times Q$ contains at least
\[
    \begin{cases}
        c_1 \zeta|P||Q|-O(qm^2)&\text{if all columns in $Q$ are good},\\
        c_1 \zeta'|P||Q|-O(qm^2)&\text{if all rows in $P$ are good}
    \end{cases}
\]
entries of $\mathcal A(M)$, where $c_1>0$ is an absolute constant.
\end{enumerate}
\end{lemma}

An array of order $m$ has $O(qm)$ uncovered rows and as many uncovered columns. Indeed, for the set $S$ of entries of its fixed permutation matrix, $\mu(S\cap L)=1/m$ for each line $L$ of the array, so~\ref{eq:uncovered} bounds these numbers by $O(\min\{\zeta^5,\zeta'^5\}m)=O(qm)$.

\subsection{Hits on each set}\label{subsec:hits}
For the switches and in each round, we keep the number of entries chosen from each $S\in\mathcal T$ small by adding bad events to an application of Lemma~\ref{lem:lll}. The independent variables will be the switches of Section~\ref{subsec:switches}, one for each matched pair of uncovered lines, or the individual proposals of a single round.

Let $\ell=\lceil\log s\rceil$.

\begin{lemma}\label{lem:hits}
Under the hypotheses of Lemma~\ref{lem:placement}, with $\mathcal T$ enlarged as in Lemma~\ref{lem:retain}, let a finite family of independent random variables be given, each adding or proposing entries only in its own array. A variable \emph{hits} $S\in\mathcal T$ if it adds or proposes an entry of $S$. Suppose the expected number of variables hitting each $S\in\mathcal T$ is at most a constant $C$. Let a finite family of bad events be given, each depending on at least one and at most $K$ of the variables, where $\ell\le K=s^{O(1)}$, such that for each variable the bad events depending on it have total probability $o(1/K)$. Then with positive probability no bad event occurs and each member of $\mathcal T$ is hit by at most $\ell-1$ variables.
\end{lemma}
\begin{proof}
To prevent $\ell$ hits on $S\in\mathcal T$, we add a bad event for each set of $\ell$ distinct variables that can each hit $S$, saying that all of them hit $S$. By independence, these events have total probability at most
\[
       \frac1{\ell!}\left(\sum_{\text{variables}}\Pr(\text{the variable hits }S)\right)^\ell
                  \le\left(\frac{\mathrm e C}{\ell}\right)^\ell=s^{-\omega(1)}
\]
for each $S$, since each set of $\ell$ distinct variables occurs $\ell!$ times in the expansion of the power. Only $s^{O(1)}$ members of $\mathcal T$ intersect the array of a given variable, so the bad events depending on it still have total probability $o(1/K)$. We join two bad events if they depend on a common variable. As each bad event depends on at least one and at most $K$ variables, both quantities in~\eqref{eq:lll} are $o(1)$, and Lemma~\ref{lem:lll} shows that with positive probability no bad event occurs, including the added ones.
\end{proof}

\subsection{Covering the remaining lines by switches}\label{subsec:switches}
\begin{proof}[Proof of Lemma~\ref{lem:placement}]
Let $M$ be as in Lemma~\ref{lem:retain}, and let $\mathcal A=\mathcal A(M)$. In each array of order $m$, we match the $O(qm)$ uncovered rows bijectively with the uncovered columns and make one switch for each matched pair.

For a matched pair $x,u$, we use the switch from Figure~\ref{fig:switch} even if $(x,u)$ itself belongs to $\mathcal A$. It has the form
\begin{equation}\label{eq:fourchange}
       (y,w),\ (p,a),\ (z,v)
             \quad\longrightarrow\quad (x,w),\ (y,a),\ (p,v),\ (z,u).
\end{equation}
The three entries on the left must belong to $M$ and the four entries on the right to $\mathcal A$. To describe the choices for $(x,w)$ and $(z,u)$, let
\[
 \begin{aligned}
     Y&=\{y:(y,w)\in M\text{ for some }w\text{ with }(x,w)\in\mathcal A\},\\
     V&=\{v:(z,v)\in M\text{ for some }z\text{ with }(z,u)\in\mathcal A\}.
 \end{aligned}
\]
Each $y\in Y$ determines $w$, and each $v\in V$ determines $z$. By~\ref{it:outerfree}, all but $O(qm)$ of the $\Omega(\zeta m)$ entries of $\mathcal A$ in row $x$ lie in covered columns, so $|Y|=\Omega(\zeta m)$, and likewise $|V|=\Omega(\zeta'm)$.

Next we need a \emph{middle entry} $(p,a)\in M$ that leaves many choices of $y$ and $v$. Let $Q$ be the set of good columns $a$ such that the number of entries of $Y\times\{a\}$ in $\mathcal A$ is less than $c_1\zeta|Y|/2$. Applying~\ref{it:cutfree} to $Y\times Q$, we obtain
\[
             c_1\zeta|Y||Q|/2\le O(qm^2),\qquad |Q|=O(qm/\zeta^2).
\]
Likewise, for at most $O(qm/\zeta'^2)$ good rows $p$, the number of entries of $\{p\}\times V$ in $\mathcal A$ is less than $c_1\zeta'|V|/2$. We call these columns and rows \emph{exceptional}. As
\begin{equation}\label{eq:smallswitch}
                      q/(\zeta^3\zeta'),\ q/(\zeta\zeta'^3)\le q^{1/5},
\end{equation}
there are $o(\zeta\zeta'm)$ exceptional lines. Hence, by~\ref{it:outerfree}, $\Omega(\zeta\zeta'm)$ members of $M$ lie on a good row and a good column, neither exceptional.

For each matched pair independently, we choose the middle entry $(p,a)$ uniformly among these members of $M$, and then, independently and uniformly, $y\in Y$ and $v\in V$ with $(y,a),(p,v)\in\mathcal A$. There are $\Omega(\zeta^2m)$ choices of $y$ and $\Omega(\zeta'^2m)$ choices of $v$.

\parhead{One switch.}
We show that a switch repeats a member of $M$ or adds two incompatible entries with probability $o(1/\ell)$, and we make this a bad event. The three lower bounds on the numbers of choices give each ordered triple $((y,w),(p,a),(z,v))$ probability $O(1/(\zeta^3\zeta'^3m^3))$. At most $3m^2$ triples repeat a member of $M$.

For each of the six pairs of new entries in~\eqref{eq:fourchange}, at most $m^2\cdot q^{100}m$ triples make them incompatible. Indeed, we group the new entries as $(x,w),(y,a)$ and $(p,v),(z,u)$. For two new entries in the same group, we fix $(y,w)$ and $(z,v)$ and vary $(p,a)$. For two in different groups, we fix $(y,w)$ and $(p,a)$ and vary $(z,v)$. In both cases one of the two is fixed and the other varies injectively, since $M$ uses each line at most once, so~\ref{it:array-inc} gives the bound. The probability of a repetition or an incompatibility is therefore
\[
                  O\left(\frac{1/m+q^{100}}{\zeta^3\zeta'^3}\right)=o(1/\ell).
\]
If the three members of $M$ are distinct, the four new entries have distinct rows and distinct columns, as $x$ and $u$ are uncovered.

\parhead{Hits and pairs of switches.}
Let $S\in\mathcal T$. We show that the expected number of switches hitting $S$ is $o(1/\ell)$, by counting the entries of $S$ added by all switches, with multiplicity. An entry $(x,w)$ with $x$ uncovered is added only by the switch for $x$, and only if this switch takes the member of $M$ in column $w$ as $(y,w)$. This has probability $O(1/(\zeta^2m))$ even given the middle entry. Likewise an entry $(z,u)$ with $u$ uncovered is added with probability $O(1/(\zeta'^2m))$. Thus, by~\ref{eq:uncovered}, the expected number of entries of $S$ added on uncovered lines is
\[
                        O(\zeta^5/\zeta^2+\zeta'^5/\zeta'^2)=O(\zeta^3+\zeta'^3).
\]
A given switch may add an entry as $(y,a)$ or as $(p,v)$. As $(y,a)$, its column determines the middle entry and its row determines $(y,w)$, giving probability $O(1/(\zeta^3\zeta' m^2))$. As $(p,v)$, its row determines the middle entry and its column determines $(z,v)$, giving probability $O(1/(\zeta\zeta'^3m^2))$. Summing both bounds over the $O(qm)$ switches in each array and the entries of $S$ there, we find that the expected number of such additions is
\[
                   O(q/(\zeta^3\zeta')+q/(\zeta\zeta'^3))\mu(S)=O(q^{1/5})
\]
by~\eqref{eq:smallswitch}. Both bounds are $o(1/\ell)$, since $q^{1/5},\zeta,\zeta'\le(\log s)^{-2}$.

For two switches, we add a bad event if they remove a common member of $M$ or an entry added by one is incompatible with an entry added by the other. We fix the outcome of one switch. Another switch uses a given member of $M$ as $(y,w)$, $(p,a)$ or $(z,v)$ with probability $O(1/(\zeta^2m))$, $O(1/(\zeta\zeta'm))$ or $O(1/(\zeta'^2m))$, so over the $O(qm)$ switches of the array the total is
\[
               O\left(q/\zeta^2+q/(\zeta\zeta')+q/\zeta'^2\right)=O(q^{3/5})=o(1/\ell).
\]
For each of the four new entries $e$ with $\I(e)\ne\varnothing$, the expected number of \emph{other} switches hitting $\I(e)\in\mathcal T$ is $o(1/\ell)$ by independence and the bound above with $S=\I(e)$. Hence the bad events depending on any one switch, including its own, have total probability $o(1/\ell)$. Applying Lemma~\ref{lem:hits} with $K=\ell$, we avoid all bad events, and each member of $\mathcal T$ is hit by at most $\ell-1$ switches.

We now make all the switches. They remove distinct members of $M$, and the new entries lie on the lines of the removed entries and on the uncovered lines. Thus every line contains exactly one entry of the resulting set. The new entries lie in $\mathcal A$, so they are allowed and incompatible with no remaining member of $M$, and as no bad event occurs, no two of them are incompatible. Each switch adds at most four entries, so each member of $\mathcal T$ contains at most $(\log s)^2/2+4\ell\le(\log s)^2$ entries of the resulting set.
\end{proof}

\subsection{One round of proposals}\label{subsec:rounds}
It remains to prove Lemma~\ref{lem:retain}. In each round the outcomes of the earlier rounds are fixed, and all expectations and probabilities refer to the independent random proposals of this round.

Let $\theta=1/100$ and $\rho=1-\theta$, and let the number $\tau$ of rounds be the least positive integer with $\rho^\tau\le q$. Thus
\[
               \tau\le100\log(1/q)+1\le(\log s)/10+1,\qquad
               \tau q^2=o(q).
\]
For each entry $i$ let $\C(i)$ consist of the entries sharing a line with $i$ or incompatible with it, including $i$ itself. By~\ref{it:array-inc}, $\mu(\C(i))=O(1)$, so $\C(i)$ has $s^{O(1)}$ entries, and by symmetry each entry belongs to $s^{O(1)}$ sets $\C(i)$.

\parhead{Retention probabilities.}
We give each allowed entry $i$ the initial weight $w_i^0=(1-2q)\mu_i$ and each forbidden entry the weight zero. With current weight $w_i$, we want to retain $i$ in this round with probability $\theta w_i$, leaving expected weight $\rho w_i$ for later rounds. Thus, after $j$ rounds, we intend to retain $i$ in the remaining $\tau-j$ rounds with probability
\[
            (\theta+\theta\rho+\cdots+\theta\rho^{\tau-j-1})w_i
                    =(1-\rho^{\tau-j})w_i .
\]
Initially this is $\lambda\mu_i$ for each allowed entry, where $\lambda=(1-\rho^\tau)(1-2q)$.

For weights $w_i$, we write $w(S)=\sum_{i\in S}w_i$, and similarly for other functions on entries. We require that after $j$ rounds
\begin{equation}\label{alt:inv}
 w_i\le \rho^{-3j}\mu_i,\qquad
 w(S)\le w^0(S)+jq^2\quad\text{for lines and members $S$ of $\mathcal T$.}
\end{equation}
These bounds imply that every line and every $\I(i)$, which is empty or belongs to $\mathcal T$, has weight at most $1-q$, since $(1-2q)(1+q/2)+\tau q^2\le1-q$ by~\ref{it:array-inc}. Hence $w(\C(i))\le3$. Also $\rho^\tau>\rho q$, so $w_i\le\rho^{-3\tau}\mu_i\le 2q^{-3}\mu_i$. The initial weights satisfy~\eqref{alt:inv} with $j=0$. We assume these bounds at the start of the next round, with $j<\tau$.

\parhead{One round.}
We order the entries arbitrarily. A proposal of $i$ succeeds if no earlier member of $\C(i)$ is proposed, whether or not that proposal succeeds. Thus success depends only on the proposals in $\C(i)$, and to make it occur with probability $\theta w_i$ we propose each $i$ independently with probability
\[
 p_i=\frac{\theta w_i}{\prod_{k<i,\ k\in\C(i)}(1-p_k)}.
\]
These are valid probabilities, since by induction the earlier probabilities in the denominator sum to at most $2\theta w(\C(i))\le6\theta$, so the product is at least $1-6\theta>1/2$ and $p_i\le2\theta w_i<1$. We retain exactly the successful proposals and write $\chi_i$ for the indicator that $i$ is retained. By independence $\E\chi_i=\theta w_i$.

The weight of $i$ for later rounds must vanish if any entry of $\C(i)$ is retained. We write $E_S$ for the event that no entry of $S$ is retained in this round, and use primes for quantities after the round. To keep the expectation $\rho w_i$, we set
\[
                w'_i=\frac{\rho w_i\one_{E_{\C(i)}}}{\Pr(E_{\C(i)})}.
\]
This is at most $\rho^{-3}w_i$, since $\Pr(E_{\C(i)})\ge1-3\theta>\rho^4$, so the first bound of~\eqref{alt:inv} is kept. When $i$ is retained, all entries of $\C(i)$ have weight zero from then on. Hence $M$ consists of allowed entries, no two sharing a line or incompatible.

Let $J_i$ indicate that $i$ was retained in the first $j$ rounds. We add to $J_i$ the probability with which we intend to retain $i$ later, and for each entry $e$ we set
\[
         \hat J_i=J_i+(1-\rho^{\tau-j})w_i,\qquad
         X_e=(1-\hat J(\I(e)))_+ .
\]
At the end $\hat J_i=J_i$, so $X_e$ indicates that $e$ is incompatible with no member of $M$. After the round, $\hat J'_i=J_i+\chi_i+(1-\rho^{\tau-j-1})w'_i$. Since $\theta+\rho(1-\rho^{\tau-j-1})=1-\rho^{\tau-j}$, linearity and the convexity of $a\mapsto(1-a)_+$ yield
\begin{equation}\label{alt:predict}
                \E\hat J'_i=\hat J_i,\qquad \E X'_e\ge X_e.
\end{equation}

\parhead{The first round.}
We show that already after the first round $\E X'_e\ge\tfrac{\theta^2}{4}(1-\Lambda_e)$ for every entry $e$. Fix an entry $e$ and let $I=\I(e)$, so that $w^0(I)\le1-q$. Two retained entries of $I$ make $\hat J'(I)$ at least two, which improves the bound $\E X'_e\ge X_e$. We write $X'_e=1-\hat J'(I)+(\hat J'(I)-1)_+$. For $i,k\in I$ with $k\notin\C(i)$, the event that $i$ and $k$ are proposed and no other entry of $I\cup\C(i)\cup\C(k)$ is proposed has probability at least $\theta^2w_i^0 w_k^0/2$. Indeed, both proposal probabilities are at least $\theta$ times the weights, and the other proposal probabilities in the union sum to at most $2\theta(1+3+3)=14\theta$. These events are disjoint for distinct pairs $\{i,k\}$, and on each of them $i$ and $k$ are retained, so $\hat J'(I)\ge2$.

We give an ordered pair $(i,k)$ in $I^2$ the weight $w^0_iw^0_k$. For each $i\in I$, the members of $I$ sharing a line with $i$ lie in its array, so they have total weight at most $q^{100}$ by~\ref{it:array-inc}. As $w^0(I)\le1$, the ordered pairs that share a line have total weight at most $q^{100}$. The incompatible ordered pairs have total weight at most $\Lambda_e$. Thus the remaining ordered pairs have weight at least $w^0(I)^2-\Lambda_e-q^{100}$, and each unordered pair occurs twice among them. As $\E\hat J'(I)=\hat J(I)\le w^0(I)$, we obtain
\begin{equation}\label{eq:oneentry}
 \begin{aligned}
 \E X'_e&\ge1-w^0(I)+\E(\hat J'(I)-1)_+\\
 &\ge 1-w^0(I)+\tfrac{\theta^2}{4}\bigl(w^0(I)^2-\Lambda_e-q^{100}\bigr)
 \ge \tfrac{\theta^2}{4}(1-\Lambda_e),
 \end{aligned}
\end{equation}
where the last step uses $1-w^0(I)\ge q$ and $1-w^0(I)^2\le2(1-w^0(I))$.

\subsection{Concentration in one round}\label{subsec:roundtail}
The next lemma bounds the probability that a quantity changed only a little by each retention and each new weight deviates from its expectation by more than $q^2$ in a round. With $h=m$, this bound is small enough for a union bound over the at most $4^m$ rectangles of an array of order $m$.

\begin{lemma}\label{lem:roundtail}
Suppose that the earlier rounds are fixed as in Section~\ref{subsec:rounds} and satisfy~\eqref{alt:inv}, and let $h$ be $1$ or the order of an array. Let $\Phi$ be determined by the outcome of the current round, and suppose that any two outcomes satisfy
\begin{equation}\label{alt:change}
  |\Delta \Phi|\le\sum_i f_i\left(|\Delta \chi_i|+|\Delta w'_i|\right),
    \qquad 0\le f_i\le q^{90}/h,\quad \sum_i w_i f_i=O(1),
\end{equation}
where $\Delta$ denotes the difference between the two outcomes, $\chi_i$ and $w'_i$ are the retention indicators and the new weights of this round, and the coefficients $f_i$ are fixed before the round. Then
\begin{equation}\label{alt:tail}
          \Pr(|\Phi-\E \Phi|>q^2)\le2\exp(-h/(2q)).
\end{equation}
\end{lemma}
\begin{proof}
We first bound the change in terms of the retentions alone. Each $w'_i$ is at most $2w_i$ and changes only if $\chi_k$ changes for some $k\in\C(i)$. Thus
\[
  |\Delta \Phi|\le \sum_k g_k|\Delta \chi_k|,\qquad
            g_k=f_k+2\sum_{i\in\C(k)}w_i f_i.
\]
As $w(\C(k))\le3$ and $k\in\C(i)$ if and only if $i\in\C(k)$, we have $\max_kg_k\le7\max_if_i$ and $\sum_kw_kg_k\le7\sum_iw_if_i$.

Next we expose the proposal indicators $Z_k$ in order. The martingale difference of $\Phi$ at $k$ is $a_k(Z_k-p_k)$, where $a_k$ is the difference between the conditional expectations of $\Phi$ for the two values of $Z_k$, and $a_k=0$ if $p_k=0$. We couple the two values of $Z_k$ by taking the same later proposals. Since retention depends on earlier proposals and not on earlier retentions, only $\chi_k$ and the retentions of later proposed members of $\C(k)$ change. Averaging over the later proposals gives
\[
          |a_k|\le g_k+\sum_{i\in\C(k)}p_i g_i .
\]
We write $\nu_k$ for the right side. As $p_i\le w_i$ and $w(\C(k))\le3$, the bounds on $g_k$ yield
\[
          \max_k \nu_k=O(q^{90}/h),\qquad
          \sum_k p_k \nu_k=O(1),\qquad \sum_k p_k \nu_k^2=O(q^{90}/h).
\]
For $z=\pm hq^{-3}$, we have $|za_k|\le1$. As $\mathrm e^u\le1+u+u^2$ for $|u|\le1$, the conditional expectation of $\exp(za_k(Z_k-p_k))$ given the earlier proposals is at most $\exp(z^2p_k\nu_k^2)$. These bounds are deterministic, so by successive conditioning,
\[
            \E\exp(z(\Phi-\E \Phi))\le\exp(O(hq^{84})),
\]
and Markov's inequality for both signs of $z$ yields~\eqref{alt:tail}, since $|z|q^2=h/q$.
\end{proof}

\subsection{Choosing outcomes in all rounds}\label{subsec:roundoutcomes}
\begin{proof}[Proof of Lemma~\ref{lem:retain}]
We run the rounds of Section~\ref{subsec:rounds}, applying Lemma~\ref{lem:roundtail} to each estimate below and then Lemma~\ref{lem:hits} to fix each round.

\parhead{Weights.}
Our first task is to keep the second bound in~\eqref{alt:inv}. We bound $w'(S)$ above by a sum $\Phi_S$ with expectation $w(S)$ that each retention changes only a little, and apply Lemma~\ref{lem:roundtail} to $\Phi_S$. The weight $w'(S)$ itself need not be concentrated, since a single retention on a line $S$ makes its whole weight zero, and for $S\in\mathcal T$ a single retained entry may be incompatible with many members of $S$. For $i\in S$, we therefore drop the part $\C_1(i)$ of $\C(i)$ from the event $E_{\C(i)}$ in the definition of $w'_i$, where
\[
   \C_1(i)=
   \begin{cases}
     S & \text{if $S$ is a line},\\
     \I(i) & \text{if $S\in\mathcal T$},
   \end{cases}
\]
and we keep its remainder $\C_2(i)=\C(i)\setminus\C_1(i)$, which in the second case consists of the two lines through $i$. Thus we set
\[
      \Phi_S=\sum_{i\in S}\frac{w_i\one_{E_{\C_2(i)}}}{\Pr(E_{\C_2(i)})},
             \qquad \E \Phi_S=w(S).
\]
As $E_{\C(i)}\subseteq E_{\C_2(i)}$, the bound $w'(S)\le\Phi_S$ follows from the claim that for every $i\in S$,
\begin{equation}\label{eq:discard}
         \Pr(E_{\C(i)})\ge\rho\Pr(E_{\C_2(i)}).
\end{equation}

To prove the claim, we fix $i$ and write $\C_1=\C_1(i)$ and $\C_2=\C_2(i)$. Equivalently, we show that a retention in $\C_1$ and none in $\C_2$ has probability at most $\theta\Pr(E_{\C_2})$. Let $k\in \C_1$ with $w_k>0$, and let $\C_2^*=\C_2\setminus\C(k)$. Then
\[
  \Pr(E_{\C_2}\mid \chi_k=1)
       \le\Pr(E_{\C_2^*}\mid \chi_k=1)
       \le\Pr(E_{\C_2^*})\le\Pr(E_{\C_2})+\theta w(\C_2\cap\C(k)).
\]
Indeed, we can condition on $\chi_k=1$ by setting the proposal at $k$ to one and every earlier proposal in $\C(k)$ to zero, leaving the others unchanged. This changes no proposal in $\C_2^*$. As $\C_2^*$ is disjoint from $\C(k)$, the proposal at $k$ prevents no retention in $\C_2^*$, and removing proposals prevents none either. Thus every entry of $\C_2^*$ retained before this change is still retained after it. The last inequality bounds the probability of a retention in $\C_2\cap\C(k)$.

Next we show that
\[
 \sum_{k\in \C_1}w_k w(\C_2\cap\C(k))=\sum_{k\in \C_2}w_k w(\C_1\cap\C(k))=O(q^{97}).
\]
The equality holds as $\C_1$ and $\C_2$ are disjoint and $k\in\C(k')$ if and only if $k'\in\C(k)$. If $k$ does not lie on a line $L$, then $\mu(L\cap\C(k))\le 2q^{100}$, since at most one entry of $L$ shares a line with $k$, and $\mu(\I(k)\cap L)\le q^{100}$ by~\ref{it:array-inc}. Thus $w(L\cap\C(k))=O(q^{97})$, as $w_r\le2q^{-3}\mu_r$. One of $\C_1$ and $\C_2$ is a line or the union of two lines, and no entry of the other lies on these lines. Hence one of the two sums is $O(q^{97})$, as $w(\C(i))\le3$.

Multiplying the conditional bound by $\Pr(\chi_k=1)=\theta w_k$ and summing over $k\in\C_1$, we obtain
\[
   \Pr(E_{\C_2}\setminus E_{\C(i)})
       \le \theta(1-q)\Pr(E_{\C_2})+O(q^{97})\le\theta\Pr(E_{\C_2}),
\]
since $w(\C_1)\le1-q$ and $\Pr(E_{\C_2})\ge1-3\theta$. This proves the claim.

We apply~\eqref{alt:change} to $\Phi_S$, whose summands are at most $2w_i$, with $f_k=2\sum_{i\in S:k\in \C_2(i)}w_i$, so that $\sum_k w_kf_k\le6w(S)=O(1)$. For a line $S$, the indices $i$ of this sum lie in $S\cap\C(k)$, and there are none if $k\in S$. For $S\in\mathcal T$ they lie on the two lines of $k$. In either case $f_k=O(q^{97})$, by the bound on $w(L\cap\C(k))$ or by~\ref{it:array-T}. Thus, by~\eqref{alt:tail} with $h=1$, unless $\Phi_S$ deviates from its expectation by more than $q^2$, we have $w'(S)\le w(S)+q^2$, keeping the second bound in~\eqref{alt:inv}.

\parhead{Uncovered lines.}
For $S\in\mathcal T$, we track the sum
\[
                     \sum_{\text{rows }L} \mu(S\cap L)\hat J(L),
\]
whose conditional expectation after a round equals its value before the round by~\eqref{alt:predict}. Its value after the round satisfies~\eqref{alt:change} with coefficient $\mu(S\cap L)$ at each entry of a row $L$. These coefficients are $O(q^{100})$ by~\ref{it:array-T}, and their weighted sum is at most $\mu(S)$ since $w(L)\le1$. Thus~\eqref{alt:tail} applies with $h=1$. Initially $\hat J(L)\ge(1-q)(1-2q)(1-\zeta^5/2)\ge1-4\zeta^5$ by~\ref{it:array-forbid}, and at the end $\hat J(L)$ indicates that $L$ is covered. Hence, if the deviation is at most $q^2$ in each round, the sum of $\mu(S\cap L)$ over the uncovered rows $L$ is at most $4\zeta^5\mu(S)+\tau q^2=O(\zeta^5)$. The same argument with $\zeta'$ gives~\ref{eq:uncovered} for columns.

\parhead{Lines and rectangles.}
Let $P\times Q$ be a rectangle in an array $B$ of order $m$. We take $h=m$, and if $P\times Q$ is a line, we also make a more precise estimate with $h=1$. In each round, we apply~\eqref{alt:change} to
\[
              \Phi=\frac{1}{hm}\sum_{e\in P\times Q} X'_e .
\]
As $X'_e$ changes by at most $|\Delta\chi_i|+|\Delta w'_i|$ summed over $i\in\I(e)$, the coefficients
\[
             f_i=\frac{|\I(i)\cap (P\times Q)|}{hm}
                       \le \frac{\mu(\I(i)\cap B)}h
                       \le q^{100}/h
\]
suffice by the second bound of~\ref{it:array-inc}, and by symmetry,
\[
                 \sum_i w_i f_i=\frac{1}{hm}\sum_{e\in P\times Q}w(\I(e))\le1 .
\]
By~\eqref{alt:tail}, the probability that some rectangle in $B$, with $h=m$, deviates by more than $q^2$ is at most
\[
                2\cdot4^m\exp(-m/(2q))=s^{-\omega(1)}.
\]

Suppose that all these deviations are at most $q^2$ in every round. In the first round~\eqref{eq:oneentry} bounds the conditional expectation of the sum from below, and in each later round this expectation is at least the current value by~\eqref{alt:predict}. As each deviation of the unnormalized sum is at most $q^2hm$, and $X_e=1$ at the end only if no member of $M$ is incompatible with $e$, at least
\[
       \frac{\theta^2}4\sum_{e\in P\times Q}(1-\Lambda_e)
            -\tau q^2 hm -|\{e\in P\times Q:e\text{ forbidden}\}|
\]
entries of $P\times Q$ lie in $\mathcal A(M)$. On a row, with $h=1$, the sum of $1-\Lambda_e$ is at least $\zeta m/2$ by~\eqref{eq:linegain}, and at most $\zeta^5m/2$ entries of the row are forbidden. This gives~\ref{it:outerfree} for rows, and similarly for columns. In a rectangle of good columns each term of the sum is at least $\zeta/4$, and in a rectangle of good rows at least $\zeta'/4$. As at most $qm^2/2$ entries of the array are forbidden, this gives~\ref{it:cutfree} with $c_1=\theta^2/16$.

For the middle entries, let $\Phi$ be $1/m$ times the number of entries of $B$ in a good row and a good column that are retained in the first round. Its expectation is at least
\[
                \theta(1-2q)(\zeta\zeta'/16-q/2)=\Omega(\zeta\zeta')
\]
by the numbers of good lines and of forbidden entries. It satisfies~\eqref{alt:change} with $h=1$ and coefficient $1/m$ at these entries and zero elsewhere, and the weighted sum of these coefficients is at most one, as each row has weight at most one. Thus, if the deviation is at most $q^2$, then $\Omega(\zeta\zeta'm)$ such entries are retained, as required in~\ref{it:outerfree}.

\parhead{Fixing the rounds.}
In each round the bad events are the deviations by more than $q^2$ in the estimates above, including those that keep~\eqref{alt:inv}. For the sums of $X'_e$, we use one bad event for all rectangles of each array with $h=m$, and one for each line with $h=1$. By~\eqref{alt:tail}, $1/q\ge(\log s)^{10}$ and the union bound for rectangles, each bad event has probability $s^{-\omega(1)}$.

Each bad event concerns a line, a member of $\mathcal T$ or an array, and depends only on proposals within a bounded number of steps of this set, where a step goes from an entry $i$ to an entry of $\C(i)$. For example, $X'_e$ depends on the weights in $\I(e)$, these weights on the retentions one step further, and these retentions on the proposals one step further. As all these sets and the sets $\C(i)$ have $s^{O(1)}$ entries, and each entry lies in $s^{O(1)}$ of them, some $K=s^{O(1)}$ with $K\ge\ell$ bounds both the number of proposals on which a bad event depends and the number of bad events depending on a proposal. Hence the bad events depending on a given proposal have total probability $o(1/K)$.

The expected number of proposals of entries of $S\in\mathcal T$ is at most $2\theta w(S)=O(1)$. We discard the bad events of probability zero, so that each remaining one depends on at least one proposal. By Lemma~\ref{lem:hits}, we can therefore fix each round so that no bad event occurs and at most $\ell-1$ entries of each member of $\mathcal T$ are proposed. Choosing the $\tau$ rounds in turn, we obtain~\ref{eq:uncovered}--\ref{it:cutfree}, and each member of $\mathcal T$ contains at most $\tau\ell\le(\log s)^2/2$ retained entries.
\end{proof}

This completes the proof of Lemma~\ref{lem:placement}, and hence of Lemma~\ref{lem:graphs} and Theorem~\ref{thm:stability}.

\section{Packing with nearly complete parts}\label{sec:table}

It remains to prove Propositions~\ref{prop:both} and~\ref{prop:many}. Recall that $D=\Delta(H)+1$, $A=\Delta(F)+1$, $s=\min\{D,A\}$ and $\eps=\exp(-(\log s)^{1/5})$. In both propositions the average deficit $r(H)$ is small. We use neighborhoods in $H$ to find disjoint parts that serve as the rows of a table like the one in Section~\ref{sec:intro}. The same construction in $F$ gives the columns, possibly none at all.

Both constructions use the following data.
\begin{enumerate}[label=\upshape(\alph*)]
\item The parts of $H$ and $F$ and the vertices outside them (Section~\ref{subsec:centers}).
\item\label{it:data-pairs} Disjoint pairs of nonadjacent vertices in the parts, and a partial packing $\varphi$ from a set $X_0$ of vertices of $H$ outside the rows onto a set $W$ of vertices of $F$ outside the columns.
\item The open cells of the table (Section~\ref{subsec:criterion}).
\item\label{it:data-colorings} Proper colorings of subsets of two auxiliary graphs, which send each colored pair and each vertex outside the parts and outside $X_0\cup W$ to a part of the other graph (Section~\ref{subsec:colored}).
\item Bijections within the parts, which complete the packing.
\end{enumerate}
Lemma~\ref{lem:finish} gives conditions on~\ref{it:data-pairs}--\ref{it:data-colorings} under which the bijections exist. In Section~\ref{sec:both} the sets $X_0$ and $W$ are empty, which removes $\varphi$ and the last condition of Lemma~\ref{lem:finish}. On a first reading one may assume this throughout.

\subsection{Finding the parts}\label{subsec:centers}
Let $G$ be either graph, with $B=\Delta(G)+1$, and let $0<\gamma\le\eps^{100}$. We consider the vertices $z$ with $r(z)<\gamma$ in order of increasing deficit, breaking ties arbitrarily. If $z$ already lies in a part, we skip it. Otherwise we call $z$ a \emph{center} and form the \emph{part}
\begin{equation}\label{eq:part}
  C_z=\{v\in V(G):d_G(v,N_G(z))\ge(1-\eps)B\}.
\end{equation}
Let $U_G(\gamma)$ be the set of vertices outside all the parts. Unlike $N_G(z)$, which leaves $z$ outside with no nonneighbor in it, a part leaves every vertex outside it many nonneighbors in it, by~\ref{it:part-size} and~\ref{it:part-deg} below.

The next lemma shows that a center has the least deficit in its part and that its deficit bounds the total deficit of the part.

\begin{lemma}\label{lem:parts}
Let $0<1/s\ll1$, let $G$ be a graph with $B=\Delta(G)+1\ge s$, let $0<\gamma\le\eps^{100}$, and form the parts $C_z$ of $G$ with their centers $z$ and the set $U_G(\gamma)$ as above. Then the following hold.
\begin{enumerate}[label=\upshape(C\arabic*)]
\item\label{it:part-disjoint} The parts are disjoint and $r(v)\ge\gamma$ for every $v\in U_G(\gamma)$. In particular, $|U_G(\gamma)|\le r(G)|V(G)|/\gamma$.
\item\label{it:part-size} Every part $C$ with center $z$ satisfies
\[
  r(z)=\min_{v\in C}r(v),\qquad
  \max\left\{\bigl||C|-B\bigr|,\frac{e_G(C,\overline C)}B,
                  \sum_{v\in C}r(v)\right\}\le\frac{4r(z)B}\eps .
\]
\item\label{it:part-deg} For each part $C$, every $v\in C$ satisfies $d_G(v,C)\geq(1-3\eps)B$, and every $v\notin C$ satisfies $d_G(v,C)\leq(1-\eps/3)B$.
\item\label{it:part-nonedges} Each part $C$ contains $\max\{0,\lceil 2(|C|-B)+e_G(C,\overline C)/B\rceil\}$ vertex-disjoint nonedges, and so at least $(|C|-B)_+$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $z$ be a vertex with $r(z)<\gamma$, and let $S=N_G(z)$. Since the sum of $d_G(w,S)$ over $w\in S$ is $t_G(z)$, we have
\begin{equation}\label{eq:near}
        B(B-|S|)+\sum_{w\in S}(B-d_G(w,S))=r(z)B^2 .
\end{equation}
Both terms on the left are nonnegative, and each $w\in S$ sends at most $B-d_G(w,S)$ edges out of $S$. In particular $|S|\ge(1-r(z))B$ and $e_G(S,\overline S)\le r(z)B^2$. As $d_G(z,S)=|S|$, the first bound implies $z\in C_z$ if $z$ is a center, and so every vertex of deficit less than $\gamma$ lies in a part.

To see why the parts are disjoint, suppose the parts of two centers $z$ and $z'$, in this order, share a vertex $u$, and let $S'=N_G(z')$. We show that $z'\in C_z$. As $d_G(u)<B$ and at least $(1-\eps)B$ neighbors of $u$ lie in each of $S$ and $S'$, the set $I=S\cap S'$ has more than $(1-2\eps)B>B/2$ vertices. The sums in~\eqref{eq:near} for $z$ and for $z'$ are each less than $\gamma B^2$. Averaging them over $I$, we find some $w\in I$ with
\[
          (B-d_G(w,S))+(B-d_G(w,S'))<4\gamma B .
\]
Since $d_G(w)<B$, this implies
\[
           |I|\ge d_G(w,S)+d_G(w,S')-d_G(w)>(1-4\gamma)B .
\]
But $|I|=d_G(z',S)$, so $z'\in C_z$ and $z'$ would have been skipped. This proves disjointness. Summing $r(v)\ge\gamma$ over $U_G(\gamma)$ proves the size bound in~\ref{it:part-disjoint}. Moreover, a vertex of $C_z$ with smaller deficit than $z$ would have come before $z$ and so would lie in an earlier part, which is disjoint from $C_z$. Hence $r(z)=\min_{v\in C_z}r(v)$.

We now compare $C=C_z$ with $S$. Each $w\in S\setminus C$ contributes more than $\eps B$ to the sum in~\eqref{eq:near}. Each $w\in C\setminus S$ sends at least $(1-\eps)B\ge\eps B$ edges into $S$, while at most $r(z)B^2$ edges leave $S$. Hence
\[
                    |C\triangle S|\le 2r(z)B/\eps .
\]
Adding a vertex to $S$ or removing one changes $|S|$ by one and the number of edges leaving $S$ by at most $B$. Thus both $\bigl||C|-B\bigr|$ and $e_G(C,\overline C)/B$ are at most $r(z)B+|C\triangle S|$. For every vertex $v$, the degrees $d_G(v,C)$ and $d_G(v,S)$ differ by at most $|C\triangle S|\le\eps B/2$, and so the threshold in~\eqref{eq:part} implies~\ref{it:part-deg}.

For the sum of the deficits, we first compare $r(w)$ with $r(z)$ for $w\in S$. An ordered edge of $G[S]$ is counted in $t_G(w)$ unless an end is one of the at most $B-d_G(w,S)$ vertices of $S$ not adjacent to $w$, each of which is an end of at most $2B$ ordered edges. Thus
\[
  t_G(w)\ge t_G(z)-2B(B-d_G(w,S)),\qquad
  r(w)\le r(z)+2(B-d_G(w,S))/B.
\]
Summing over $S$ and using~\eqref{eq:near}, we obtain $\sum_{w\in S}r(w)\le3r(z)B$. Since every deficit is at most one, adding the vertices of $C\setminus S$ yields the last bound in~\ref{it:part-size}.

A surplus of vertices forces nonedges inside a part, and edges leaving the part force more. To quantify this for~\ref{it:part-nonedges}, let $e=e_G(C,\overline C)$. A vertex $v\in C$ has at most $B-1-d_G(v,\overline C)$ neighbors in $C$, and hence at least $|C|-B+d_G(v,\overline C)$ nonneighbors in $C$ other than itself. The degree sum of the complement of $G[C]$ is therefore at least
\[
 |C|(|C|-B)+e=B(|C|-B)+e+(|C|-B)^2\ge B(|C|-B)+e.
\]
By~\ref{it:part-size} and~\ref{it:part-deg}, this complement has maximum degree at most $4\eps B$. The ends of a maximal matching cover all edges of this complement, which number half the degree sum, and the two ends of a matching edge cover at most $8\eps B$ of them. Hence a maximal matching has at least
\[
   \frac{B(|C|-B)+e}{16\eps B}\ge\frac{2(|C|-B)+e/B}{32\eps}
\]
edges, which are disjoint nonedges of $G$. If $2(|C|-B)+e/B>0$, the right side is at least $2(|C|-B)+e/B$, and~\ref{it:part-nonedges} follows by integrality. Otherwise there is nothing to prove.
\end{proof}

\subsection{Counting the assignments in a table}\label{subsec:criterion}
Let $0<\gamma_H,\gamma_F\le\eps^{100}$. Write $P_1,\ldots,P_k$ and $C_1,\ldots,C_m$ for the parts of $H$ and $F$ formed in Section~\ref{subsec:centers} with $\gamma_H$ and $\gamma_F$, respectively, in place of $\gamma$. We call them \emph{rows} and \emph{columns}, respectively. Let $X=U_H(\gamma_H)$ and $Y=U_F(\gamma_F)$ be the sets of vertices outside the parts. We call their members \emph{outside vertices}.

We assume that $V(H)$ and $V(F)$ are disjoint. Let $\varphi$ be a partial packing from $X_0\subseteq X$ onto $W\subseteq Y$, whose assignments will be precisely those of the packing with both ends outside all parts.

\parhead{Chosen pairs and heavy vertices.}
For $J\in\{H,F\}$, let $B=\Delta(J)+1$. In each part $C$ of $J$, we choose disjoint pairs of nonadjacent vertices, the \emph{chosen pairs}, such that
\begin{equation}\label{eq:partconditions}
 \bigl||C|-B\bigr|\leq aB,\qquad
 e_J(C,\overline C)\leq aB^2,\qquad
 C\text{ contains at most }aB\text{ chosen pairs}
\end{equation}
for some $0\le a\le\eps^{60}$, which may differ between the two graphs. By~\ref{it:part-size}, the first two bounds hold for every $a\ge4\gamma_J/\eps$.
We call $v$ \emph{heavy} for $C$ if $d_J(v,C)>\eps^{15}B$, and \emph{light} for $C$ otherwise. By~\ref{it:part-deg}, every vertex of a part is heavy for it, and since the parts are disjoint and $d_J(v)<B$, the number of parts for which a vertex $v$ is heavy is less than $\eps^{-15}$. By~\ref{it:part-deg} and~\eqref{eq:partconditions}, for $v\notin C$, even a heavy vertex has at least $(\eps/3-a)B$ nonneighbors in $C$.

\parhead{Where each vertex goes.}
We partition the vertices in $X\setminus X_0$ together with the vertices of all chosen pairs of $H$ into \emph{column classes} $U_1,\ldots,U_m$, where $U_j$ is to be sent to $C_j$. Similarly we partition the vertices of $Y\setminus W$ and of the chosen pairs of $F$ into \emph{row classes} $V_1,\ldots,V_k$, where each vertex of $V_i$ is to receive a preimage in $P_i$. Empty classes are allowed. The two vertices of a chosen pair lie in the same class, and a pair from $P_i$ in $U_j$, or from $C_j$ in $V_i$, \emph{occupies} the cell $(i,j)$ of the table.

We also call some cells \emph{open} and the others \emph{omitted}. An open cell will give one assignment from its row to its column, or two if a pair occupies it. A pair in an omitted cell will be canceled as described below. In the following table, $u_j$ and $v_i$ count each pair once, whereas $|U_j|$ and $|V_i|$ count both of its vertices.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
                        & Row $P_i$ of $H$ & Column $C_j$ of $F$\\
\midrule
Chosen pairs inside     & $p_i$ & $p'_j$\\
Open cells              & $o_i$ & $o'_j$\\
Class from the other graph & $V_i$ & $U_j$\\
Its size, counting each pair once & $v_i$ & $u_j$\\
\bottomrule
\end{tabular}
\end{center}

Suppose first that each cell holds at most one pair, as~\ref{it:heavy} below will ensure, and that all occupied cells are open. Then $P_i$ supplies one vertex for each open cell of row $i$ and one more for each pair from $P_i$. A pair in $V_i$ needs two preimages, and the open cell it occupies supplies only one, so $P_i$ supplies one more for each such pair and one for each outside vertex in $V_i$. The last two contributions total $v_i$. Thus we need
\begin{equation}\label{eq:account}
             o_i+v_i=|P_i|-p_i\quad(i\in[k]),\qquad o'_j+u_j=|C_j|-p'_j\quad(j\in[m]).
\end{equation}
If a pair occupies an omitted cell, we cancel the choice of this pair, whose vertices return to their part, and open the cell. For a pair from $P_i$ in $U_j$, this decreases $p_i$ and $u_j$ by one and increases $o_i$ and $o'_j$ by one, so both equations in~\eqref{eq:account} still hold. The case of a pair from $C_j$ in $V_i$ is symmetric.

\parhead{Positions to fill.}
We now cancel all pairs in omitted cells. The following table lists all assignments, where a \emph{position} in a part stands for a vertex of that part still to be chosen, with a separate position for each occurrence.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & End in $H$ & End in $F$\\
\midrule
Open cell $(i,j)$ with no pair & Position in $P_i$ & Position in $C_j$\\
$y\in V_i$ & Position in $P_i$ & $y$\\
$x\in U_j$ & $x$ & Position in $C_j$\\
$x\in X_0$ & $x$ & $\varphi(x)$\\
\bottomrule
\end{tabular}
\end{center}

We call the positions in the first line \emph{cell positions}. A pair occupying a cell already appears in the table as two vertices of $U_j$ or $V_i$, and so its cell receives no cell positions. In row $i$, the pairs from columns occupy $|V_i|-v_i$ cells, as each contributes two to $|V_i|$ and one to $v_i$. The pairs from the row occupy another $p_i$ cells, since each cell holds at most one pair. Hence, by~\eqref{eq:account}, the number of positions in $P_i$ is
\[
       |V_i|+o_i-(|V_i|-v_i)-p_i=|P_i|-2p_i,
\]
which is precisely the number of vertices of $P_i$ outside the remaining chosen pairs. The same holds in every column. Therefore a bijection in each part from its positions to these vertices completes a bijection from $V(H)$ to $V(F)$.

\subsection{A sufficient condition for choosing the bijections}\label{subsec:completion}
It remains to choose the bijections within parts so as to avoid conflicts, that is, pairs of assignments that send an edge of $H$ onto an edge of $F$.

\parhead{Within a cell.}
We require, as in~\ref{it:heavy} below, that the vertices of $U_j$ heavy for $P_i$ and the vertices of $V_i$ heavy for $C_j$ all lie in a set that is a single vertex or a chosen pair. A vertex $x\in U_j$ goes to $C_j$, so if $x$ is heavy for $P_i$, it may rule out many vertices of $P_i$ at an open cell $(i,j)$ without a pair. The assignments
\[
             x\mapsto c,\qquad p\mapsto y,\qquad
      x\in U_j,\ c\in C_j,\ p\in P_i,\ y\in V_i,
\]
conflict if $xp\in E(H)$ and $cy\in E(F)$, so we also avoid having $x$ heavy for $P_i$ and $y$ heavy for $C_j$ at the same time. Many vertices of $U_j$ light for $P_i$ could together rule out many vertices of $P_i$, so~\ref{it:neighbors} below bounds the number of edges they send to $P_i$.

\parhead{Edges between two classes.}
If an edge $pp'$ of $H$ joins rows $P_i$ and $P_{i'}$, then the assignments $p\mapsto y$ and $p'\mapsto y'$ with $y\in V_i$ and $y'\in V_{i'}$ conflict if $yy'\in E(F)$. We therefore bound the number of neighbors in $V_{i'}$ of each $y\in V_i$ by $2T$, where $T=(\log s)^2$, and similarly for columns.

\parhead{Conflicts with $\varphi$.}
An assignment conflicts with $x\mapsto\varphi(x)$ if and only if its two ends lie in $N_H(x)$ and $N_F(\varphi(x))$. Thus the assignments that conflict with $\varphi$ form the bipartite graph $B_\varphi$ between $V(H)$ and $V(F)$ with
\[
               E(B_\varphi)=\bigcup_{x\in X_0} N_H(x)\times N_F(\varphi(x)).
\]
For $S\subseteq V(H)$ and $S'\subseteq V(F)$, let $B_\varphi[S,S']$ be the bipartite graph formed by all edges of $B_\varphi$ between $S$ and $S'$. We bound the degrees in $B_\varphi[P_i,V_i]$ on both sides. Each $y\in V_i$ needs many possible preimages in $P_i$, and for each vertex of $P_i$ we must bound the number of vertices of $V_i$ to which we cannot send it.

\needspace{10\baselineskip}
\begin{lemma}\label{lem:finish}
Let $0<1/s\ll1$ and $T=(\log s)^2$. Let the parts, the partial packing $\varphi$, the chosen pairs satisfying~\eqref{eq:partconditions}, the classes $U_j,V_i$ and the open cells be as in Section~\ref{subsec:criterion}, before canceling pairs, and let $B_\varphi$ be as above. Suppose that the following hold.
\begin{enumerate}[label=\upshape(F\arabic*),leftmargin=*]

\item\label{it:table} The equations in~\eqref{eq:account} hold.

\item\label{it:heavy} Each $U_j$ and each $V_i$ is independent. For every cell $(i,j)$, the vertices of $U_j$ heavy for $P_i$ and the vertices of $V_i$ heavy for $C_j$ all lie in a set that is a single vertex or a chosen pair.
\item\label{it:neighbors} The following bounds hold within cells and between classes.
\begin{itemize}[leftmargin=*]
 \item For each $(i,j)$, the vertices of $U_j$ light for $P_i$ send at most $\eps^3D$ edges to $P_i$, and the vertices of $V_i$ light for $C_j$ send at most $\eps^3 A$ edges to $C_j$.
 \item For every ordered pair of distinct rows $P_i,P_{i'}$ joined by an edge of $H$, each $y\in V_i$ has at most $2T$ neighbors in $V_{i'}$.
 \item For every ordered pair of distinct columns $C_j,C_{j'}$ joined by an edge of $F$, each $x\in U_j$ has at most $2T$ neighbors in $U_{j'}$.
\end{itemize}
\item\label{it:fixed} If $X_0\ne\varnothing$, we also require the following.
\begin{itemize}[leftmargin=*]
 \item For every row $i$, we have $\Delta(B_\varphi[P_i,V_i])\le\sqrt\eps D$.
 \item For every column $j$, we have $\Delta(B_\varphi[U_j,C_j])\le\sqrt\eps A$ and $|U_j|\le\eps^{30}A$.
 \item For every cell $(i,j)$, $e_{B_\varphi}(P_i,C_j)\le\eps^{10}DA$.
 \item Each $w\in W$ has at most $\eps^{10}A$ neighbors in $\bigcup_{j=1}^m C_j$.
\end{itemize}
\end{enumerate}
Then $\varphi$ extends to a packing of $H$ and $F$.
\end{lemma}

We prove the lemma in Section~\ref{sec:bijections}. In the two constructions it remains to choose the data. The open cells and class sizes must satisfy~\ref{it:table}. For~\ref{it:heavy}, we use proper colorings with some colors forbidden, and for~\ref{it:neighbors}, we require the bounds~\eqref{eq:classtests} of Section~\ref{subsec:weights} on the intersections of the color classes.

\subsection{Choosing the sets by coloring}\label{subsec:colored}

\parhead{The auxiliary graphs.}
In each graph $J$, we may start with more disjoint pairs of nonadjacent vertices than we will use, still subject to~\eqref{eq:partconditions}, and we call them \emph{candidate pairs}. We form a graph $G_J$ in two steps (Figure~\ref{fig:auxgraph}).
\begin{enumerate}[label=\upshape\arabic*.,ref=\arabic*]
\item\label{it:represented-edges} The vertices of $G_J$ are the outside vertices of $J$, each representing itself, and one new vertex for each candidate pair, representing both its vertices. Two vertices of $G_J$ are adjacent if an edge of $J$ joins the sets they represent.
\item\label{it:join-heavy-parts} A vertex of $G_J$ is \emph{heavy} for a part if it represents a vertex heavy for that part. We join any two distinct vertices of $G_J$ heavy for a common part.
\end{enumerate}
For a represented vertex $x$ of $J$, let $\eta_J(x)$ be the vertex of $G_J$ representing it, so $\eta_J(x)=x$ for an outside vertex $x$. For $S\subseteq V(J)$, let $\eta_J(S)$ be the set of vertices of $G_J$ representing a vertex of $S$, and for $I\subseteq V(G_J)$, let $\eta_J^{-1}(I)$ be the set of vertices represented by members of $I$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=7mm,font=\small]
\draw[inkblue!45] (1.5,1.45) ellipse [x radius=1.45,y radius=1.15];
\node at (0.05,2.45) {$C$};
\foreach \a/\b in {0.9/1.9,2.1/1.9,0.9/1.0,1.5/0.75,2.1/1.0}{
 \foreach \c/\d in {0.9/1.9,2.1/1.9,0.9/1.0,1.5/0.75,2.1/1.0}{
  \draw[inkblue!20] (\a,\b)--(\c,\d);
 }
}
\draw[white,line width=1.5pt] (0.95,1.9)--(2.05,1.9);
\draw[teal!85] (1.5,1.9) ellipse [x radius=0.85,y radius=0.28];
\foreach \p in {(0.9,1.9),(2.1,1.9)} \fill[teal] \p circle(2.3pt);
\foreach \p in {(0.9,1.0),(1.5,0.75),(2.1,1.0)} \fill[inkblue!45] \p circle(2.1pt);
\foreach \y/\n in {2.5/x,1.5/x'}{
 \foreach \p in {(0.9,1.0),(1.5,0.75),(2.1,1.0)} \draw[inkblue!55] (3.7,\y)--\p;
 \fill[inkblue] (3.7,\y) circle(2.2pt) node[right=2pt] {$\n$};
}
\draw[inkblue!45,rounded corners] (0.35,-0.95) rectangle (2.65,-0.35);
\node[right] at (2.65,-0.65) {$S$};
\foreach \x/\t/\u in {0.7/0.9/1.0,1.5/1.5/0.75,2.3/2.1/1.0}{
 \draw[inkblue!55] (\x,-0.65)--(\t,\u);
 \fill[inkblue] (\x,-0.65) circle(2.2pt);
}
\draw[-{Stealth[length=2.5mm]},inkblue,thick] (6.0,1.1)--(7.4,1.1) node[midway,above] {$\eta_J$};
\begin{scope}[xshift=76mm]
\draw[rust,thick,densely dashed] (0.6,2.0)--(2.2,2.5)--(2.2,1.5)--cycle;
\fill[teal] (0.6,2.0) circle(2.5pt);
\fill[inkblue] (2.2,2.5) circle(2.2pt) node[right=2pt] {$\eta_J(x)$};
\fill[inkblue] (2.2,1.5) circle(2.2pt) node[right=2pt] {$\eta_J(x')$};
\draw[inkblue!45,rounded corners] (0.25,-0.95) rectangle (2.55,-0.35);
\node[right] at (2.55,-0.65) {$\eta_J(S)$};
\foreach \x in {0.6,1.4,2.2} \fill[inkblue] (\x,-0.65) circle(2.2pt);
\end{scope}
\end{tikzpicture}
\caption{From $J$ to $G_J$. The vertices $x$, $x'$ and the candidate pair in $C$ are heavy for $C$, so the dashed edges added in step~\ref{it:join-heavy-parts} force them to receive different colors if all three are colored. The map $\eta_J$ identifies the two vertices of the pair and fixes the outside vertices. The faded vertices have no representative, so their edges give no edges of $G_J$. The outside vertices in $S$ are light for $C$. Only some vertices and edges are shown.}\label{fig:auxgraph}
\end{figure}

The map $\eta_J$ sends each edge of $J$ between represented vertices to an edge of $G_J$, and each vertex of $G_J$ represents at most two vertices. Thus for $I\subseteq V(G_J)$, $S\subseteq V(J)$ and every represented vertex $y$,
\begin{equation}\label{eq:unitvertices}
  |S\cap\eta_J^{-1}(I)|\leq 2|\eta_J(S)\cap I|,\qquad
  d_J(y,\eta_J^{-1}(I))\leq 2|N_{G_J}(\eta_J(y))\cap I|.
\end{equation}
If $I$ is independent, then $\eta_J^{-1}(I)$ is independent in $J$, and for each part, the vertices of $\eta_J^{-1}(I)$ heavy for that part are represented by at most one vertex of $I$.

We color a subset of each auxiliary graph properly, using the columns as colors in $G_H$ and the rows in $G_F$. The class of color $j$ in $G_H$ has $u_j$ vertices and represents $U_j$, and the class of color $i$ in $G_F$ has $v_i$ vertices and represents $V_i$. Colored pairs become chosen pairs. An uncolored pair is not chosen, and its vertices stay in their part. Unlike the cancellation of a colored pair in an omitted cell, this opens no cell. The uncolored outside vertices must form exactly $X_0$ in $G_H$ and $W$ in $G_F$.

\parhead{Forbidden colors.}
To obtain~\ref{it:heavy}, we color $G_H$ first in Sections~\ref{sec:both} and~\ref{sec:many}. Whenever $U_j$ contains a vertex heavy for $P_i$ and $v_i>0$, we forbid color $i$ at each vertex of $G_F$ heavy for $C_j$. Then for each cell $(i,j)$, $U_j$ has no vertex heavy for $P_i$ or $V_i$ has no vertex heavy for $C_j$. Since the classes are independent, the observation after~\eqref{eq:unitvertices} now yields~\ref{it:heavy}.

To apply Lemma~\ref{lem:palettes} below, we bound the number of vertices at which a color is forbidden and the number of colors forbidden at a vertex. For a part $C$ of $J$, let $h_C$ be the number of vertices of $G_J$ heavy for $C$. If $C$ contains $p$ candidate pairs, then
\begin{equation}\label{eq:heavycounts}
       h_C\le p+\frac{e_J(C,\overline C)}{\eps^{15} B}
             \le 2a\eps^{-15}B,\qquad
       \sum_C h_C\le2\eps^{-15}|V(G_J)|.
\end{equation}
Indeed, apart from the $p$ vertices representing pairs in $C$, each vertex counted in $h_C$ represents a vertex outside $C$ heavy for $C$, possibly an end of a pair in another part. Distinct vertices of $G_J$ represent disjoint sets, and each of these represented vertices sends more than $\eps^{15}B$ edges to $C$. Now~\eqref{eq:partconditions} yields the second inequality. For the sum, a vertex of $G_J$ represents at most two vertices, so the number of parts for which it is heavy is less than $2\eps^{-15}$.

Color $i$ is forbidden only if $v_i>0$. For the first bound below, the colored vertices of $G_H$ heavy for $P_i$ lie in at most $h_{P_i}$ classes, and for each such class $j$, if $v_i>0$, color $i$ is forbidden at the $h_{C_j}$ vertices of $G_F$ heavy for $C_j$. For the second, the number of columns $C_j$ for which a vertex of $G_F$ is heavy is less than $2\eps^{-15}$, and for each of the $u_j$ vertices of color $j$ in $G_H$, the number of rows for which it is heavy is also less than $2\eps^{-15}$. Thus, taking an empty maximum to be zero, we have
\begin{equation}\label{eq:prohibitions}
\begin{aligned}
 \#\{\text{vertices at which color }i\text{ is forbidden}\}
     &\le h_{P_i}\max_{j:u_j>0}h_{C_j},\\
 \#\{\text{colors forbidden at one vertex}\}
     &\le 4\eps^{-30}\max_j u_j .
\end{aligned}
\end{equation}

\subsection{Choosing the open cells}\label{subsec:opencells}
The open cells determine the class sizes through~\eqref{eq:account}, and in each auxiliary graph the class sizes must add up to the number of vertices to be colored. We first show that the right number of open cells achieves this in both graphs at once. Once $X_0$, $W$ and the chosen pairs are fixed, the numbers of vertices to be colored in $G_H$ and $G_F$ are
\[
         u=|X|-|X_0|+\sum_i p_i,\qquad
         v=|Y|-|W|+\sum_j p'_j .
\]
Since the rows and $X$ partition $V(H)$, the columns and $Y$ partition $V(F)$, and $|W|=|X_0|$, we have
\begin{equation}\label{eq:twototals}
   \sum_i (|P_i|-p_i)+u=n-|X_0|=\sum_j (|C_j|-p'_j)+v.
\end{equation}
Suppose that the class sizes are given by~\eqref{eq:account}, that is,
\[
           v_i=|P_i|-p_i-o_i,\qquad u_j=|C_j|-p'_j-o'_j .
\]
Then $\sum_j u_j=u$ if and only if $\sum_i v_i=v$. Indeed, by~\eqref{eq:twototals}, each of these equations is equivalent to having $n-|X_0|-u-v$ open cells, since both $\sum_i o_i$ and $\sum_j o'_j$ count the open cells.

In Section~\ref{sec:many}, we know the numbers $o'_j$ of open cells in the columns and want the numbers in the rows to differ by at most one. When $k>0$ and $0\le o'_j\le k$ for all $j$, we repeat the rows in the cyclic order $1,2,\ldots,k,1,2,\ldots$, and for $j=1,\ldots,m$ in turn, we place the $o'_j$ open cells of column $j$ in the next $o'_j$ rows of this sequence. These rows are distinct since $o'_j\le k$, and as the rows used form an initial segment of this sequence, the numbers of open cells in the rows differ by at most one. For instance, if there are four rows and the columns have $2,3,1$ open cells, the open cells of the three columns lie in rows $1,2$, rows $3,4,1$ and row $2$.

\subsection{Degrees in the auxiliary graphs}\label{subsec:auxdegrees}

The next lemma gives the bounds on the degrees in $G_J$ that we use for~\ref{it:paletdegree} of Lemma~\ref{lem:palettes}. Its main point is that each outside vertex keeps at least half of its deficit, even with the edges added in step~\ref{it:join-heavy-parts} between its neighbors. These edges could increase both the degrees and the numbers of ordered edges in neighborhoods, but a vertex heavy for $C$ loses most of its neighbors in $C$ when we form $G_J$, since only the candidate pairs of $C$ are represented.

\begin{lemma}\label{lem:units}
Let $0<1/s\ll 1$, let $J\in\{H,F\}$, $B=\Delta(J)+1$, $G=G_J$ and $\gamma=\gamma_J$, and suppose that the candidate pairs satisfy~\eqref{eq:partconditions} for some $0\le a\le\eps^{60}$. Then every vertex $v$ of $G$ satisfies
\begin{equation}\label{eq:units}
              |N_G[v]|\le B,\qquad t_G(v)\le(1-\gamma/2)B^2 .
\end{equation}
Moreover, a vertex $v$ representing a pair has $|N_G[v]|\le7\eps B$, and every outside vertex $x$ satisfies the following bounds, the first for every part $C$ of $J$.
\begin{equation}\label{eq:unitoutside}
   |N_G[x]|\le B-d_J(x,C)+5a\eps^{-30}B,\qquad
   B^2-t_G(x)\ge\tfrac12(B^2-t_J(x)).
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:heavycounts}, at most $2a\eps^{-15}B$ vertices of $G$ are heavy for any one part, and the number of parts for which a vertex of $G$ is heavy is less than $2\eps^{-15}$. Thus at most $4a\eps^{-30}B\le4\eps^{30}B$ vertices are heavy for a common part with a given vertex.

Let $v$ represent a pair in $C$. The vertices heavy for a common part with $v$ include $v$, its neighbors from step~\ref{it:join-heavy-parts} and the representatives of the other candidate pairs in $C$. Every other neighbor of $v$ comes from an edge of $J$ leaving $C$ at a vertex of the pair, and by~\ref{it:part-deg} there are at most $6\eps B$ such edges. This proves $|N_G[v]|\le4\eps^{30}B+6\eps B\le7\eps B$, and so~\eqref{eq:units} holds for $v$.

Now let $x$ be an outside vertex and $C$ a part. By step~\ref{it:represented-edges}, $x$ has at most $B-1-d_J(x,C)$ neighbors representing vertices outside $C$, and at most $aB$ neighbors among the candidate pairs in $C$. Counting $x$ and the at most $4a\eps^{-30}B$ neighbors from step~\ref{it:join-heavy-parts}, we obtain the first bound in~\eqref{eq:unitoutside}. If $x$ is heavy for some part, taking $C$ to be this part yields $|N_G[x]|\le(1-\eps^{15}/2)B$. If $x$ is heavy for no part, then no edges are added at $x$, and $|N_G[x]|\le B$. This last argument also covers a graph with no parts.

We now bound the increase of $t_G(x)$ over $t_J(x)$ by the deficit $B^2-t_G(x)$. Let $S=N_G(x)$, and split this deficit as in~\eqref{eq:near},
\begin{equation}\label{eq:spare}
      B^2-t_G(x)=B(B-|S|)+\sum_{w\in S}(B-d_G(w,S)).
\end{equation}
The first term will account for the edges added at $x$, and the sum for the new edges between other neighbors of $x$.
For $w\in V(G)$, let $g(w)$ be the degree of $w$ if $w$ represents a pair, and the number of edges added at $w$ in step~\ref{it:join-heavy-parts} if $w$ is an outside vertex. In both cases
\[
                    2g(w)\le B-d_G(w).
\]
Indeed, a vertex representing a pair has degree at most $7\eps B$. An outside vertex with an added edge is heavy for some part, so $g(w)\le4\eps^{30}B$ and $d_G(w)\le(1-\eps^{15}/2)B$.

An edge added at $x$ in step~\ref{it:join-heavy-parts} accounts for at most $2B$ ordered edges of $S$ at the new neighbor. Among the neighbors of $x$ from step~\ref{it:represented-edges}, an edge with an end representing a pair, or added between two outside vertices, is counted by $g(w)$ at an end $w\in S$ and gives two ordered edges. All remaining ordered edges in $S$ occur in $t_J(x)$. Therefore
\[
     t_G(x)\le t_J(x)+2Bg(x)+2\sum_{w\in S}g(w)
                \le t_J(x)+B^2-t_G(x)
\]
by~\eqref{eq:spare}, since $2g(x)\le B-|S|$ and $2g(w)\le B-d_G(w,S)$. This proves the second bound in~\eqref{eq:unitoutside}. Since $x$ is outside the parts, $B^2-t_J(x)\ge\gamma B^2$ by~\ref{it:part-disjoint}, and~\eqref{eq:units} follows.
\end{proof}

\subsection{Intersections with color classes}\label{subsec:weights}

We now reduce~\ref{it:neighbors} to two bounds on the color classes, one for the edges from light vertices into a part and one for the edges between two classes. A class of $G_J$ may represent many vertices light for a part $C$. To bound the number of edges they send to $C$, we order the vertices outside $C$ by their degrees into $C$.

For a part $C$ of $J$, we list the vertices $x\notin C$ with $d_J(x,C)>0$ in order of decreasing $d_J(x,C)$, and we divide this list into consecutive sets of $B$ vertices, the last possibly smaller. Let $\mathcal T_J(C)$ consist of the nonempty images of these consecutive sets under $\eta_J$, and let $\mathcal T_J$ be the union of these families over all parts. Each vertex of $J$ occurs in at most one consecutive set per part, and the number of parts in which it has neighbors is less than $B$. Counting both ends of a candidate pair separately therefore gives at most $2B$ occurrences of any vertex of $G_J$ in $\mathcal T_J$, even if we count repeated sets separately.

Let $\nu\ge0$, and let $w_x\ge0$ be weights on the vertices $x\notin C$ whose sum over each consecutive set is at most $\nu$. For every $\ell\ge0$, we have
\begin{equation}\label{eq:consecutive}
  \sum_{x\notin C}w_x\min\{d_J(x,C),\ell\}
          \le \nu\left(\ell+\frac{e_J(C,\overline C)}B\right)
          \le \nu(\ell+aB).
\end{equation}
Indeed, every truncated degree in the first consecutive set is at most $\ell$, and every degree in a later set is at most the average degree in the preceding set. Each preceding set has $B$ vertices, so these averages sum to at most $e_J(C,\overline C)/B$, and~\eqref{eq:partconditions} yields the second inequality. To apply~\eqref{eq:consecutive} to a set of vertices outside $C$, we give the other vertices weight zero and keep the same consecutive sets.

Now let $I\subseteq V(G_J)$ intersect each member of $\mathcal T_J(C)$ in at most $T$ vertices, and let $w_x$ be the indicator that $x\in\eta_J^{-1}(I)$ and $x$ is light for $C$. By~\eqref{eq:unitvertices}, we may take $\nu=2T$. Applying~\eqref{eq:consecutive} with $\ell=\eps^{15}B$, we obtain
\begin{equation}\label{eq:lighttest}
   \sum_{\substack{x\in\eta_J^{-1}(I)\\x\text{ light for }C}}d_J(x,C)
          \le 2T(\eps^{15}+a)B\le\eps^{13}B,
\end{equation}
since $a\le\eps^{60}$ and $T\eps^2=o(1)$. Here $I$ need not be independent.

\parhead{Edges between classes.}
Let $K$ be an integer at least the number of parts of the other graph. We use $K$ colors, including one for each of these parts, and after the coloring we uncolor the vertices with the remaining colors. Let $\Gamma_J$ be the graph on these $K$ colors in which the colors of two distinct parts are adjacent if and only if an edge of the other graph joins these parts, and the remaining colors are isolated.

Let $B'$ be the maximum degree of the other graph plus one, and assume that $n\leq(1+2\delta)DA$, as in Propositions~\ref{prop:both} and~\ref{prop:many}. Then
\begin{equation}\label{eq:familycounts}
 |\mathcal T_J|=O((B')^2),\qquad \Delta(\Gamma_J)\leq 2(B')^2.
\end{equation}
Indeed, the parts of $J$ have at least $(1-a)B$ vertices and $n\le(1+2\delta)BB'$. Thus there are at most $2B'$ parts, each contributing at most $\lceil n/B\rceil=O(B')$ sets. Each part of the other graph has at most $2B'$ vertices, so the number of edges it sends out is less than $2(B')^2$. Moreover, each part $C$ of $J$ contributes at most $1+e_J(C,\overline C)/B=O(B)$ sets, since each listed vertex sends an edge to $C$.

For disjoint independent sets $I_c$ of $G_J$, indexed by some or all of these colors, we will require
\begin{equation}\label{eq:classtests}
 \begin{gathered}
   |I_c\cap S|\leq T\qquad(S\in\mathcal T_J),\\
   |I_c\cap N_{G_J}(u)|\leq T\qquad(u\in I_{c'},\ cc'\in E(\Gamma_J)).
 \end{gathered}
\end{equation}
If the classes of $G_H$ and $G_F$ satisfy~\eqref{eq:classtests}, then~\ref{it:neighbors} holds. Indeed, the first inequality and~\eqref{eq:lighttest} yield the first item of~\ref{it:neighbors}, as $\eps^{13}B\le\eps^3B$, and the second inequality, used in each direction, and~\eqref{eq:unitvertices} yield the bounds between classes.

\subsection{Coloring the auxiliary graphs}\label{subsec:colorrequirements}

The following lemma gives a proper coloring with prescribed class sizes, subject to forbidden colors and both intersection bounds in~\eqref{eq:classtests}. If every positive size is two, the classes form a perfect matching of the complement, which explains the parity condition in~\ref{it:paletsizes}.

\begin{lemma}\label{lem:palettes}
Let $\gamma,\beta>0$ be functions of $s$ with
\[
       s^{-o(1)}\le\gamma\le(\log s)^{-8},\qquad
       \beta=o(\gamma^c)\quad\text{for every fixed }c>0
\]
as $s\to\infty$, and let $0<1/s\ll1$. Let $G$ be a graph of order $U$, let $K\ge\sqrt s$ be an integer, let $\Gamma$ be a graph on the colors $[K]$, and let $\mathcal T$ be a family of sets of at most $2K$ vertices of $G$. Let $n_1,\ldots,n_K\ge0$ be integers with $\sum_i n_i=U$, let $n_*=\max_i n_i$, and let some colors be forbidden at some vertices. Suppose that the following hold.
\begin{enumerate}[label=\upshape(D\arabic*),leftmargin=*]
\item\label{it:paletdegree} Each vertex $v$ satisfies
\[
             |N_G[v]|\le(1+\beta)K,\qquad t_G(v)\le(1-\gamma)K^2 .
\]
\item\label{it:paletsizes} At most $\beta K$ sizes are less than $n_*-1$. If $U>0$ and all positive sizes equal two, every component of $\overline G$ has even order.
\item\label{it:paletforbid} At most $\beta\min\{K,U\}$ colors are forbidden at each vertex, and each color is forbidden at no more than $\beta U$ vertices.
\item\label{it:divided} At least one of the following holds.
\begin{itemize}[leftmargin=*]
\item $K\le 2s$ and each vertex belongs to at most $4s$ members of $\mathcal T$.
\item $n_*\le2s$, $\Delta(\Gamma)\le 2s^2$ and $|\mathcal T|\le s^3$.
\end{itemize}
\end{enumerate}
Then $G$ has a proper coloring with classes $\mathcal C_i$ of sizes $n_i$ in which no vertex has a color forbidden at it, such that for $T=(\log s)^2$,
\begin{equation}\label{eq:colorbounds}
 \begin{gathered}
          |\mathcal C_i\cap Z|\le T\qquad (i\in[K],\ Z\in\mathcal T),\\
          |\mathcal C_i\cap N_G(v)|\le T\qquad (v\in\mathcal C_{i'},\ ii'\in E(\Gamma)).
 \end{gathered}
\end{equation}
\end{lemma}

We prove Lemma~\ref{lem:palettes} in Section~\ref{sec:color}. To apply the lemma, we use $\Gamma_J$ and $\mathcal T_J$, with each member of $\mathcal T_J$ restricted to the vertices being colored. In each application, we will have $n_*\le 2B'$ and $\sqrt s\le K\le 2B$, and then~\ref{it:divided} holds. Indeed, since $s=\min\{B,B'\}$, we have $B=s$ or $B'=s$. If $B=s$, then $K\le2s$ and each vertex lies in at most $2s$ members of $\mathcal T_J$, which gives the first alternative in~\ref{it:divided}. If $B'=s$, then $n_*\le2s$ and~\eqref{eq:familycounts} gives the second. We will check in each application that the members of $\mathcal T_J$ have at most $2K$ vertices.

\section{When the parts cover almost all vertices}\label{sec:both}

In this section, we prove Proposition~\ref{prop:both}, so we assume
\[
 DA-1\le n\le (1+2\delta)DA,\qquad
 r(H),r(F)<3\psi^8,
\]
where $\psi$ and $\eps$ are as in~\eqref{eq:parameters}. We take $X_0=W=\varnothing$, so every outside vertex goes to a part of the other graph. We form the parts of both graphs with the cutoff
\begin{equation}\label{eq:bothconstants}
                  \gamma_H=\gamma_F=\gamma=\eps^{100}.
\end{equation}

The difficulty is to color $G_H$ without forbidding too many colors in $G_F$. Recall that the classes of color $i$ in $G_F$ and of color $j$ in $G_H$ have sizes $v_i$ and $u_j$, and that $h_C$ is the number of vertices of $G_J$ heavy for a part $C$ of $J$. For a row $P_i$ with $v_i>0$, by the first bound in~\eqref{eq:prohibitions}, color $i$ is forbidden at no more than
\[
                      h_{P_i}\max_{j:u_j>0}h_{C_j}
\]
vertices of $G_F$. To keep both factors small, we prescribe all class sizes before either coloring. We set $v_i=0$ if many vertices of $G_H$ are heavy for $P_i$, and $u_j=0$ if many vertices of $G_F$ are heavy for $C_j$. Then no color is forbidden on account of such a row or column.

We proceed in three steps.
\begin{enumerate}[label=\upshape\arabic*.,ref=\arabic*]
\item Choose enough pairs of nonadjacent vertices so that a part with many heavy representatives can receive an empty class.
\item Choose the numbers of open cells, which determine the class sizes by~\eqref{eq:account}.
\item Color the two auxiliary graphs in turn with these sizes.
\end{enumerate}

\subsection{How many pairs to choose}

To give row $P_i$ an empty class, we need $|P_i|-p_i$ open cells by~\eqref{eq:account}. We choose the pairs so that this number is at most $D-(\eps^{15}/2)h_{P_i}$, as~\eqref{alt:shortfall} below shows. When $|P_i|=D$, this is possible because the edges leaving the part, which make other vertices heavy for it, also yield disjoint nonedges inside it.

For each part $C$ of a graph $J\in\{H,F\}$, let $B=\Delta(J)+1$ and $e=e_J(C,\overline C)$. By Lemma~\ref{lem:parts}~\ref{it:part-nonedges}, $C$ contains $p$ disjoint nonedges, where
\[
 p=\max\{0,\lceil 2(|C|-B)+e/B\rceil\}.
\]
We take all of them as the candidate pairs of $C$. By~\ref{it:part-size}, $p\le2\cdot4\gamma B/\eps+4\gamma B/\eps+1\le16\gamma B/\eps$ since $\gamma s\to\infty$, so~\eqref{eq:partconditions} holds with $a=16\gamma/\eps\le\eps^{60}$. We write $f_C=B-(|C|-p)$ for the shortfall of $C$ from $B$ when each pair counts once. The coefficient two in the rule for $p$ ensures that
\[
                   2f_C=2(B-|C|)+2p\ge p+e/B ,
\]
and in particular $f_C\ge0$. We form the two auxiliary graphs from these pairs and the outside vertices. By~\eqref{eq:heavycounts}, the number of vertices of $G_J$ heavy for $C$ is bounded in terms of the shortfall,
\begin{equation}\label{alt:shortfall}
                h_C\le p+\eps^{-15}e/B\le2\eps^{-15}f_C .
\end{equation}

\parhead{The two totals.}
Since the hypotheses of Proposition~\ref{prop:both} are symmetric, we may name the graphs so that $M=|V(G_H)|$ and $N=|V(G_F)|$ satisfy $M\le N$, and we color $G_H$ first. After this naming, $D$ and the number $k$ of rows refer to $H$, and $A$ and the number $m$ of columns to $F$. Write $f_i=f_{P_i}$ and $f'_j=f_{C_j}$. As the rows and $X$ partition $V(H)$ and $M=|X|+\sum_i p_i$, summing $f_i$ over the rows, and similarly for $F$, we obtain
\begin{equation}\label{alt:totals}
             kD=n-M+\sum_i f_i,\qquad mA=n-N+\sum_j f'_j.
\end{equation}
The numbers of vertices to color and the shortfalls are small in total,
\begin{equation}\label{eq:bothsmall}
        M+N+\sum_i f_i+\sum_j f'_j=o(\psi^7 n).
\end{equation}
Indeed, for each part $C$, condition~\ref{it:part-size} and $|C|\ge B/2$ yield
\[
 \bigl||C|-B\bigr|+\frac eB\le\frac{8B}{\eps}\min_{v\in C}r(v)\le\frac{16}{\eps}\sum_{v\in C}r(v).
\]
As $p\le2(|C|-B)_++e/B+1$, we have $p+f_C=2p+B-|C|\le3\bigl||C|-B\bigr|+2e/B+2$, and so $p+f_C=O(\eps^{-1}\sum_{v\in C}r(v)+1)$. Also $|U_J(\gamma)|\le nr(J)/\gamma$ by~\ref{it:part-disjoint}. Summing $p+f_C$ over the at most $2n/B$ parts of each graph and adding $|U_J(\gamma)|$, we obtain the bound $O((\psi^8/\gamma+1/s)n)=o(\psi^7 n)$. In particular, \eqref{alt:totals} and $n=(1+o(\psi^7))DA$, which holds as $\delta=o(\psi^7)$, imply
\[
                  k=(1+o(\psi^7))A,\qquad m=(1+o(\psi^7))D .
\]

\subsection{Rounding the matrix of open cells}\label{subsec:bothround}
The row classes are color classes of $G_F$ and so have total size $N$, and the column classes, of $G_H$, total size $M$. To apply Lemma~\ref{lem:palettes}, almost all sizes on each side must be equal up to rounding. Moreover, the numbers $o_i=D-f_i-v_i$ and $o'_j=A-f'_j-u_j$ of open cells that these sizes prescribe by~\eqref{eq:account} must be \emph{simultaneously} the row and column sums of a zero-one matrix. We first choose real sizes $v_i^*,u_j^*$ of the row and column classes and then round them by the following lemma. Let
\[
                         R=n-M-N,
\]
which is positive by~\eqref{eq:bothsmall}. By~\eqref{alt:totals}, any sizes with totals $N$ and $M$ prescribe $R$ open cells in the rows and $R$ in the columns. The rounding must keep this total exactly. Indeed, in the clique example of Section~\ref{sec:intro} with one isolated vertex added to each graph, $R=km$ and every cell must be open.

\begin{lemma}\label{lem:rounding}
Suppose that $DA-1\le n$, $R>0$ and~\eqref{alt:totals} hold. Let $v_i^*,u_j^*\ge0$ be reals with $\sum_i v_i^*=N$ and $\sum_j u_j^*=M$, and let $o_i^*=D-f_i-v_i^*$ and $o'^{*}_j=A-f'_j-u_j^*$. Suppose that these numbers are nonnegative and satisfy
\begin{equation}\label{eq:marginbounds}
            o_i^*\le \frac{DR}{n-M},\qquad o'^{*}_j\le\frac{AR}{n-N}.
\end{equation}
Then there is a zero-one matrix with rows $[k]$ and columns $[m]$ of total $R$ whose row sums $o_i$ and column sums $o'_j$ are floors or ceilings of $o_i^*$ and $o'^{*}_j$. Moreover, if we take its cells with entry one as the open cells and read $v_i,u_j$ from~\eqref{eq:account}, then these sizes are floors or ceilings of $v_i^*,u_j^*$, their totals are $N$ and $M$, and every zero size remains zero.
\end{lemma}

\begin{proof}
By~\eqref{alt:totals}, the numbers $o_i^*$ sum to $R$, and so do the numbers $o'^{*}_j$. Consider the matrix $w_{ij}=o_i^*o'^{*}_j/R$, which has row sums $o_i^*$ and column sums $o'^{*}_j$. For $n\ge DA$, \eqref{eq:marginbounds} gives $w_{ij}\le1$. At $n=DA-1$ some entries might exceed one, but each by at most $1/R$, since
\[
       o_i^* o'^{*}_j\le\frac{DA R^2}{(n-M)(n-N)}
        =\frac{DA R^2}{nR+MN}\le\frac{DA}{n}R\le R+1,
\]
where the last inequality uses $R\le n$. As $(x-1)_+\le x/(R+1)$ for $0\le x\le(R+1)/R$, it follows that
\begin{equation}\label{eq:excessone}
      \sum_{i,j}(w_{ij}-1)_+
             \le\sum_{i,j}\frac{w_{ij}}{R+1}
             =\frac{R}{R+1}<1.
\end{equation}
It therefore suffices to round the entries to integers without increasing this sum of excesses.

To round the sums and the entries at the same time, we append one column with entries $\lceil o_i^*\rceil-o_i^*\in[0,1)$ and one row with entries $\lceil o'^{*}_j\rceil-o'^{*}_j\in[0,1)$, with zero in the new corner. Then every row and column sum is an integer, the new ones too since $R$ is an integer, and we keep all these sums fixed.

Consider the bipartite graph on the rows and columns whose edges are the nonintegral entries. As every sum is an integer, this graph has no vertex of degree one, so while it has an edge it contains a cycle, which is even. Along this cycle we increase and decrease the entries alternately by the same amount, in one of the two directions, until the first entry becomes an integer. Until then no entry crosses an integer, so the added entries stay in $[0,1]$ and the sum of the excesses over one is affine in the amount. We take the direction in which this sum does not increase. Each such step keeps all integral entries fixed and makes at least one more entry integral, and no entry becomes negative. When all entries are integral, the sum of the excesses is still less than one by~\eqref{eq:excessone}, so no entry exceeds one.

We then remove the added row and column. Their sums were fixed and their common entry stayed zero, so the remaining total is $R$. Each added entry became $0$ or $1$, and an entry that was zero stayed zero. Thus the row sums $o_i$ and the column sums $o'_j$ are floors or ceilings of $o_i^*$ and $o'^{*}_j$, and equal to them where these are integers. As $D-f_i$ and $A-f'_j$ are integers, the sizes $v_i,u_j$ are floors or ceilings of $v_i^*,u_j^*$, and every zero size remains zero. Their totals are $N$ and $M$ by~\eqref{alt:totals}, as the matrix has total $R$.
\end{proof}

\subsection{Choosing class sizes that allow rounding}
It remains to find real sizes satisfying~\eqref{eq:marginbounds} that give size zero to the parts with many heavy vertices. On each side, we give almost all classes a common size and make the required reductions in a small number of classes. We give the details for the rows, and we set
\[
             z=\frac{DN}{n-M},\qquad D-z=\frac{DR}{n-M}.
\]
The bound $o_i^*\le D-z$ holds if and only if $v_i^*\ge z-f_i$. If every class starts at size $z$, we may therefore reduce the size in row $i$ by up to $\min\{f_i,z\}$. By~\eqref{alt:totals} the sizes must be reduced by
\[
                     kz-N=\frac zD\sum_i f_i
\]
in total.

Let $E$ be the set of indices of the $\lceil\psi^2 k\rceil$ rows with the largest possible reductions $\min\{f_i,z\}$, breaking ties in favor of larger $h_{P_i}$. We have $|E|=o(\psi k)$ and
\begin{equation}\label{eq:absorb}
             \sum_{i\in E}\min\{f_i,z\}\ge\frac zD\sum_i f_i .
\end{equation}
To prove this inequality, we give row $i$ the weight $\max\{f_i,z\}/D$, so that the right side is $\sum_i\min\{f_i,z\}\max\{f_i,z\}/D$. A weighted sum of the reductions with weights in $[0,1]$ of total at most $|E|$ is at most the sum of the $|E|$ largest reductions. Every weight is at most one, since $f_i=o(D)$ by~\eqref{eq:partconditions} and $z\le2N/k=o(\psi^7D)$ by~\eqref{alt:totals} and~\eqref{eq:bothsmall}. By~\eqref{eq:bothsmall} the weights sum to at most
\[
           \frac1D\left(\sum_i f_i+kz\right)=o(\psi^7k)\le|E| .
\]

For $i\in E$, we set $v_i^*=(z-f_i)_+$. By~\eqref{eq:absorb}, these sizes together with size $z$ in all other rows have total at most $N$. We give the rows outside $E$ a common size $\lambda\ge z$ that makes the total exactly $N$. Thus
\[
  v_i^*=
   \begin{cases}
        (z-f_i)_+& i\in E,\\
        \lambda& i\notin E,
   \end{cases}
  \qquad z\le\lambda\le\frac{N}{k-|E|}\le 2N/k .
\]
In particular $v_i^*\ge z-f_i$ for every row, which is the first bound in~\eqref{eq:marginbounds}. Also $o_i^*>0$, since $f_i=o(D)$ and $v_i^*\le\lambda=o(D)$. The same construction on the columns, with $m,A,M,f'_j,h_{C_j}$ in place of $k,D,N,f_i,h_{P_i}$, yields the sizes $u_j^*$ and the second bound.

\parhead{Parts with many heavy vertices.}
We claim that
\begin{equation}\label{eq:active}
 \begin{aligned}
  v_i^*>0&\quad\Longrightarrow\quad h_{P_i}\le N/(\psi^3 k),\\
  u_j^*>0&\quad\Longrightarrow\quad h_{C_j}\le N/(\psi^3 m).
 \end{aligned}
\end{equation}
Both bounds use the larger total $N$, which suffices for~\ref{it:paletforbid} in $G_F$. There is nothing to check if $N=0$, since then $M=0$. Suppose that $h_{P_i}>N/(\psi^3k)$. Then~\eqref{alt:shortfall} and $\psi=o(\eps^{15})$ yield
\[
          f_i\ge \tfrac12\eps^{15}h_{P_i}>2N/k\ge z ,
\]
so this row has the largest possible reduction, $z$. By~\eqref{eq:heavycounts} the number of such rows is at most
\[
          \frac{\psi^3 k}{N}\sum_\ell h_{P_\ell}
                        \le 2\psi^3 k\eps^{-15}M/N <\psi^2 k .
\]
Here we used $M\le N$ and $\psi=o(\eps^{15})$. As ties are broken in favor of larger $h_{P_i}$, all these rows lie in $E$, so they have $v_i^*=0$. For columns the same argument applies with the bound $N/(\psi^3 m)$, since the column analogue of $z$ is at most $2M/m\le2N/m$ and $\sum_j h_{C_j}\le2\eps^{-15}N$.

We now round these sizes by Lemma~\ref{lem:rounding}. Every zero size remains zero, so~\eqref{eq:active} holds for the rounded sizes too. For $i\notin E$, we have $v_i\ge\lfloor\lambda\rfloor$, and for all $i$, we have $v_i\le\lceil\lambda\rceil$. Thus all but $o(\psi k)$ sizes are the maximum or one less, and the same holds on the columns. Each row has $o_i=D-f_i-v_i=(1+o(1))D$ open cells and each column $o'_j=(1+o(1))A$, so each row omits $o(m)$ cells and each column omits $o(k)$ cells.

\subsection{The parity condition}
It remains to check the parity condition in~\ref{it:paletsizes}: if all positive sizes equal two, every component of the complement of the graph being colored has even order. Suppose that $N>0$ and every positive $v_i$ equals two, so that $N$ is even. We show that the complement of $G_F$ is connected if $N\ge2A$, and otherwise we change two row sizes from $2,2$ to $1,3$ without changing any column sum.

If $N\ge2A$, then by Lemma~\ref{lem:units} the complement of $G_F$ has minimum degree at least $N-A\ge N/2$. Hence it is connected, and its order $N$ is even, as~\ref{it:paletsizes} requires.

If $N<2A$ instead, then $N+1<2A$ since $N$ is even. Here we need the lower bound $n\ge DA-1$ again. Together with~\eqref{alt:totals} it yields $mA\ge n-N\ge DA-1-N$. Thus every row $i$ with $v_i=2$ has an omitted cell, since
\[
          m-o_i=m-D+f_i+v_i\ge v_i-(N+1)/A>0.
\]
Since some $v_i=2$ and $v_i\le\lceil\lambda\rceil$, we have $\lambda>1$. Outside $E$ every $v_i$ is at least $\lfloor\lambda\rfloor\ge1$, hence equals two. We choose a row $i\notin E$ and open one of its omitted cells, and in the same column we omit an open cell of another row $i'\notin E$. This is possible since $|E|=o(k)$ and the column has only $o(k)$ omitted cells.

By~\eqref{eq:account}, the class sizes of rows $i$ and $i'$ change from $2,2$ to $1,3$, so the positive row sizes are no longer all two. The column sums and all zero sizes are unchanged, so~\eqref{eq:active} still holds, and outside $E$ only row $i$ now differs from the maximum by more than one.

If needed, we make the same change on the columns, with $M,D$ in place of $N,A$, which keeps all row sizes. This is possible since every row still omits only $o(m)$ cells, as we changed at most one cell in each row. Thus on each side the sizes satisfy~\ref{it:paletsizes} with $\beta=\psi$, since $1/k,1/m=o(\psi)$.

\subsection{The two colorings}
\begin{proof}[Proof of Proposition~\ref{prop:both}]
We use the parts, pairs, sizes and open cells just constructed, so~\ref{it:table} holds.

For both colorings, we apply Lemma~\ref{lem:palettes} with $\gamma/4$ in place of $\gamma$ and $\beta=\psi$. By~\eqref{eq:parameters} and~\eqref{eq:bothconstants}, $s^{-o(1)}\le\gamma/4\le(\log s)^{-8}$ and $\psi=o((\gamma/4)^c)$ for every fixed $c>0$. In the coloring of $G_H$, we have $K=m$ and $B=D$, and in that of $G_F$, we have $K=k$ and $B=A$. By~\eqref{alt:totals} and~\eqref{eq:bothsmall}, $K=(1+o(\psi^7))B$ and $K\ge\sqrt{s}$. Lemma~\ref{lem:units} therefore implies
\[
       |N_{G_J}[v]|\le(1+\psi)K,\qquad
       t_{G_J}(v)\le(1-\gamma/2)B^2\le(1-\gamma/4)K^2 ,
\]
which is~\ref{it:paletdegree}. Condition~\ref{it:paletsizes} holds after the parity adjustments. As at most a fraction $\psi$ of the sizes on each side are more than one below the maximum, we have
\[
        N\ge(1-\psi)k(\max_i v_i-1),\qquad
        M\ge(1-\psi)m(\max_j u_j-1).
\]
Hence each row class, counting pairs once, has size at most $1+2N/k=o(D)$ and each column class at most $1+2M/m=o(A)$. Thus~\ref{it:divided} holds as explained after Lemma~\ref{lem:palettes}, and by Section~\ref{subsec:weights} every member of $\mathcal T_J$ has size at most $B\le2K$.

\parhead{Forbidden colors.}
We first apply Lemma~\ref{lem:palettes} to $G_H$, with the sizes $u_j$ and no prohibitions. In $G_F$, we forbid colors by the rule of Section~\ref{subsec:colored}, for the rows with $v_i>0$. Only columns with $u_j>0$ contribute, so by~\eqref{eq:prohibitions} and~\eqref{eq:active} each color is forbidden at no more than
\[
               \frac{N}{\psi^3 k}\frac{N}{\psi^3 m}\le\psi N
\]
vertices, since $N/(km)=o(\psi^7)$. This is the second bound in~\ref{it:paletforbid}.

For the first bound, if $N<\psi^3 k$, then $h_{P_i}<1$ for each row with $v_i>0$ by~\eqref{eq:active}, so no color is forbidden. Otherwise $\min\{k,N\}\ge\psi^3k$, and by~\eqref{eq:prohibitions} at most
\[
        4\eps^{-30}\max_j u_j
                    \le4\eps^{-30}(1+2M/m)=o(\psi^6 k)
\]
colors are forbidden at each vertex. Here $\eps^{-30}=o(\psi^6k)$ as $\eps^{-30}\psi^{-6}=s^{o(1)}=o(k)$, and $\eps^{-30}M/m=o(\psi^6k)$ as $\eps^{-30}\psi=o(1)$ and $M/m=o(\psi^7k)$ by~\eqref{eq:bothsmall} and $km=(1+o(1))n$. As $\psi\min\{k,N\}\ge\psi^4k$, this proves~\ref{it:paletforbid}.

Lemma~\ref{lem:palettes} therefore yields a coloring of $G_F$ with the sizes $v_i$. Both colorings are proper and respect the prohibitions, so~\ref{it:heavy} holds. The two bounds in~\eqref{eq:colorbounds} give~\ref{it:neighbors} by Section~\ref{subsec:weights}. Condition~\ref{it:fixed} is vacuous since $\varphi$ is empty, so $H$ and $F$ pack by Lemma~\ref{lem:finish}.
\end{proof}
\section{When many vertices of \texorpdfstring{\(F\)}{F} lie outside its parts}\label{sec:many}

In this section, we prove Proposition~\ref{prop:many}, so we assume
\[
 DA-1\le n\le(1+2\delta)DA,\qquad r(H)\le\delta,\qquad r(F)\ge3\psi^8.
\]
Since $r(F)\ge3\psi^8$, many vertices of $F$ lie outside the columns. The number $m$ of columns can then be much smaller than $D$, even zero, and we may be unable to color all of $G_H$ with $m$ colors. We therefore allow vertices outside the rows to go directly to vertices outside the columns.

To see how many vertices of $F$ outside the columns a row needs, suppose first that $n=DA$ and that there are $A$ rows of size $D$ and $m$ columns of size $A$. If each row sends one vertex to each column, exactly
\[
                              g=D-m
\]
vertices of each row remain, and these $gA$ vertices go to the $gA$ vertices of $F$ outside the columns. In the actual graphs some vertices of $F$ outside the columns may also be needed as images of vertices of $H$ outside the rows.

\begin{enumerate}[label=\upshape(M\arabic*)]
\item\label{it:manysample} If $m>0$ and $G_H$ has vertices, color a sample of $G_H$ to obtain the column classes. Otherwise color nothing. Let $X_0$ consist of the outside vertices of $H$ left uncolored.
\item\label{it:manyopen} Choose the open cells. This determines the size of each row class, counting each pair once.
\item\label{it:manyjoint} Pack the disjoint union of $H[X_0]$ and one clique of the required order for each row against $G_F$, sending $X_0$ to outside vertices of $F$. The images of $X_0$ give $\varphi$, and the images of the cliques give the row classes.
\end{enumerate}

Steps~\ref{it:manysample} and~\ref{it:manyopen} prepare the packing in step~\ref{it:manyjoint}. Let $N$ be its order. As the product of the two degree bounds may exceed $N$ only slightly and the degree bound on the $F$ side is $A$, both $\Delta(H[X_0])$ and the orders of the cliques must be at most about $N/A$. Step~\ref{it:manysample} keeps $\Delta(H[X_0])$ close to $g$ or below, and we will have $N\ge gA-1$. Step~\ref{it:manyopen} keeps the order of each clique close to the average, which is itself close to $N/A$.

\subsection{The column classes}\label{subsec:columns}

We form the rows with a much smaller cutoff than the columns, since in step~\ref{it:manyjoint} the deficits in $F$ must exceed the errors coming from the rows. We set
\[
          \alpha=\exp(-(\log s)^{4/5}),\qquad \xi=\exp(-(\log s)^{3/5}).
\]
In the list $\delta,\alpha,\xi,\psi,\eps,1/\log s$, with $\psi,\eps$ as in~\eqref{eq:parameters}, each term is little-oh of every fixed positive power of the next. We use the parts and notation of Section~\ref{sec:table} with the cutoffs
\begin{equation}\label{eq:manyconstants}
             \gamma_H=\alpha^2,\qquad \gamma_F=\xi^4.
\end{equation}
Since $r(H)\le\delta$, condition~\ref{it:part-disjoint} yields $|X|\le\delta n/\alpha^2$. Together with $n\le(1+2\delta)DA$, this implies
\begin{equation}\label{eq:manysize}
            |X|<\alpha n,\qquad DA-1\le n\le (1+\alpha)DA .
\end{equation}
By~\ref{it:part-size}, using $4\alpha^2/\eps\le\alpha$ and $4\xi^4/\eps\le\xi^3$, we have
\begin{equation}\label{eq:manyparts}
\begin{aligned}
 \bigl||P_i|-D\bigr|&\le\alpha D,&e_H(P_i,\overline{P_i})&\le\alpha D^2,\\
 \bigl||C_j|-A\bigr|&\le\xi^3A,&e_F(C_j,\overline{C_j})&\le\xi^3A^2 .
\end{aligned}
\end{equation}
The rows cover $n-|X|=(1\pm\alpha)kD$ vertices, and hence $k=(1+O(\alpha))A$.

\parhead{Where to send the uncolored vertices.}
An edge from an image of $X_0$ to a column can cause conflicts when we fill that column. We therefore send $X_0$ into the set of vertices with few neighbors in the columns,
\[
         Y^+=\{y\in Y:d_F(y,\textstyle\bigcup_j C_j)\le\xi A\}.
\]
Most of the total deficit of $F$ lies on $Y^+$. Indeed, there are at most $2n/A$ columns, and by~\ref{it:part-size} the deficits in each column sum to at most $4\xi^4A/\eps\le \xi^3A$, so the columns carry a total deficit of at most $2\xi^3n$. Each column has boundary at most $\xi^3A^2$, and each vertex of $Y\setminus Y^+$ receives more than $\xi A$ edges from the columns, so $|Y\setminus Y^+|\le(2n/A)\xi^3A^2/(\xi A)$. As $r(F)\ge3\psi^8$ and $r(y)\le1$, we obtain
\begin{equation}\label{eq:freeF}
        |Y\setminus Y^+|\le 2\xi^2n,\qquad
        \sum_{y\in Y^+} r(y)\ge2\psi^8 n.
\end{equation}
In particular $|Y|\ge2\psi^8n$, and so $m(1-\xi^3)A\le n-|Y|\le(1-2\psi^8)n$ by~\eqref{eq:manyparts}. Together with~\eqref{eq:manysize} this implies
\begin{equation}\label{eq:manycounts}
         g=D-m\ge \psi^8D/2 .
\end{equation}

\parhead{The graph to be colored first.}
By~\ref{it:part-nonedges}, each row $P_i$ contains $(|P_i|-D)_+$ disjoint nonedges. We take them as the candidate pairs of $G_H$ and let $M=|V(G_H)|$. Then
\begin{equation}\label{eq:AG}
 \begin{gathered}
   (A-k)D-1\le M=n-\sum_i\min\{|P_i|,D\}\le4\alpha DA,\\
   |N_{G_H}[v]|\le D,\qquad
     t_{G_H}(v)\le(1-\alpha^2/2)D^2
                         \qquad (v\in V(G_H)).
 \end{gathered}
\end{equation}
Indeed, each candidate pair is one vertex of $G_H$ and each vertex of $X$ represents itself, so $M=|X|+\sum_i(|P_i|-D)_+$. The lower bound on $M$ follows from $n\ge DA-1$, and the upper bound from $|X|\le2\alpha DA$ and the at most $\alpha D$ pairs in each of the $k\le2A$ rows. These pairs satisfy~\eqref{eq:partconditions} with $a=\alpha$, so Lemma~\ref{lem:units} yields the second line.

A well-distributed sample containing a fraction $m/D$ of $V(G_H)$ leaves about $D-m$ uncolored vertices in each set of $D$ vertices. We need this upper bound for the neighborhoods in $G_H$, to bound $\Delta(H[X_0])$, and for the members of $\mathcal T_H$, to bound conflicts with $\varphi$. We also need at least $A-k$ vertices in each class, so that even a column of size $A$ needs at most $k$ open cells.

\begin{lemma}\label{lem:columns}
Let $0<1/s\ll 1$, let $\alpha=\exp(-(\log s)^{4/5})$ and $\xi=\exp(-(\log s)^{3/5})$, and let $H,F$ satisfy the hypotheses of Proposition~\ref{prop:many}. Let the parts be those of Section~\ref{sec:table} with~\eqref{eq:manyconstants}, and let the candidate pairs of $G_H$ be $(|P_i|-D)_+$ disjoint nonedges in each row $P_i$. Then there is a proper partial coloring of $G_H$ with classes $I_1,\ldots,I_m$, one for each column, with the following properties, where $u_j=|I_j|$, $U_j=\eta_H^{-1}(I_j)$ and $X_0=X\setminus\bigcup_j U_j$.
\begin{enumerate}[label=\upshape(U\arabic*)]
\item\label{it:col-size} $A-k\leq u_j\leq 5\alpha A$ for every $j\in[m]$.

\item\label{it:col-deg} $|Z\cap X_0|\le D-m+\xi^{30}D$ for each set $Z$ that is an open neighborhood in $G_H$ or a member of $\mathcal T_H$.

\item\label{it:col-T} The sets $I_1,\ldots,I_m$ satisfy~\eqref{eq:classtests} in $G_H$ with $\mathcal T_H$ and $\Gamma_H$. That is, with $T=(\log s)^2$, each $I_j$ intersects every member of $\mathcal T_H$ in at most $T$ vertices, and if an edge of $F$ joins two distinct columns $C_j$ and $C_{j'}$, then each vertex of $I_{j'}$ has at most $T$ neighbors in $I_j$.
\end{enumerate}
\end{lemma}

When $m=0$, we take no classes and $X_0=X$. Then~\ref{it:col-deg} holds since every set in it has at most $D$ vertices, and the other conditions are vacuous. Whether or not there are columns, \ref{it:col-deg} implies $d_H(x,X_0)\le g+\xi^{30}D$ for every represented vertex $x$, since the neighbors of $x$ in $X_0$ are distinct neighbors of $\eta_H(x)$ in $G_H$.

We fix classes as in Lemma~\ref{lem:columns}. The candidate pairs that receive a color become the chosen pairs. In particular,
\[
          p_i\le (|P_i|-D)_+\le\alpha D,\qquad |U_j|\le2u_j\le10\alpha A .
\]

\subsection{The graphs for the joint choice}\label{subsec:omissions}
By~\ref{it:part-nonedges}, each column $C_j$ contains $p'_j=(|C_j|-A)_+$ disjoint nonedges. We use all of them as candidate pairs, and by~\eqref{eq:manyparts} they satisfy~\eqref{eq:partconditions} with $a=\xi^3$. We form $G_F$ from these pairs and all of $Y$. Its order satisfies
\[
         N=|Y|+\sum_jp'_j=n-\sum_j\min\{|C_j|,A\}
              =gA+O(\xi^3DA),\qquad N\ge gA-1 ,
\]
since $N\ge n-mA$, the sum differs from $mA$ by at most $m\xi^3 A$, and $n=DA+O(\alpha DA)$ by~\eqref{eq:manysize}.

By~\eqref{eq:account}, column $j$ needs
\[
            o'_j=|C_j|-p'_j-u_j=\min\{|C_j|,A\}-u_j
\]
open cells. As $(1-\xi^3)A\le\min\{|C_j|,A\}\le A$ by~\eqref{eq:manyparts} and $A-k\le u_j\le(1-\xi^3)A$ by~\ref{it:col-size}, we have $0\le o'_j\le k$. We place the open cells in cyclic order as in Section~\ref{subsec:opencells}, so the numbers $o_i$ of open cells in the rows differ by at most one.

Row $i$ receives a class of size $v_i=|P_i|-p_i-o_i$. We have $v_i\ge g-\alpha D>0$ since $o_i\le m$, and the sizes differ by at most $2\alpha D+1$, since $D-\alpha D\le |P_i|-p_i\le D+\alpha D$ as $0\le p_i\le(|P_i|-D)_+$. For their total, we use $\sum_i o_i=\sum_j o'_j=n-N-\sum_j u_j$, by the formula for $N$, and $\sum_j u_j=|X|-|X_0|+\sum_i p_i$, which yield
\[
             \sum_i v_i=n-|X|-\sum_i p_i-\left(n-N-\sum_j u_j\right)=N-|X_0|.
\]

For step~\ref{it:manyjoint}, we take a new clique $Q_i$ of order $v_i$ for each row, writing $Q_i$ also for its vertex set, and we pack
\[
                         Q=H[X_0]\ \dot\cup\ \bigcup_i Q_i
                        \quad\text{against}\quad G_F .
\]
Both graphs have order $N$. A packing $\pi\colon V(Q)\to V(G_F)$ with $\pi(X_0)\subseteq Y^+$ makes both choices (Figure~\ref{fig:joint}).
\begin{itemize}[leftmargin=*]
 \item The restriction $\varphi=\pi|_{X_0}$ is a partial packing from $X_0$ to $W=\pi(X_0)$, since all edges of $F[Y]$ occur in $G_F$.
 \item The sets $\pi(Q_i)$ are independent in $G_F$, as each $Q_i$ is a clique, and they partition $V(G_F)\setminus W$, which contains all vertices representing pairs. We take them as the color classes of $G_F$, so the row classes are $V_i=\eta_F^{-1}(\pi(Q_i))$.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10mm,y=8mm,font=\small]
\node[inkblue] at (1.55,3.9) {$Q$};
\node[inkblue] at (7,3.9) {$G_F$};
\node[inkblue] at (12.45,3.9) {$F$};
\foreach \x in {1.55,7,12.45}{
 \draw[inkblue!35,rounded corners=3pt] (\x-1.55,2.1) rectangle (\x+1.55,3.48);
 \draw[teal!55,rounded corners=3pt] (\x-1.55,-.40) rectangle (\x+1.55,1.22);
}
\node at (1.55,3.09) {$H[X_0]$};
\node at (7,3.09) {$W\subseteq Y^+$};
\node at (12.45,3.09) {$W=\varphi(X_0)$};
\draw[inkblue,thick] (.6,2.48) to[bend right=17] (2.5,2.48);
\foreach \x in {.6,1.55,2.5,6.05,7,7.95,11.5,12.45,13.4}
  \fill[inkblue] (\x,2.48) circle (2.3pt);
\draw[rust,densely dashed] (.6,2.48)--(.65,.38) (.6,2.48)--(1.55,.9) (.6,2.48)--(2.45,.38);
\fill[rust] (.6,2.48) circle(2.5pt) node[above=1pt] {$x$};
\fill[rust] (6.05,2.48) circle(2.5pt);
\fill[rust] (11.5,2.48) circle(2.5pt);
\draw[teal,thick] (.65,.38)--(1.55,.9)--(2.45,.38)--cycle;
\foreach \p in {(.65,.38),(1.55,.9),(2.45,.38),(6.1,.66),(7,.66),(7.9,.66),(11.3,.66),(12.05,.66),(12.85,.66),(13.6,.66)}
  \fill[teal] \p circle (2.3pt);
\draw[teal] (7,.66) circle(4.8pt);
\draw[teal] (12.45,.66) ellipse [x radius=.63,y radius=.31];
\node at (1.55,-.03) {$Q_i$};
\node at (7,-.03) {$\pi(Q_i)$};
\node at (12.45,-.03) {$V_i$};
\foreach \y in {2.6,.46} \draw[inkblue,thick,-Stealth] (3.34,\y)--node[above] {$\pi$} (5.21,\y);
\draw[inkblue,thick,-Stealth] (8.79,2.6)--node[above] {identity} (10.66,2.6);
\draw[teal,thick,-Stealth] (8.79,.46)--node[above] {$\eta_F^{-1}$} (10.66,.46);
\end{tikzpicture}
\caption{The packing $\pi$ sends $H[X_0]$ to $W$ (above) and each clique $Q_i$ to an independent set $\pi(Q_i)$ (below). The circled vertex represents a pair, which gives two members of $V_i$. When $x$ is heavy for $P_i$, the extra dashed edges $zx$ with $z\in Q_i$, added in Section~\ref{subsec:joint}, ensure that $\varphi(x)$ has no neighbor in $V_i$. Only selected vertices and edges are shown.}\label{fig:joint}
\end{figure}

\subsection{Packing with the auxiliary graph}\label{subsec:joint}

We apply Lemma~\ref{lem:graphs} to $Q$ and $G_F$ with the parameters and degree bounds
\[
 \begin{aligned}
   \zeta&=\psi^8/2,& \zeta'&=\xi^5,& q&=\min\{\zeta,\zeta'\}^5=\xi^{25},\\
   b_Q&=(1+q/100)N/A,& b_{G_F}&=A,
 \end{aligned}
\]
where the larger parameter $\zeta$, which comes from the bound on the average $\bar t_{G_F}$ below and allows more forbidden assignments, goes with the vertices of $Q$ and $\zeta'$ with those of $G_F$. The bound $b\le s^{O(1)}$ in~\ref{it:graphs-deg} and the occurrence bound in~\ref{it:graphs-tests} apply only to the first graph in Lemma~\ref{lem:graphs}. If $D=s$, then $Q$ is the first graph. If $A=s<D$, then $G_F$ is the first graph, and the two degree bounds and the two parameters are interchanged. In either case, we write $\pi$ for the packing as a map from $V(Q)$ to $V(G_F)$.

\parhead{The degrees and the two averages.}
To keep the relative error in the product $b_Qb_{G_F}$ to $O(q)$, we compare the clique sizes directly with $N/A$. The estimate $N=gA+O(\xi^3DA)$ alone allows an error $O(\xi^3D)$ in $N/A$, much larger than $qg$. Since $k=(1+O(\alpha))A$, $N\le n$ and $|X_0|\le\alpha n$, the average $(N-|X_0|)/k$ of the $v_i$ differs from $N/A$ by $O(\alpha D)$. The sizes differ by at most $2\alpha D+1$, so
\[
        v_i=N/A+O(\alpha D+1),\qquad N/A\ge g-1/A.
\]

By~\eqref{eq:manycounts}, $\alpha D+\xi^{30}D+1=o(qg)$, since $\xi^{30}/(q\psi^8)=\xi^5/\psi^8=o(1)$. Thus $v_i\le b_Q$ for every $i$, and by~\ref{it:col-deg} and $N/A\ge g-1/A$ we have
\[
                 \Delta(H[X_0])\le g+\xi^{30}D\le (1+q/100)N/A=b_Q .
\]
This proves $\Delta(Q)\le b_Q$, while Lemma~\ref{lem:units} implies $\Delta(G_F)<A$.

Both degree bounds are at least $s^{1-o(1)}\ge q^{-1000}$, the bound for the first graph is at most $2s$ as $b_Q\le(1+q/100)(1+\alpha)D$, and their product is $(1+q/100)N$. Also $q\ge s^{-1/1000}$ and $\zeta,\zeta'\le(\log s)^{-2}$. Thus~\ref{it:graphs-deg} holds.

For~\ref{it:graphs-tri}, Lemma~\ref{lem:units} yields $t_{G_F}(y)\le(1-\xi^4/2)A^2$ at every vertex $y$, and the average satisfies a stronger bound. Indeed, by~\eqref{eq:unitoutside} and~\eqref{eq:freeF},
\[
       1-\frac{\bar t_{G_F}}{A^2}\ge
             \frac{1}{2N}\sum_{y\in Y^+}r(y)\ge\psi^8,
\]
since $N\le n$. As $t_Q(x)$ and $\bar t_Q$ are at most $b_Q^2$, we obtain
\[
 \begin{aligned}
    t_Q(x)\bar t_{G_F}&\le(1+q/100)^2(1-\psi^8)N^2
                         \le(1-\zeta)N^2,\\
    t_{G_F}(y)\bar t_Q&\le(1+q/100)^2(1-\xi^4/2)N^2
                         \le(1-\zeta')N^2,
 \end{aligned}
\]
since $q=o(\xi^4)$, $\xi^4=o(\psi^8)$ and $\zeta'=\xi^5=o(\xi^4)$.

\parhead{Forbidden assignments.}
We forbid assignments of two kinds and check that at most $\zeta^5N/4$ are forbidden at each vertex of $Q$ and at most $\zeta'^5N/4$ at each vertex of $G_F$. First, we forbid every assignment from $X_0$ to $V(G_F)\setminus Y^+$. At each vertex of $G_F$ these are at most $|X_0|\le\alpha n=o(qN)$ assignments. At a vertex of $X_0$ the forbidden images are the vertices of $G_F$ representing pairs and the vertices in $Y\setminus Y^+$. By~\eqref{eq:manyparts} and~\eqref{eq:freeF} there are at most
\[
                    m\xi^3A+2\xi^2n=o(\zeta^5N)
\]
of them, since $N\ge gA-1$, $g\ge\psi^8D/2$ and $\zeta=\psi^8/2$. Here we need the larger parameter $\zeta$, since this bound is much larger than $qN$.

Second, if color $i$ is forbidden at a vertex of $G_F$ by the rule of Section~\ref{subsec:colored}, we forbid all assignments from $Q_i$ to this vertex. As $h_{P_i}\le 2\alpha\eps^{-15}D$ and $h_{C_j}\le A$ by~\eqref{eq:heavycounts}, at most $2\alpha\eps^{-15}DA$ assignments are forbidden at each vertex of $Q_i$ by~\eqref{eq:prohibitions}. At a vertex of $G_F$, we multiply the bound on forbidden colors in~\eqref{eq:prohibitions} by $\max_i v_i\le 2D$ and obtain at most $40\eps^{-30}\alpha DA$ by~\ref{it:col-size}. Both bounds are $o(qN)$.

\parhead{Extra neighbors.}
Suppose that $x\in X_0$ is heavy for $P_i$. If $\varphi(x)$ had a neighbor $y$ in $V_i$, then the many neighbors of $x$ in $P_i$ would all be ruled out as preimages of $y$. We prevent this by treating $x$ as adjacent to all of $Q_i$ (Figure~\ref{fig:joint}). By~\ref{it:arcs}, the bound $\Delta(Q)\le b_Q$ is needed only for $Q$ without these edges.

In~\ref{it:arcs}, each set $E_x$ has at most $q^{1000}b_Q$ vertices, but each vertex is allowed to lie in up to $b_Q/q$ of these sets. As $Q_i$ has more than $q^{1000}b_Q$ vertices, we list the added edges at their ends in $Q_i$, taking $E_x=\varnothing$ for $x\in X_0$ and, for each $z\in Q_i$,
\[
       E_z=\{x\in X_0:d_H(x,P_i)>\eps^{15}D\}.
\]
Since the boundary of $P_i$ has at most $\alpha D^2$ edges, $|E_z|\le\alpha\eps^{-15}D\le q^{1000}b_Q$, as $b_Q\ge g\ge\psi^8D/2$ and $\alpha$ is smaller than every fixed positive power of $\xi$. Each $x$ is heavy for at most $\eps^{-15}$ rows and each clique has at most $b_Q$ vertices, so $x$ lies in at most $\eps^{-15}b_Q\le q^{-1}b_Q$ of these sets. This proves both bounds in~\ref{it:arcs}.

\subsection{Intersection bounds for the joint choice}\label{subsec:rowcoloring}

It remains to choose the family $\mathcal Z$ in~\ref{it:graphs-tests}. For each row $i$, we collect its clique and the consecutive sets for $P_i$ of Section~\ref{subsec:weights}, restricted to $X_0$, in the family
\[
       \mathcal R_i=\{Q_i\}\cup\{S\cap X_0:S\in\mathcal T_H(P_i)\}.
\]
For $v\in U_j$, the images of its neighbors in $X_0$ restrict its image in $C_j$, so we also take $S_v=N_H(v)\cap X_0$. Even when $v$ lies in a pair, $S_v\subseteq N_{G_H}(\eta_H(v))$, as observed after Lemma~\ref{lem:columns}. Thus all these sets have at most $b_Q$ vertices by~\ref{it:col-deg} and the bound on $v_i$.

We use the conclusion~\eqref{eq:graphs} of Lemma~\ref{lem:graphs} with the packing $\pi$ or $\pi^{-1}$, according to which graph comes first, to obtain $|\pi(S)\cap Z|\le T=(\log s)^2$ for the following pairs $(S,Z)$.
\begin{enumerate}[label=\upshape(T\arabic*),leftmargin=*]
 \item\label{it:jfamily} For every $i$, the pairs $(S,Z)$ with $S\in\mathcal R_i$ and $Z\in\mathcal T_F$. For every $v\in U_j$, the pairs $(S_v,Z)$ with $Z\in\mathcal T_F(C_j)$. Those with $S=Q_i$ bound the intersections of the sets $\pi(Q_i)$ with the members of $\mathcal T_F$, and the others bound the edges that images of $X_0$ send to the columns.
 \item\label{it:jlight} For all rows $i,i'$ with $i=i'$ or $ii'\in E(\Gamma_F)$ (that is, an edge of $H$ joins $P_i$ and $P_{i'}$), the pairs $(S,N_{G_F}(\pi(z)))$ with $S\in\mathcal R_i$ and $z$ in a member of $\mathcal R_{i'}$. For joined rows, those with $S=Q_i$ and $z\in Q_{i'}$ bound the number of neighbors that a vertex of one row class has in the other. For $i=i'$, those with a clique and a consecutive set, in either order, will give the two degree bounds between $P_i$ and $V_i$ in~\ref{it:fixed}, even when $m=0$.
\end{enumerate}

\parhead{The family $\mathcal Z$.}
All subsets of $V(G_F)$ involved have at most $A$ vertices. We choose $\mathcal Z$ according to the order of the graphs, and in either case each vertex of the first graph occurs in $s^{O(1)}$ pairs, as~\ref{it:graphs-tests} requires.
\begin{itemize}[leftmargin=*]
\item Let $D=s$, so that $Q$ is the first graph. We put the pairs in~\ref{it:jfamily} and~\ref{it:jlight} into $\mathcal Z$, the latter as pairs with the vertex $z$. Each vertex of $Q$ lies in $O(D)$ of the sets in the families $\mathcal R_i$ and the sets $S_v$, since $d_H(x)<D$ for each $x\in X_0$. Also $|\mathcal T_F|=O(D^2)$ by~\eqref{eq:familycounts}.

For the pairs in~\ref{it:jlight}, each row has at most $1+2D^2$ choices of $i'$, each $\mathcal R_{i'}$ has $O(D)$ members by the bound after~\eqref{eq:familycounts}, and each member has at most $2D$ vertices. Thus each vertex lies in $S$ for $O(D^5)$ of these pairs. It is the vertex $z$ for at most as many, since it lies in $O(D)$ members of the families $\mathcal R_{i'}$, and each of them gives at most $1+2D^2$ rows $i$ and $O(D)$ sets $S\in\mathcal R_i$.
\item Let $A=s<D$, so that $G_F$ is the first graph and the packing is $\pi^{-1}$. As $|\pi^{-1}(Z)\cap S|=|\pi(S)\cap Z|$, we put each pair $(S,Z)$ in~\ref{it:jfamily} into $\mathcal Z$ as $(Z,S)$, with the subset of $V(G_F)$ first. In place of the pairs in~\ref{it:jlight}, we put into $\mathcal Z$ the pairs $(N_{G_F}(w),S)$ for all $w\in V(G_F)$ and all $S$ in the families $\mathcal R_i$. Taking $w=\pi(z)$ gives the bound in~\ref{it:jlight}, whatever the image of $z$. 

There are $O(A^2)$ sets in all the families $\mathcal R_i$, by~\eqref{eq:familycounts} and $k\le2A$. Each vertex of $G_F$ lies in at most $A$ neighborhoods and in at most $2A$ members of $\mathcal T_F$, counting the column indices even when sets coincide. For a member from column $j$ there are at most $|U_j|\le A$ sets $S_v$. Hence each vertex of $G_F$ occurs in $O(A^3)$ pairs.
\end{itemize}

\begin{proof}[Proof of Proposition~\ref{prop:many} assuming Lemma~\ref{lem:columns}]
We take the packing $\pi$ of Lemma~\ref{lem:graphs} and obtain $\varphi$ and the row classes as in Section~\ref{subsec:omissions}, so~\ref{it:table} holds. The two partial colorings are proper and respect the forbidden colors, so~\ref{it:heavy} holds. The classes satisfy~\eqref{eq:classtests} in $G_H$ by~\ref{it:col-T}, and in $G_F$ by the pairs in~\ref{it:jfamily} with $S=Q_i$ and those in~\ref{it:jlight} with $S=Q_i$ and $z\in Q_{i'}$ for joined rows. Thus~\ref{it:neighbors} holds.

For~\ref{it:fixed}, we already have $|U_j|\le10\alpha A\le\eps^{30}A$, and each $w\in W$ has at most $\xi A\le\eps^{10}A$ neighbors in all columns together since $W\subseteq Y^+$.

\parhead{Between $P_i$ and $V_i$.}
Each $v\in P_i$ has at most $3\eps D$ neighbors $x$ in $X_0$ by~\ref{it:part-deg}, and each of them lies in a member of $\mathcal R_i$, as $d_H(x,P_i)>0$. By the pairs in~\ref{it:jlight} with $i'=i$, $S=Q_i$ and $z=x$, and by~\eqref{eq:unitvertices}, $\varphi(x)$ has at most $2T$ neighbors in $V_i$. Thus $d_{B_\varphi}(v,V_i)\le6\eps TD\le\sqrt\eps D$.

Conversely, fix $y\in V_i$ and consider
\[
                 I_y=\{x\in X_0:\varphi(x)y\in E(F)\}.
\]
Each $x\in I_y$ is light for $P_i$. Indeed, let $\eta_F(y)=\pi(z)$ with $z\in Q_i$. Then $\pi(x)\pi(z)$ is an edge of $G_F$, as $\varphi(x)y\in E(F)$, so $\pi(I_y)\subseteq N_{G_F}(\pi(z))$. Since $\pi$ treats $xz$ as an edge whenever $x\in E_z$, we have $x\notin E_z$. The pairs in~\ref{it:jlight} with this $z$ show that $I_y$ intersects every set in $\mathcal T_H(P_i)$ in at most $T$ vertices. Thus~\eqref{eq:lighttest} yields
\[
              d_{B_\varphi}(y,P_i)\le e_H(I_y,P_i)\le\eps^{13}D .
\]

\parhead{Assignments to the columns.}
For $v\in U_j$, the images of the vertices of $S_v$ lie in $Y^+$, so they are light for $C_j$. By the pairs in~\ref{it:jfamily} and by~\eqref{eq:lighttest},
\[
           d_{B_\varphi}(v,C_j)\le e_F(\varphi(S_v),C_j)\le\eps^{13}A .
\]
In the other direction, each vertex of $C_j$ has at most $|U_j|\le\eps^{30}A$ neighbors in $U_j$ in $B_\varphi$.

Finally, each assignment from $P_i$ to $C_j$ that conflicts with $\varphi$ lies in $N_H(x)\times N_F(\varphi(x))$ for some $x\in X_0$. Therefore
\[
             e_{B_\varphi}(P_i,C_j)
                \le\sum_{x\in X_0}d_H(x,P_i)d_F(\varphi(x),C_j).
\]
We give each $x\in X_0$ the weight $d_F(\varphi(x),C_j)$ and all other vertices outside $P_i$ the weight zero. These weights sum to at most $\eps^{13}A$ on each consecutive set for $P_i$. Indeed, as every vertex of $X_0$ represents itself, the vertices of $X_0$ in such a set, if any, form a member of $\mathcal R_i$. By the pairs in~\ref{it:jfamily}, their images intersect each member of $\mathcal T_F(C_j)$ in at most $T$ vertices, and these images lie in $Y^+$ and so are light for $C_j$. Thus~\eqref{eq:lighttest} yields the bound. Applying~\eqref{eq:consecutive} in $H$ with $\ell=D$, we obtain
\[
                   e_{B_\varphi}(P_i,C_j)
                         \le\eps^{13}A(D+\alpha D)\le\eps^{10}DA .
\]
This proves~\ref{it:fixed}, and $H$ and $F$ pack by Lemma~\ref{lem:finish}.
\end{proof}

\subsection{Sampling for the first coloring}\label{subsec:sample}
We color a random sample of $G_H$, in the notation of Section~\ref{subsec:columns}.

\begin{proof}[Proof of Lemma~\ref{lem:columns}]
We may assume $m>0$, as explained after the statement of the lemma. For $m<\xi^{30}D$, the bound in~\ref{it:col-deg} is automatic, and in this range, we enlarge the sample, color it with more colors and keep only the first $m$ classes. The larger sample gives at least $\sqrt s$ colors for Lemma~\ref{lem:palettes} and keeps the errors in the induced degrees and numbers of edges small relative to the number of colors. We set
\[
 \kappa=\max\{m,\lceil\xi^{30}D\rceil\},\qquad p=\kappa/D.
\]
Then $\kappa\ge\sqrt s$, and $\xi^{30}\le p\le1-\psi^8/3$ by~\eqref{eq:manycounts}.

We round $pM$ up so that every class has at least $A-k$ vertices, as~\ref{it:col-size} requires. The lower bound on $M$ in~\eqref{eq:AG}, which comes from $n\ge DA-1$, and $p<1$ yield
\[
              pM\ge(A-k)\kappa-p>(A-k)\kappa-1 .
\]
Thus $\lceil pM\rceil\ge(A-k)\kappa$. We set $N_S=\lceil pM\rceil$, increased by one if $\lceil pM\rceil=2\kappa$ to avoid the parity condition in~\ref{it:paletsizes}. We have $N_S\le M$, since if $\lceil pM\rceil=2\kappa$, then $pM>2\kappa-1\ge\kappa=pD$, so $M>D$ and $(1-p)M\ge\psi^8D/3>2$. We choose nonnegative integer class sizes $n_1,\ldots,n_\kappa$ with sum $N_S$ that differ by at most one. Then
\[
             A-k\le \min_j n_j\le\max_j n_j\le M/D+2\le 5\alpha A .
\]
If $M=0$, then $A\le k$ by~\eqref{eq:AG}, and the empty classes satisfy the lemma. So we may assume $M>0$.

\parhead{One sample for all the bounds.}
Let $\sigma$ be a uniform random ordering of $V(G_H)$, with $\sigma(a)$ the vertex in position $a$, and let $S$ consist of the first $N_S$ vertices.

Let $Z$ range over the open neighborhoods in $G_H$ and the members of $\mathcal T_H$, each of which has at most $D$ vertices. We set $\beta=s^{-1/10}$ and claim that with positive probability every such $Z$ satisfies
\begin{equation}\label{eq:sample}
   \bigl||Z\cap S|-p|Z|\bigr|\le\beta\kappa,\qquad
   2e_{G_H}(Z\cap S)\le p^2\cdot 2e_{G_H}(Z)+\beta\kappa^2 .
\end{equation}
The second inequality is needed only for neighborhoods.

We apply Lemma~\ref{lem:moments} with $D^{-1/8}$ in place of $\eta$ to $|Z\cap S|/D$, to $|Z\setminus S|/D$ and to $2e_{G_H}(Z\cap S)/D^2$. The second sum gives the lower bound on $|Z\cap S|$. These are sums over single positions or pairs of positions, using the first $N_S$ positions for the two sums inside $S$ and the rest for the complement. Each vertex lies in $S$ with probability $N_S/M$, and two distinct vertices both lie in $S$ with probability at most $(N_S/M)^2$. In the upper bounds for these expectations, we may replace $N_S/M$ by $p$ with error $O(1/D)$ after normalization, since $0\le N_S/M-p\le 2/M$ and $|Z|\le\min\{M,D\}$. For the sum over the complement, we use $1-N_S/M\le1-p$. 

By the swap described after Lemma~\ref{lem:moments}, each prescription changes $|Z\cap S|$ by at most one and $2e_{G_H}(Z\cap S)$ by at most $4D$. Thus $3\lceil D^{1/4}\rceil$ prescriptions change each normalized expectation by $O(D^{-3/4})$. After normalization, the allowances in~\eqref{eq:sample} are $\beta p$ and $\beta p^2$, and $D^{-1/8}=o(\beta p^2)$ since $p\ge\xi^{30}$. Hence the probability that~\eqref{eq:sample} fails for a given $Z$ is at most $\exp(-\Omega(D^{1/8}))$, even given the vertex at one position.

There may be too many sets $Z$ for a union bound, so we use Lemma~\ref{lem:lll}. We write the failure of~\eqref{eq:sample} for $Z$ as a disjoint union of events, each specifying the positions of all vertices of $Z$, and join two events if they share a position or a vertex. Then Lemma~\ref{lem:swap} applies with unrestricted lists. Each vertex lies in $O(D)$ of the sets $Z$, so the probabilities of the events using a given vertex sum to $O(D)\exp(-\Omega(D^{1/8}))$. For a fixed position $a$, we condition on the vertex $\sigma(a)$. An event for $Z$ uses $a$ precisely when it places a vertex of $Z$ at $a$. Hence, by the bound given the vertex at one position, the probabilities of the events using $a$ sum to
\[
   \sum_v\Pr(\sigma(a)=v)
        \sum_{Z\ni v}\Pr(\text{\eqref{eq:sample} fails for }Z\mid\sigma(a)=v)
            \le O(D)\exp(-\Omega(D^{1/8})).
\]
Each event uses at most $D$ positions and $D$ vertices, so Lemma~\ref{lem:lll} yields~\eqref{eq:sample}.

In particular, for $Z=N_{G_H}(v)$, \eqref{eq:AG} and $pD=\kappa$ imply $|Z\cap S|\le(1+\beta)\kappa$ and
\[
               2e_{G_H}(Z\cap S)
                  \le(1-\alpha^2/2+\beta)\kappa^2 .
\]

\parhead{Coloring the sample.}
We apply Lemma~\ref{lem:palettes} to $G_H[S]$ with $K=\kappa$, $\gamma=\alpha^2/4$, $2\beta$ in place of $\beta$, the sizes $n_j$, the sets $Z\cap S$ for $Z\in\mathcal T_H$, the graph $\Gamma_H$ on $[\kappa]$ with isolated additional colors, and no prohibitions. The conditions on the parameters hold since $s^{-1/10}$ is smaller than every fixed positive power of $\alpha$. The closed neighborhoods in $G_H[S]$ have at most $(1+\beta)\kappa+1\le(1+2\beta)\kappa$ vertices, and the preceding bound gives the other half of~\ref{it:paletdegree}. Each set $Z\cap S$ with $Z\in\mathcal T_H$ has at most $2\kappa$ vertices by~\eqref{eq:sample}. The sizes differ by at most one, so if $N_S>0$ and all positive sizes were two, then all $\kappa$ sizes would be two, contrary to $N_S\ne2\kappa$. Hence~\ref{it:paletsizes} holds. Finally~\ref{it:divided} follows as explained after Lemma~\ref{lem:palettes}.

We take the classes with colors $1,\ldots,m$ as the column classes. Their sizes give~\ref{it:col-size}, and the two bounds in~\eqref{eq:colorbounds} give~\ref{it:col-T} since these classes lie in $S$ and $G_H[S]$ is induced. For~\ref{it:col-deg}, let $Z$ be as there. If $m\le\xi^{30}D$, then $|Z|\le D\le D-m+\xi^{30}D$. Otherwise $\kappa=m$, so every vertex of $S$ receives a color and $X_0$ lies outside $S$. Then~\eqref{eq:sample} yields
\[
           |Z\cap X_0|\le(1-p)D+\beta\kappa
                      \le D-m+\xi^{30}D .
\]
This proves~\ref{it:col-deg}.
\end{proof}

\section{Bijections within the parts}\label{sec:bijections}

We now prove Lemma~\ref{lem:finish}, which extends $\varphi$ to a packing. In each part, we fill the positions of Section~\ref{subsec:criterion} by a uniform random bijection and avoid conflicts by the lopsided local lemma. At a cell $(i,j)$, however, even one vertex of $U_j$ heavy for $P_i$ could rule out all but a small fraction of the choices in $P_i$. We therefore build such restrictions into lists at the affected positions, and the bijections respect these lists.

\begin{proof}[Proof of Lemma~\ref{lem:finish}]

By~\ref{it:heavy} at most one pair occupies each cell, since both vertices of a pair are heavy for their own part and a cell has at most two heavy vertices. We cancel the pairs in omitted cells as in Section~\ref{subsec:criterion}. This preserves~\ref{it:table}, and since the classes $U_j,V_i$ only shrink,~\ref{it:heavy}--\ref{it:fixed} still hold.

Let $P'_i$ and $C'_j$ be the sets of vertices of $P_i$ and $C_j$ outside the remaining pairs. By the calculation in Section~\ref{subsec:criterion}, $P_i$ has $|P'_i|$ positions and $C_j$ has $|C'_j|$, and the bijection in each part maps its positions onto these vertices, its \emph{values}. An open cell without a pair has a row and a column position, an assignment to $y\in V_i$ only a row position, and one of $x\in U_j$ only a column position. Every part has at least $(1-3\eps^{60})B$ values by~\eqref{eq:partconditions}, where $B=D$ for rows and $B=A$ for columns. By~\ref{it:part-deg} and~\eqref{eq:partconditions}, each value has at most $3\eps B+2\eps^{60}B\le 4\eps B$ neighbors outside the values of its part.

\parhead{Requirements and lists.}
To rule out conflicts with the assignments of the vertices of $U_j$, we require the vertex chosen at a row position in $P_i$ to avoid $N_H(U_j)$ for the following columns $j$.
\begin{itemize}[leftmargin=*]
 \item At a cell position, the column of the cell.
 \item At the position for $y\in V_i$, each $j$ with $d_F(y,C_j)>\eps A$.
\end{itemize}
In both cases the end in $F$ of the assignment has more than $\eps A$ neighbors in $C_j$, where the vertices of $U_j$ go. We make the symmetric requirements in each column. When these requirements hold, conflicts between new assignments are restricted as follows.
\begin{itemize}[leftmargin=*]
 \item Two assignments with positions in the same row conflict only if both come from cells, since $V_i$ is independent and the vertex chosen in $C_j$ for a cell $(i,j)$ avoids $N_F(V_i)$. The same holds in each column.
 \item The assignments of $y\in V_i$ and $x\in U_j$ conflict only if both $d_F(y,C_j)\le\eps A$ and $d_H(x,P_i)\le\eps D$.
\end{itemize}

A requirement in a row rules out at most $\eps^3D$ values, except at a cell $(i,j)$ where $U_j$ contains a vertex heavy for $P_i$. Indeed, the vertices of $U_j$ light for $P_i$ send at most $\eps^3D$ edges to $P_i$ by~\ref{it:neighbors}. At the position for $y\in V_i$, a requirement for column $j$ means $d_F(y,C_j)>\eps A$, so $y$ is heavy for $C_j$ and~\ref{it:heavy} makes every vertex of $U_j$ light for $P_i$.

At each open cell $(i,j)$ without a pair, we mark the row position if $U_j$ contains a vertex heavy for $P_i$, and we give a marked position $p$ the list $L_p=P'_i\setminus N_H(U_j)$. We mark and restrict column positions in the same way. Every other position $p$ has the unrestricted list $L_p$ of all values of its part, and at the unmarked positions we impose the requirements by the local lemma.

Row $i$ has at most $\eps^{45}D$ marked positions. Indeed, a marked position in a cell $(i,j)$ needs a vertex of $U_j$ with more than $\eps^{15}D$ neighbors in $P_i$. This vertex lies outside $P_i$, since a vertex of $P_i$ in $U_j$ would belong to a pair occupying the cell, and different cells need different vertices, as the classes $U_j$ are disjoint. As $e_H(P_i,\overline{P_i})\le\eps^{60}D^2$ by~\eqref{eq:partconditions}, there are at most $\eps^{45}D$ such vertices.

Every list $L_p$ has at least $\eps B/4$ values, in either graph. At a marked row position in cell $(i,j)$, the vertices of $U_j$ heavy for $P_i$ are a single vertex or a chosen pair from another row, by~\ref{it:heavy}. By~\ref{it:part-deg}, a single vertex rules out at most $(1-\eps/3)D$ values, and each vertex of a pair has at most $3\eps D$ neighbors outside its own row, so the pair rules out at most $6\eps D$ values. The light vertices rule out at most $\eps^3 D$ more by~\ref{it:neighbors}.

\needspace{16\baselineskip}
\parhead{Counting with independent choices.}
In each part, we choose a uniform bijection respecting the lists, independently for different parts. To bound the conditional probabilities in Lemma~\ref{lem:lll}, we compare this experiment with the simpler law $\Pr_*$, under which the positions receive independent uniform values from their lists, with repetitions allowed.

We take the following bad events, keeping one copy of identical events.
\begin{enumerate}[label=\upshape(E\arabic*),leftmargin=*]
\item\label{ev:req} For each unmarked position and each value that violates a requirement there, the event that the position receives this value. Even at a cell, this event specifies only this one value.
\item\label{ev:phi} For each assignment that conflicts with $\varphi$, the event specifying the values at its one or two positions. For instance, at a cell it specifies both ends of the edge of $B_\varphi$.
\item\label{ev:two} For two conflicting new assignments, the event specifying the values at all their positions. We omit the conflicts ruled out by the independence of the sets $U_j,V_i$ or by the requirements, which hold at marked positions by the lists and elsewhere if no event in~\ref{ev:req} occurs.
\end{enumerate}
We discard the events inconsistent with the lists or the bijections, and join two events if they share a position or a value. Each event uses at most four positions and four values. By Lemma~\ref{lem:swap}, we may take $p_E=16\Pr_*(E)$ in Lemma~\ref{lem:lll}, since
\[
  \prod_{p}\frac{1}{|L_p|-r-t}\le\prod_{p}\frac{2}{|L_p|}
  \le 16\Pr_*(E),
\]
where the products are over the positions $p$ specified by $E$. Here $r$ counts the restricted positions in the part of $p$ and $t$ the earlier assignments of $E$ there, so $r+t\le\eps^{45}B+4\le |L_p|/2$.

The sum at a position is the sum of $\Pr_*(E)$ over the events $E$ that specify the value at this position, and the sum at a value is the sum over the events that use this value at any position. By Lemma~\ref{lem:lll} it suffices to show that all these sums are $O(\sqrt\eps)$. Indeed, each event specifies the value at some position, so $p_E$ is at most $16$ times the sum there, and every neighbor of $E$ shares one of the at most eight positions and values of $E$, so $\sum_{E'\sim E}p_{E'}$ is at most $8\cdot16$ times the largest of these sums. Except for the bounds involving $\varphi$, we check only the sums in rows, as the argument for columns is symmetric. The following table lists the bounds at the positions and values in rows.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Events & Sum at a position & Sum at a value\\
\midrule
\ref{ev:req} Requirements at unmarked positions & $O(\eps^2)$ & $O(\eps)$\\
\ref{ev:phi} Conflicts with $\varphi$ & $O(\sqrt\eps)$ & $O(\sqrt\eps)$\\
\ref{ev:two} Two row positions & $O(\eps^{57})$ & $O(\eps^{58}+\eps T)$\\
\ref{ev:two} A row position and some $x\in U_\ell$ & $O(\eps)$ & $O(\eps)$\\
\bottomrule
\end{tabular}
\end{center}

\parhead{\ref{ev:req} Requirements at unmarked positions.}
Consider an unmarked position in $P_i$. At a cell it has one requirement, and at the position for $y\in V_i$ at most $\eps^{-1}$, since $y$ has at most $A$ neighbors in all columns together. Since the position is unmarked, each requirement is violated by at most $\eps^3D$ values. As the list is unrestricted, the sum at the position is $O(\eps^2)$.

Now fix a value $v\in P'_i$. It violates the requirement for a column $j$ only if it has a neighbor in $U_j$, and $v$ has at most $4\eps D$ neighbors in the sets $U_j$. The requirement for a column $j$ applies at no more than three positions of the row, namely at the cell in column $j$ and at the positions of the at most two vertices of $V_i$ heavy for $C_j$. Each event specifying $v$ at an unmarked position has probability $O(1/D)$, so the sum at $v$ is $O(\eps)$.

\parhead{\ref{ev:phi} Conflicts with $\varphi$.}
Suppose that $X_0\ne\varnothing$. The lists at the positions for $y\in V_i$ are unrestricted, so the bound on $\Delta(B_\varphi[P_i,V_i])$ in~\ref{it:fixed}, applied on both sides, gives $O(\sqrt\eps)$ both at such a position and at a value. The same holds at the positions for $x\in U_j$. At a cell position of $(i,j)$, the events correspond to the at most $\eps^{10}DA$ edges of $B_\varphi$ between $P_i$ and $C_j$, each of probability at most $16/(\eps^2DA)$, so the sum at the position is $O(\eps^8)$.

At a fixed value, it remains to sum over the cell positions of its part, and the value at the other end of the edge of $B_\varphi$ determines the cell.
\begin{itemize}[leftmargin=*]
 \item A value $v\in P'_i$ has at most $D$ neighbors in $X_0$, and by~\ref{it:fixed} the image of each of them has at most $\eps^{10}A$ neighbors in all columns together. Thus at most $\eps^{10}DA$ events specify $v$, and the sum at $v$ is again $O(\eps^8)$.
 \item A value $u\in C'_j$ has at most $3\eps A$ neighbors in $W$ by~\ref{it:part-deg}, and their preimages have at most $D$ neighbors each. This gives $O(\eps)$ on the cells where both lists are unrestricted.

 The cells with a marked position contribute only $O(\eps^{14})$. Indeed, in $C_j$ at most $\eps^{45}A$ column positions are marked. A marked row position in a cell $(i,j)$ needs a vertex of $U_j$ heavy for $P_i$, and the number of parts for which a vertex is heavy is less than $\eps^{-15}$, so by~\ref{it:fixed} at most $\eps^{-15}|U_j|\le\eps^{15}A$ cells of column $j$ have a marked row position. At a cell marked at either end, the events counted at $u$ specify distinct values at the opposite position. They are disjoint and imply that $u$ is chosen at this cell, so their probabilities sum to at most $4/(\eps A)$. Hence the cell positions contribute $O(\eps)$ at $u$.
\end{itemize}

\parhead{\ref{ev:two} Conflicts between two new assignments.}
Under $\Pr_*$, the adjacency of the two ends in $H$ is independent of that of the two ends in $F$, since all random choices in $H$ are made at row positions and all those in $F$ at column positions. We start with three bounds for the edge of $F$. Here $Z_j$ denotes a uniform choice from a list in $C'_j$ of at least $\eps A/4$ values. The bounds hold for any lists of this size or larger and independent choices.
\begin{enumerate}[label=\upshape(\alph*),leftmargin=*]
\item\label{it:acrosscells} For a choice in $C_j$ and one choice in each other column,
\[
 \sum_{\ell\ne j}\Pr_*(Z_j Z_\ell\in E(F))
       \le\frac{16}{\eps^2 A^2}\sum_{\ell\ne j} e_F(C_j,C_\ell)
       =O(\eps^{58}),
\]
since the boundary of $C_j$ has at most $\eps^{60}A^2$ edges.
\item\label{it:fromcell} For each class $V_{i'}$,
\[
 \sum_{y\in V_{i'}}\Pr_*(yZ_j\in E(F))
                  \le 2+\frac{\eps^3 A}{\eps A/4}\le3 ,
\]
since at most two vertices of $V_{i'}$ are heavy for $C_j$ by~\ref{it:heavy}, and the light ones send at most $\eps^3A$ edges to $C_j$ by~\ref{it:neighbors}.
\item\label{it:fromgiven} For a fixed vertex $y$ and one choice in each column,
\[
 \sum_\ell\Pr_*(yZ_\ell\in E(F))\le\sum_\ell\frac{4d_F(y,C_\ell)}{\eps A}\le4/\eps .
\]
With unrestricted lists the same sum is at most two.
\end{enumerate}
The same three bounds hold in $H$. In an event in~\ref{ev:two} counted at a row position or at a value in a row, one assignment has a row position, and the other either also has one or is the assignment of some $x\in U_\ell$, whose end in $H$ is fixed.

\par\smallskip\noindent\emph{Both assignments have row positions.}\enspace
For two row positions $p,p'$ in different rows, let $b(p,p')$ be the probability under $\Pr_*$ that the ends in $F$ of their assignments are adjacent. For instance, if $p$ is in a cell in column $j$ and $p'$ is the position for $y\in V_{i'}$, then $b(p,p')=\Pr_*(yZ_j\in E(F))$ for the list at the column position of that cell. Within one row, we use the same definition for two distinct cell positions, and we set $b(p,p')=0$ in all other cases, since there are no events to count there.

For values $v,v'$ in the lists at $p,p'$ that are adjacent in $H$, the events in~\ref{ev:two} specifying $v$ at $p$ and $v'$ at $p'$ have total probability at most
\begin{equation}\label{eq:twocost}
                       \frac{b(p,p')}{|L_p|\,|L_{p'}|}
\end{equation}
under $\Pr_*$, since these events are disjoint and each implies that the ends in $F$ are adjacent.

First fix $p$ in row $i$. We sum $b(p,p')$ over positions $p'$ in a single row $i'$.
\begin{itemize}[leftmargin=*]
 \item If $i'=i$, then $b(p,p')>0$ only if $p$ and $p'$ are cell positions in different columns, so the sum of $b(p,p')$ is $O(\eps^{58})$ by~\ref{it:acrosscells}. Bounding the probability of the edge of $H$ by one, we obtain $O(\eps^{58})$ at $p$ from row $i$.
 \item Let $i'\ne i$. We need to consider only the case $e_H(P_i,P_{i'})>0$. If $p$ is a cell position in column $j$, the sum of $b(p,p')$ is $O(1)$. Indeed, the cell of row $i'$ in column $j$ contributes at most one, the cells in other columns satisfy~\ref{it:acrosscells}, and the positions for $V_{i'}$ satisfy~\ref{it:fromcell}.
 \item If $p$ is the position for $y\in V_i$, the cells of such a row $i'$ contribute at most $4/\eps$ by~\ref{it:fromgiven}, and its other positions at most $2T$ by~\ref{it:neighbors}.
\end{itemize}
For each row $i'\ne i$ with $e_H(P_i,P_{i'})>0$, the sum of $b(p,p')$ over row $i'$ is therefore $O(1/\eps)$, since $T\le1/\eps$ by~\eqref{eq:parameters}. We now sum~\eqref{eq:twocost} over the edges of $H$ between rows. Every list has at least $\eps D/4$ values and $\sum_{i'\ne i}e_H(P_i,P_{i'})\le\eps^{60}D^2$ by~\eqref{eq:partconditions}, so the total contribution at $p$ from other rows is at most
\[
       O(1/\eps)\sum_{i'\ne i}\frac{16 e_H(P_i,P_{i'})}{\eps^2D^2}
                   =O(\eps^{57}).
\]

Next fix $v\in P'_i$ and a neighbor $v'\in P'_{i'}$ of $v$. Now both positions vary. Suppose first that at least one of the two positions is a cell position. We call it $p$, taking the one with the shorter list if both are cell positions, and we call the other $p'$. Then
\[
         \frac1{|L_p|\,|L_{p'}|}\le\frac{4}{|L_p|^2},
\]
since $|L_p|\le|L_{p'}|$ if both are cell positions, and otherwise the list at $p'$ is unrestricted. Restricted lists may be short, but at most $\eps^{45}D$ lists in a row are restricted, so
\[
  \sum_{p\text{ in one row}}\frac1{|L_p|^2}
       =O\left(\frac{D}{D^2}+\frac{\eps^{45}D}{(\eps D)^2}\right)
       =O(1/D).
\]
As $p$ is a cell position, the sum of $b(p,p')$ over $p'$ is $O(\eps^{58})$ in the same row and $O(1)$ in another row, by the first two cases above. Allowing either endpoint of $vv'$ to be the value at $p$, we obtain $O(\eps^{58}/D)$ from~\eqref{eq:twocost} if $i=i'$ and $O(1/D)$ otherwise.

If neither position is a cell position, both ends in $F$ are fixed vertices, so the rows are different. Since $vv'$ joins the rows,~\ref{it:neighbors} gives at most $2T|V_i|$ edges between $V_i$ and $V_{i'}$, and $|V_i|\le 2v_i\le2|P_i|\le3D$ by~\ref{it:table} and~\eqref{eq:partconditions}. As both lists are unrestricted, the contribution of $v'$ is $O(T/D)$.

Summing over the at most $D$ neighbors of $v$ in its own row and the at most $4\eps D$ in other rows, we obtain $O(\eps^{58}+\eps T)=O(\sqrt\eps)$, as $T\le\eps^{-1/2}$ by~\eqref{eq:parameters}.

\par\smallskip\noindent\emph{One row position and a vertex $x\in U_\ell$.}\enspace
The assignment of $x$ has only a column position, and under $\Pr_*$ its image is uniform on $C'_\ell$.

First let $p$ be a cell position in column $j$. For $x\in U_j$ the requirements rule out a conflict. For each $\ell\ne j$, the probabilities of the edges of $H$ between the value at $p$ and the vertices $x\in U_\ell$ sum to at most three by~\ref{it:fromcell} in $H$, and the probability of the edge of $F$ is the same for all $x\in U_\ell$. Summing over $\ell\ne j$, we obtain $O(\eps^{58})$ by~\ref{it:acrosscells}.

Now let $p$ be the position for $y\in V_i$. The requirements rule out a conflict with the assignment of $x\in U_\ell$ unless $d_H(x,P_i)\le\eps D$. At most two vertices of $U_\ell$ are heavy for $P_i$, and the light ones send at most $\eps^3D$ edges to $P_i$, by~\ref{it:heavy} and~\ref{it:neighbors}. Thus for each $\ell$ the probabilities of the edges of $H$ sum to at most
\[
                    \frac{2\eps D+\eps^3D}{|P'_i|}=O(\eps).
\]
By~\ref{it:fromgiven} for unrestricted lists, the probabilities of the edges of $F$ sum to at most two over $\ell$, so the sum at $p$ is $O(\eps)$.

Finally fix $v\in P'_i$ and a neighbor $x\in U_\ell$ of $v$. Over the cells of row $i$, the probabilities of the edges of $F$ sum to $O(\eps^{58})$ by~\ref{it:acrosscells}, since the requirements rule out the cell in column $\ell$, and at each cell the probability that $v$ is chosen is at most $4/(\eps D)$. Over the positions for $V_i$ the probabilities of the edges of $F$ sum to at most three by~\ref{it:fromcell}, and $v$ is chosen there with probability $1/|P'_i|$. This gives $O(1/D)$ for each $x$. As $v$ has at most $4\eps D$ such neighbors, the sum at $v$ is $O(\eps)$.

Thus every sum at a position or a value is $O(\sqrt\eps)$, and Lemma~\ref{lem:lll} yields bijections that avoid all conflicts. Together with $\varphi$ they form a packing of $H$ and $F$.
\end{proof}

\section{Coloring with prescribed class sizes}\label{sec:color}

We now prove Lemma~\ref{lem:palettes}. We must partition the $U$ vertices of $G$ into independent sets of the prescribed sizes $n_i$ that respect the prohibitions and intersect every $Z\in\mathcal T$ in at most $T=(\log s)^2$ vertices. In this section, we call two classes \emph{incompatible} if a vertex of either has more than $T$ neighbors in the other, and \emph{compatible} otherwise. By the second bound in~\eqref{eq:colorbounds}, adjacent colors of $\Gamma$ must receive compatible classes.

The notation for sizes and parameters below is local to this section. With $\bar n=U/K$ the average class size, we set
\[
          q=(\gamma/8)^5,\qquad L=q^{-1000}.
\]
By the hypotheses of Lemma~\ref{lem:palettes}, $L\to\infty$, $L=s^{o(1)}$ and $\beta=o(L^{-c})$ for every fixed $c>0$. By~\ref{it:paletsizes},
\[
                       (1-\beta)(n_*-1)\le\bar n\le n_* .
\]
For $\bar n>L$, we pack $G$ with a union of cliques, one for each color of positive size. For $\bar n\le L$, the degree bound for the cliques must be at least $q^{-1000}=L$ by~\ref{it:graphs-deg}, which may exceed their sizes, and then the product of the two degree bounds can exceed $(1+q/4)U$. Instead we use that almost all sizes lie in $\{n_*-1,n_*\}$. We first choose the classes of the colors whose sizes are exceptional or occur too rarely to allow much choice. For the other colors, we find the classes before deciding which color each receives, and a single auxiliary clique lets us seek independent sets of \emph{equal} size.

\subsection{Large classes}\label{subsec:largeclasses}
Suppose $\bar n>L$. Let $J$ be the disjoint union of cliques $Q_i$ of orders $n_i$ for $i$ with $n_i>0$. The vertices matched with $Q_i$ in a packing form an independent set in $G$ of the right size for color $i$. If color $i$ is forbidden at a vertex, we forbid every assignment between that vertex and $Q_i$. Colors with $n_i=0$ receive empty classes throughout.

We apply Lemma~\ref{lem:graphs} with all $E_x=\varnothing$ and $\zeta=\zeta'=\gamma/8$, and with the degree bounds
\[
                  (1+q/20)K\quad\text{for }G,\qquad (1+q/20)\bar n\quad\text{for }J.
\]
The first exceeds $\Delta(G)$ by~\ref{it:paletdegree}, as $\beta=o(q)$. The second exceeds $\Delta(J)$, as $n_*\le1+\bar n/(1-\beta)\le(1+q/20)\bar n$ by $\bar n>L$ and $L^{-1}=o(q)$. Both bounds are at least $q^{-1000}=L$, as $K\ge\sqrt s>L$ and $\bar n>L$, and their product is at most $(1+q/4)U$. Moreover, every $v\in V(G)$ and $x\in V(J)$ satisfy
\[
            t_G(v)t_J(x)\le(1-\gamma)K^2(1+q/20)^2\bar n^2
                         \le(1-\gamma/8)U^2,
\]
which implies~\ref{it:graphs-tri}. By~\ref{it:paletforbid}, at most $\beta Kn_*$ assignments are forbidden at a vertex of $G$ and at most $\beta U$ at a vertex of $J$, both at most $qU/4$.

It remains to choose the family $\mathcal Z$ of pairs in Lemma~\ref{lem:graphs}. In that lemma the first graph needs a degree bound $s^{O(1)}$, and each of its vertices may occur in only $s^{O(1)}$ pairs of $\mathcal Z$. The alternatives in~\ref{it:divided} tell us which graph to put first.
\begin{itemize}[leftmargin=*]
\item Under the first alternative, we put $G$ first. For every clique $Q_i$, the family $\mathcal Z$ contains the pairs $(Z,Q_i)$ with $Z\in\mathcal T$ and $(N_G(v),Q_i)$ with $v\in V(G)$. The latter bound the neighbors of each vertex in each class, whatever its color. Each vertex of $G$ occurs in at most $K(4s+\Delta(G))=O(s^2)$ of these pairs.
\item Under the second alternative, we put $J$ first, so that the packing $\pi$ maps $V(J)$ to $V(G)$. The family $\mathcal Z$ contains the pairs $(Q_i,Z)$ with $n_i>0$ and $Z\in\mathcal T$. For each ordered pair $i,i'$ of adjacent colors with positive sizes and each $z\in Q_{i'}$, it also contains the pair $(Q_i,z)$, with the vertex $z$ as second coordinate in~\ref{it:graphs-tests}. For this pair, conclusion~(iii) of Lemma~\ref{lem:graphs} bounds $|\pi(Q_i)\cap N_G(\pi(z))|$. Each vertex of $J$ lies in the first coordinate or is the specified vertex of at most $s^3+2n_*\Delta(\Gamma)=O(s^3)$ of these pairs.
\end{itemize}
In both cases the degree bound of the first graph is at most $3s$, and the size conditions of~\ref{it:graphs-tests} hold as $|Z|\le2K$ and $|Q_i|\le n_*$. Finally, $q\ge s^{-1/1000}$ and $\gamma/8\le(\log s)^{-2}$ by the hypotheses on $\gamma$. Hence Lemma~\ref{lem:graphs} yields a coloring with both bounds in~\eqref{eq:colorbounds}.

\subsection{Small classes and their colors}\label{subsec:palettes}

Suppose $\bar n\le L$. We may assume that $\varnothing\notin\mathcal T$. Then
\[
                n_*\le 2L+1,\qquad |\mathcal T|\le s^3,\qquad
                \Delta(\Gamma)\le2s^2 .
\]
Indeed, the first bound follows from $(1-\beta)(n_*-1)\le\bar n$. The other two are assumed in the second alternative of~\ref{it:divided}. In the first, $K\le2s$ gives $U\le2sL$ and $\Delta(\Gamma)<K$, and $|\mathcal T|\le4sU\le8s^2L$ as each vertex lies in at most $4s$ members of $\mathcal T$.

If $U=0$ there is nothing to prove. If $n_*=1$, we match the $U$ vertices with the $U$ colors of size one. By~\ref{it:paletforbid}, the number of colors forbidden at a vertex and the number of vertices at which a color is forbidden are both less than $U/2$, so Hall's theorem applies. From now on let $n_*\ge2$.

\parhead{Frequent sizes.}
We call a size in $\{n_*-1,n_*\}$ \emph{frequent} if at least $L^{-7}K$ colors have it, and we call a color \emph{frequent} if its size is frequent and \emph{rare} otherwise. At least one size is frequent, since at least $(1-\beta)K$ colors have size $n_*-1$ or $n_*$. Let $k$ be the number of frequent colors, $\ell$ the largest frequent size and $k_\ell$ the number of colors of size $\ell$. As at most $\beta K+L^{-7}K$ colors are rare,
\[
                   k\ge(1-2L^{-7})K .
\]
We choose the classes of the rare colors first and assign the frequent colors last. We need a partition of $V(G)$ into independent sets of the prescribed sizes in which the classes of the rare colors respect their prohibitions and adjacent rare colors receive compatible classes. In addition, every class, including those whose colors are assigned later, must satisfy the following.
\begin{enumerate}[label=\upshape(\roman*),leftmargin=*]
\item Each class intersects each member of $\mathcal T$ in at most $T$ vertices.
\item Each class is incompatible with at most $s^{-7}K$ other classes.
\end{enumerate}

\parhead{Assigning the frequent colors.}
Suppose we have such a partition. We keep the colors of the rare classes and, for each frequent size independently, choose a uniform bijection between its unassigned classes and its colors. We apply the lopsided local lemma, Lemma~\ref{lem:lll}, with $p_E=\Pr(E)$, which Lemma~\ref{lem:swap} allows for unrestricted lists, joining two bad events if they share a class or a color. Each bad event specifies one or two assignments $C\mapsto i$ with $|C|=n_i$.
\begin{itemize}[leftmargin=*]
 \item An unassigned class $C$ receives a frequent color $i$ that is forbidden at a vertex of $C$ or adjacent to a rare color whose class is incompatible with $C$. For a given class, at most $n_*\beta K$ such events come from prohibitions by~\ref{it:paletforbid}, and at most $s^{-7}K\Delta(\Gamma)$ from the at most $s^{-7}K$ incompatible classes of rare colors, each color with at most $\Delta(\Gamma)$ neighbors. For a given color, at most $\beta U\le n_*\beta K$ classes contain a vertex at which it is forbidden, and each of its at most $\Delta(\Gamma)$ rare neighbors has a class incompatible with at most $s^{-7}K$ classes.
 \item Two incompatible unassigned classes $C,C'$ receive adjacent frequent colors $i,i'$, respectively. For a given class or color there are at most $s^{-7}K^2\Delta(\Gamma)$ such events. We choose the color of the given class or the class of the given color, then the incompatible class and the adjacent color.
\end{itemize}
For a frequent size with $r\ge K/L^7$ colors, the probability is $1/r\le L^7/K$ for one specified assignment and $1/(r(r-1))\le 2L^{14}/K^2$ for two. Assignments of different sizes are independent. Hence at each class or color the probabilities of the bad events sum to at most
\[
         (n_*\beta K+s^{-7}K\Delta(\Gamma))\frac{L^7}K+
           s^{-7}K^2\Delta(\Gamma)\frac{2L^{14}}{K^2}
         \le L^7n_*\beta+3L^{14}s^{-7}\Delta(\Gamma)=o(1),
\]
since $n_*\le2L+1$, $\Delta(\Gamma)\le2s^2$, $\beta=o(L^{-c})$ for every fixed $c>0$ and $L=s^{o(1)}$. As each event involves at most two classes and two colors, Lemma~\ref{lem:lll} shows that with positive probability no bad event occurs. Thus we can give all frequent classes their colors.

\subsection{Choosing the rare classes and reducing to equal sizes}\label{subsec:rare}

\parhead{A single draw.}
We choose the independent sets one at a time, including those whose colors are assigned later, and call the choice of one set a \emph{draw}. A draw \emph{fails at} $v\in V(G)$ if the set intersects $N_G(v)$ in more than $T/2$ vertices. It \emph{passes} if the following hold.
\begin{itemize}[leftmargin=*]
 \item It intersects each member of $\mathcal T$ in at most $T/2$ vertices and fails at no more than $s^{-8}K$ vertices.
 \item If it is the draw for a rare color $i$, it fails at no vertex that already has a color adjacent to $i$.
\end{itemize}

Conditions (i) and (ii) hold if every draw passes and every vertex has at most $s^{-8}K$ failures over all draws. For (ii), if a class $C$ is incompatible with $C'$, either the draw of $C$ fails at a vertex of $C'$ or the draw of $C'$ fails at a vertex of $C$. Since the classes are disjoint, the first happens for at most $s^{-8}K$ classes $C'$ and the second for at most $n_*s^{-8}K$, so for at most $s^{-7}K$ in all. All this remains true after we add a vertex to each set drawn one vertex short and delete the vertices of the auxiliary clique, as deleting vertices does not increase an intersection, and an intersection of size at most $T/2$ has size at most $T$ after one vertex is added.

\begin{lemma}\label{lem:singledraw}
In the setting of Section~\ref{subsec:palettes}, with draws, failures and passing defined as above, let $\bar n\le L$ and $n_*\ge2$. Consider a draw, conditioned on any history of positive probability before it. This history determines the set of available vertices, the number of places to fill (at most $n_*$) and, for a rare color, the color and the classes already assigned. The draw chooses distinct vertices in order, all from the set available at its start. Suppose that for some $P>0$ the following hold.
\begin{itemize}[leftmargin=*]
\item When the draw starts, each member of $\mathcal T$ and each $N_G(v)$ contains at most $4P$ available vertices.
\item Whenever $j\ge3$ places remain, the conditional probability of choosing any given vertex next is at most $4/(jP)$, for every possible sequence of preceding choices.
\end{itemize}
Then the conditional probability of failure at any fixed $v\in V(G)$ is at most $\exp(-T/4)$, and
\begin{equation}\label{eq:testtail}
        \Pr(\text{the draw does not pass}\mid\text{the past})\le s^{-12}.
\end{equation}
\end{lemma}
\begin{proof}
Fix a member of $\mathcal T$ or a neighborhood $N_G(v)$. While $j\ge3$ places remain, at most $4P$ of its vertices are available, so the next vertex lies in this set with conditional probability at most $16/j$. For each of the last two choices, we use the bound $1$, which allows any law. These bounds sum to $O(1+\log n_*)$. Applying $\E e^Y\le\exp((\mathrm e-1)\E Y)$ for an indicator $Y$ conditionally at each step, we see that the exponential of the number of chosen vertices in the set has expectation at most $\exp(O(1+\log n_*))$. Since $\log n_*=O(\log s)$, Markov's inequality shows that this number exceeds $T/2$ with probability at most $\exp(-T/4)$.

We take a union bound over the at most $s^3$ members of $\mathcal T$ and, for a rare color, the at most $2s^2n_*$ vertices already assigned an adjacent color. The expected number of vertices at which the draw fails is at most $U\exp(-T/4)$. Thus by Markov's inequality the total probability of not passing is at most
\[
                (s^3+2s^2n_*+s^8 U/K)\exp(-T/4)\le s^{-12}.
\]
\end{proof}

\parhead{The classes of the rare colors.}
Colors of size zero receive the empty set. We take the other rare colors $i$ in turn. The candidates for the class of $i$ are the unused vertices at which $i$ is not forbidden, except those at which the draw for an earlier color adjacent to $i$ failed. As we fix passing draws for $\ell\le2$ and stop at a draw that does not pass for $\ell\ge3$ (Section~\ref{subsec:equalclasses}), failures remove at most $2s^2\cdot s^{-8}K$ vertices from the candidates. This rule and the second condition for passing make the classes of adjacent rare colors compatible.

Let $W$ be the set of candidates. As the classes of the $k$ frequent colors, of sizes at least $n_*-1$, remain to be chosen, $i$ is forbidden at no more than $\beta U$ vertices and $n_*\le2L+1$, we have
\[
          |W|\ge (n_*-1)(1-2L^{-7})K-\beta U-2s^{-6}K
                       \ge (n_i-1-L^{-1})K .
\]
If $n_i=1$, we choose any vertex of $W$, which is nonempty by the first bound, as $n_*\ge2$. If $n_i\ge2$, we choose $n_i-2$ vertices one by one, each uniformly among the vertices of $W$ outside the closed neighborhoods of the earlier choices. With $j$ places left there are at least
\[
            |W|-(n_i-j)(1+\beta)K\ge(j-1-2L^{-1})K
\]
such vertices, which is at least $jK/4$ for $j\ge3$. With two places left these vertices do not form a clique, as otherwise the neighborhood of one of them would contain at least $((1-2L^{-1})K-2)^2>(1-\gamma)K^2$ ordered edges, contrary to~\ref{it:paletdegree}. We finish with two nonadjacent vertices among them. The hypotheses of Lemma~\ref{lem:singledraw} hold with $P=K$.

\parhead{Making the remaining sizes equal.}
If $\ell=1$, then $n_*\le2$. We fix passing draws for the rare colors, which is possible by Lemma~\ref{lem:singledraw} at each step. The other classes are singletons, so (i) and (ii) hold trivially and we can assign the frequent colors by Section~\ref{subsec:palettes}.

Now let $\ell\ge2$. Of the remaining $k$ classes, $k_\ell$ have size $\ell$ and $k-k_\ell$ have size $\ell-1$. Let $G'$ be the graph of order $\ell k$ obtained from the subgraph of $G$ induced by the unused vertices by adding a disjoint clique on $k-k_\ell$ new vertices. In a partition of $V(G')$ into independent $\ell$-sets the new vertices lie in distinct sets, so deleting them leaves exactly the required sizes. The new vertices lie in no member of $\mathcal T$ and in no $N_G(v)$.

To give a common bound for the original vertices and those of the new clique, let $R=\max\{4L,K/k_\ell\}$, so that $R\le L^7$ as $k_\ell\ge L^{-7}K$. Then every $v\in V(G')$, new or not, satisfies
\begin{equation}\label{eq:afterclique}
       |N_{G'}[v]|\le(1+R^{-6})k,\qquad
       t_{G'}(v)\le(1-1/R)k^2 .
\end{equation}
Indeed, if only one size is frequent, then $k_\ell=k$, so $R=4L$, and $1-k/K\le2L^{-7}$. If both are, then $1-k/K\le\beta$. In both cases $1-k/K=o(R^{-6})$. For the original vertices,~\ref{it:paletdegree} implies~\eqref{eq:afterclique} as $\beta=o(R^{-6})$ and $1/R=o(\gamma)$. The new vertices form a clique of order $k-k_\ell\le(1-1/R)k$, as $k_\ell\ge K/R$. We will also use $\ell\le n_*\le2L+1<R=s^{o(1)}$ and $k\ge\sqrt s/2$.

\subsection{The case of pairs}\label{subsec:paircase}
Suppose $\ell=2$. Since $n_*\le3\le T/2$, conditions (i) and (ii) hold for every partition with these sizes, and any two classes are compatible. We fix passing draws for the rare colors and seek a perfect matching of $\overline{G'}$. If it exists, we delete the new vertices and assign the frequent colors by Section~\ref{subsec:palettes}. Suppose henceforth that no such matching exists. We claim that $\overline{G'}$ has exactly two components, both of odd order. This is the matching obstruction in Kim and Liu~\cite[Lemma~7.7]{KL}.

Write $d_{\min}$ for the minimum degree of $\overline{G'}$ and $\omega(G')$ for the clique number of $G'$. By~\eqref{eq:afterclique},
\[
                  d_{\min}\ge(1-R^{-6})k,\qquad \omega(G')<(1-1/(4R))k<d_{\min} .
\]
Indeed, a clique in $G'$ of order $z\ge(1-1/(4R))k$ would give $(z-1)(z-2)>(1-1/R)k^2$ ordered edges in the neighborhood of each of its vertices, as $k/R\to\infty$.

By Tutte's theorem and the even order of $\overline{G'}$, there is a set of $t$ vertices whose deletion leaves at least $t+2$ odd components. One vertex from each of them gives a clique in $G'$, so $t+2\le\omega(G')<d_{\min}$. Every component left has order at least $d_{\min}+1-t$. If $t\ge1$, we obtain
\[
    2k\ge t+(t+2)(d_{\min}+1-t)=2d_{\min}+2+t(d_{\min}-t)\ge3d_{\min}+1,
\]
since $t(d_{\min}-t)\ge d_{\min}-1$ for $1\le t\le d_{\min}-1$. This contradicts the lower bound on $d_{\min}$. Hence $t=0$, and as each component has order at least $d_{\min}+1>2k/3$, there are at most two components. This proves the claim.

There is no new vertex, since in $\overline{G'}$ it would be adjacent to all original vertices, making $\overline{G'}$ connected. Hence every frequent size is two. If all rare colors have empty classes, then $\overline{G'}=\overline G$, and~\ref{it:paletsizes} rules out odd components.

Otherwise we take a rare color whose class $C$ is nonempty and return the vertices of $C$ to the unused vertices. As all colors of size two are frequent, $|C|$ is one or three. By~\ref{it:paletdegree}, each vertex of $C$ is nonadjacent to at least $(1-o(1))k$ vertices of the two components together, and we assign it to a component that contains at least $k/3$ of them.

As $|C|$ is odd, one component is assigned an even number of vertices of $C$ and the other an odd number. In the component assigned an even number, we choose greedily an independent replacement class of size $|C|$ for the color of $C$. This is possible since the color is forbidden at only $\beta U=o(k)$ vertices, and each vertex of the component is adjacent in $G'$ to only $o(k)$ others there. Indeed, it is adjacent in $G'$ to all vertices of the other component, which has order at least $d_{\min}+1$, so this follows from~\eqref{eq:afterclique}.

Next we match each vertex of $C$ with a distinct nonneighbor among the remaining vertices of its component. Each has at least $k/3$ nonneighbors there before the replacement class is removed, and loses at most $|C|\le3$ to that removal and $|C|-1$ to earlier partner choices. Then what remains of each component has even order, since we removed an even number of partners and the new class of odd size from one component, and an odd number of partners from the other. In $\overline{G'}$ each remainder has order $(1+o(1))k$ and still has minimum degree greater than half its order, and so a Hamilton cycle by Dirac's theorem. As the orders are even, alternate edges of these cycles form perfect matchings of both remainders. The resulting pairs are the classes of the frequent colors, and we give them their colors as in Section~\ref{subsec:palettes}.

\subsection{A random independent set with equal inclusion probabilities}\label{subsec:probability}
Suppose $\ell Q$ vertices remain and we choose one independent $\ell$-set. If each vertex is chosen with probability $1/Q$, each edge survives with probability $1-2/Q$, since an independent set contains at most one end of each edge. This gives the precise expectations we will need for the degree and neighborhood estimates. We also need the bound on the next choice in Lemma~\ref{lem:singledraw}.

\begin{lemma}\label{lem:draw}
Let $0<1/R\ll1$, let $\ell$ and $Q$ be integers with $3\le \ell\le R$ and $Q\ge R^{10}$, and let $G$ be a graph on $\ell Q$ vertices with
\[
     |N_G[v]|\le (1+2R^{-6})Q\quad(v\in V(G)),\qquad
     \omega(G)\le(1-1/(8R))Q ,
\]
where $\omega(G)$ is the clique number of $G$. Then there is a random ordered independent $\ell$-set $I$ with
\[
                \Pr(v\in I)=1/Q\qquad (v\in V(G))
\]
such that, with $j\ge3$ places still to fill and given the vertices already drawn, each vertex is drawn next with probability at most $2/(jQ)$.
\end{lemma}

We prove Lemma~\ref{lem:draw} in Section~\ref{subsec:drawproof}.

\subsection{Completing the partition for \texorpdfstring{$\ell\ge3$}{sets of size at least three}}\label{subsec:equalclasses}
Let $\ell\ge3$. If we drew whole classes until the end, a single edge among the last $\ell$ vertices could prevent us from finishing. We therefore begin with some classes of size $\ell-1$, and from the unused vertices we choose a reserve that can fill their open places together with \emph{any} set of the prescribed size among the other unused vertices. The following form of Hall's theorem says what we need, where $C_i$ is the set of candidates for the last place in class $i$.

\begin{lemma}\label{lem:reserve}
Let $0<t<p$ be integers and let $C_1,\ldots,C_p$ be subsets of a finite set $V$, each of size at least $p$. Suppose that any two elements $x,y\in V$, not necessarily distinct, lie together in more than $t$ of the sets. Then there is a set $X\subseteq V$ of size $p-t$ such that for every $t$-set $Y\subseteq V\setminus X$ there is a bijection from $X\cup Y$ to $[p]$ that maps each element $x$ to an index $i$ with $x\in C_i$.
\end{lemma}
\begin{proof}
For $A\subseteq V$ let $I(A)=\{i:C_i\cap A\ne\varnothing\}$. We start with $X=\varnothing$ and add one element at a time, keeping
\[
                 |I(A)|\ge |A|+t \qquad(\varnothing\ne A\subseteq X).
\]
We call a nonempty $A\subseteq X$ \emph{tight} if equality holds. The union of two tight sets $A$ and $B$ is tight. Indeed,
\[
                  |I(A)\cap I(B)|\ge |A\cap B|+t ,
\]
by the bound for $A\cap B$ if $A\cap B\ne\varnothing$, and otherwise by the hypothesis on one element of $A$ and one of $B$. Subtracting this from $|I(A)|+|I(B)|$ gives $|I(A\cup B)|\le|A\cup B|+t$, so $A\cup B$ is tight.

While $|X|<p-t$, the union $A_0$ of all tight sets is empty or tight, so $|I(A_0)|<p$ and some index $i$ lies outside $I(A_0)$. We add to $X$ any $x\in C_i\setminus X$, which exists since $|C_i|\ge p$. The singleton $\{x\}$ has more than $t$ indices by the hypothesis with $x=y$. A set $A$ that was tight before the addition lies in $A_0$, so $A\cup\{x\}$ gains the index $i$. Every other nonempty subset of $X$ already had at least one more index than required.

When $|X|=p-t$, let $Y\subseteq V\setminus X$ be any $t$-set. Each subset $A$ of $X\cup Y$ that intersects $X$ has at least $|A\cap X|+t\ge|A|$ indices, and each other nonempty subset has at most $t$ elements and more than $t$ indices. Hence Hall's theorem gives the bijection.
\end{proof}

\parhead{The construction.}
After choosing the rare classes, we have the graph $G'$ on $\ell k$ vertices of Section~\ref{subsec:rare}. Let
\[
        p=\lfloor R^{-10}k\rfloor,\qquad
         r=\lfloor R^{-10}p\rfloor,\qquad t=\ell r .
\]
Then $0<t\le R^{-9}p$ and $r\ge k/(4R^{20})\ge R^{10}$, since $R=s^{o(1)}$ and $k\ge\sqrt s/2$.
\begin{enumerate}[label=\upshape\arabic*.,ref=\arabic*]
\item\label{it:equal-reserve} We choose $p$ disjoint independent $(\ell-1)$-sets $S_1,\ldots,S_p$. Let $C_i$ be the set of vertices outside $S_1\cup\cdots\cup S_p$ with no neighbor in $S_i$. We choose a set $X$ of $p-t$ vertices by Lemma~\ref{lem:reserve}, without assigning them yet.
\item\label{it:equal-draw} We choose $k-p$ disjoint independent $\ell$-sets from the vertices outside $S_1\cup\cdots\cup S_p$ and $X$ by Lemma~\ref{lem:draw}. As $\ell k-(\ell-1)p-(p-t)-\ell(k-p)=t$, exactly $t$ vertices remain.
\item\label{it:equal-finish} By Lemma~\ref{lem:reserve}, we add the vertices of $X$ and the $t$ remaining vertices to the sets $S_i$, one to each.
\end{enumerate}

\parhead{Stopping.}
We show that with positive probability every draw passes, no vertex has more than $s^{-8}K$ failures and we do not stop. There are $K$ draws, $K-k$ for the rare colors, $p$ in step~\ref{it:equal-reserve} and $k-p$ in step~\ref{it:equal-draw}. The draw for an empty class is trivial. Repeating a draw until it passes could spoil the exact probabilities in Lemma~\ref{lem:draw}, so we keep the original distribution of every draw and instead stop in each of the following cases.
\begin{itemize}[leftmargin=*]
\item A draw for a rare color does not pass.
\item The sets $C_i$ fail the hypothesis on pairs in Lemma~\ref{lem:reserve}.
\item In step~\ref{it:equal-draw}, a ratio that we track there exceeds its initial value by more than $R^{-10}$.
\end{itemize}
After a stop, we count all later draws as passing with no failures. Thus the event that all draws pass excludes a stop of the first kind but not of the other two, and it suffices to show the following bounds, where the first can be very small since $K$ is unbounded in terms of $s$.
\begin{equation}\label{eq:norejection}
\begin{gathered}
  \Pr(\text{all draws pass})\ge\exp(-2K/s^{12}),\\
  \Pr(\text{some vertex has more than $s^{-8}K$ failures})=o(\exp(-2K/s^{12})),\\
  \Pr(\text{we stop in step~\ref{it:equal-reserve}})+\Pr(\text{we stop in step~\ref{it:equal-draw}})=o(\exp(-2K/s^{12})).
\end{gathered}
\end{equation}

We will check the hypotheses of Lemma~\ref{lem:singledraw} at every draw up to and including any draw that causes a stop. Thus, given any history, each draw passes with probability at least $1-s^{-12}$, and the first bound follows from $(1-s^{-12})^K\ge\exp(-2K/s^{12})$.

For the second bound, let $a=\lceil s^{-8}K\rceil$. By successive conditioning, for any $a$ specified draws the probability that all fail at a fixed vertex is at most $\exp(-aT/4)$. Hence, as $U\le n_*s^8a$, the probability that some vertex has more than $s^{-8}K$ failures is at most
\[
       U\binom Ka \exp(-aT/4)\le n_* s^8 a\,(\mathrm e s^8\exp(-T/4))^a
                         =o(\exp(-2K/s^{12})).
\]
This holds uniformly in $K$. Indeed, as $n_*=s^{o(1)}$, $T=(\log s)^2$ and $\log a\le a$, the middle expression is at most $\exp(-aT/8)$ for large $s$, while $K/s^{12}\le a/s^4$.

For the third bound, we will bound the probability of stopping in step~\ref{it:equal-reserve} and in step~\ref{it:equal-draw} by
\[
              k^{O(1)}\exp(-\Omega(k/R^c))=o(\exp(-2K/s^{12}))
\]
with a fixed $c>0$, given any earlier outcome after which we reach the respective step, and hence also unconditionally. Indeed, $k=(1+o(1))K$ and $R^c=s^{o(1)}$, and since $(\log k)/k$ decreases for $k\ge\sqrt s/2$, we have $R^c\log k=o(k)$ uniformly.

\parhead{The sets $S_i$.}
We choose $S_1,\ldots,S_p$ in turn. Each vertex of $S_i$ is drawn uniformly from the unused vertices outside the closed neighborhoods of those already in $S_i$. With $j$ places of $S_i$ left, at least
\[
       \ell k-\ell p-(\ell-1-j)(1+R^{-6})k\ge (j+1-1/(10R))k
\]
vertices are available. As each member of $\mathcal T$ and each $N_G(v)$ has at most $2K\le3k$ vertices, Lemma~\ref{lem:singledraw} applies with $P=k$.

We fix any outcome for the rare colors after which we continue to step~\ref{it:equal-reserve}. For the hypothesis on pairs in Lemma~\ref{lem:reserve}, it suffices that for all $x,y\in V(G')$ more than $t$ sets $S_i$ avoid $N_{G'}[x]\cup N_{G'}[y]$. We show that, given the earlier sets, each $S_i$ does so with probability at least $2R^{-7}$, and then apply Azuma's inequality. Consider such $x$ and $y$, not necessarily distinct, possibly new or in earlier sets $S_{i'}$. Given the earlier sets, $S_i$ avoids $N_{G'}[x]\cup N_{G'}[y]$ during the steps with $j\ge3$ with probability at least
\[
             \prod_{j=3}^{\ell-1}\frac{j-2}{j+1}
                =\frac{6}{\ell(\ell-1)(\ell-2)}\ge \ell^{-3},
\]
since at most $2(1+R^{-6})k$ available vertices lie in this union. For $\ell=3$ the product is empty.

With two places left, the available vertices outside $N_{G'}[x]\cup N_{G'}[y]$ form a set $Z$ of size at least
\[
                  \ell k-\ell p-(\ell-1)(1+R^{-6})k
                         \ge(1-1/(10R))k .
\]
Let $z=|Z|$ and let $f$ be the number of ordered pairs of distinct nonadjacent vertices of $Z$. Some $v\in Z$ is nonadjacent to at most $f/z$ other vertices of $Z$. An ordered pair of distinct vertices of $Z$ is an ordered edge in $N_{G'}(v)$ unless it is one of these $f$ pairs or has an endpoint equal or nonadjacent to $v$. Hence
\[
      (1-1/R)k^2\ge t_{G'}(v)\ge z(z-1)-f-2z(1+f/z)
                                   =z^2-3z-3f .
\]
Since $z\ge(1-1/(10R))k$ and $k/R\to\infty$, this implies $f\ge k^2/(5R)$. Each of these $f$ pairs is drawn as the last two vertices of $S_i$ with probability at least $(\ell k)^{-2}$.

Combining the two estimates, $S_i$ avoids $N_{G'}[x]\cup N_{G'}[y]$ with probability at least
\[
                            1/(5R\ell^5)\ge2R^{-7},
\]
given any earlier outcome for which we reach this step. Azuma's inequality, applied to the indicators of these events minus their conditional expectations, shows that the number of sets $S_i$ avoiding $N_{G'}[x]\cup N_{G'}[y]$ is less than $R^{-7}p$ with probability at most $\exp(-\Omega(p/R^{14}))$, and $R^{-7}p>t$. Summing over the at most $(\ell k)^2$ choices of $x$ and $y$ and using $p\ge k/(2R^{10})$, we find that the hypothesis on pairs fails with probability $o(\exp(-2K/s^{12}))$. In this case, we stop.

Let $V$ be the set of vertices of $G'$ outside $S_1\cup\cdots\cup S_p$. Then
\[
         |C_i|\ge \ell k-\ell p-(\ell-1)(1+R^{-6})k\ge k/2>p .
\]
For $x,y\in V$ each $S_i$ avoiding $N_{G'}[x]\cup N_{G'}[y]$ gives $x,y\in C_i$. Unless we stop, Lemma~\ref{lem:reserve} applies on $V$. We fix its set $X$ as a function of $S_1,\ldots,S_p$.

\parhead{The classes of size $\ell$.}
Outside $S_1,\ldots,S_p$ and $X$ there are $\ell Q_0$ vertices, where $Q_0=k-p+r$. While $\ell Q$ vertices remain, we draw an $\ell$-set by Lemma~\ref{lem:draw} and decrease $Q$ by one, until $Q=r$ or we stop.

To keep track of the remaining graph, we fix at the start of step~\ref{it:equal-draw} the members of $\mathcal T$, the sets $N_G(v)$ with $v\in V(G)$, and the sets $N_{G'}[v]$ and $N_{G'}(v)$ with $v\in V(G')$. A neighborhood of $v$ stays on this list even after $v$ has been drawn. We track two kinds of ratios.
\begin{itemize}[leftmargin=*]
\item For each of these sets, the number of its remaining vertices divided by $Q$.
\item For each $N_{G'}(v)$, the number of ordered edges of $G'$ between its remaining vertices, divided by $Q(Q-1)$.
\end{itemize}

Starting at $Q=Q_0$, we stop if some ratio exceeds its initial value by more than $R^{-10}$. As $k-Q_0\le p$, replacing $Q_0$ by $k$ in the denominators changes each initial ratio by a factor of at most $1+O(R^{-10})$. Each member of $\mathcal T$ and each $N_G(v)$ has at most $2K\le3k$ vertices, so until we stop it has at most $4Q$ remaining vertices. Similarly, by~\eqref{eq:afterclique}, until we stop each closed neighborhood in $G'$ has at most $(1+2R^{-6})Q$ remaining vertices, and the remaining vertices of each $N_{G'}(v)$ span at most $(1-3/(4R))Q^2$ ordered edges. A clique of order at least $(1-1/(8R))Q$ would violate the last bound in the neighborhood of one of its vertices, since $Q\ge r\ge R^{10}$. Hence Lemma~\ref{lem:draw} applies, and so does Lemma~\ref{lem:singledraw} with $P=Q$.

We freeze the ratios when we stop, so that each is a martingale. Indeed, given the past at a step where we draw, a remaining vertex survives the decrease of $Q$ by one with probability $(Q-1)/Q$, and, as the drawn set is independent, an edge survives with probability
\[
              1-\frac2Q=\frac{(Q-1)(Q-2)}{Q(Q-1)} ,
\]
and these are exactly the factors by which $Q$ and $Q(Q-1)$ change.

Each increment of a ratio is $O(\ell/Q)$, also at the step at which we stop. Indeed, each set loses at most $\ell$ vertices and $O(\ell Q)$ ordered edges, as each drawn vertex has $O(Q)$ remaining neighbors, and the denominators change by a factor $1-O(1/Q)$. The squares of these bounds sum to $O(\ell^2/r)$, as $\sum_{Q>r}Q^{-2}\le1/r$. Hence, by Azuma's inequality, a given ratio exceeds its initial value by more than $R^{-10}$ at a given time with probability at most
\[
              \exp(-\Omega(R^{-20}r/\ell^2))\le\exp(-\Omega(k/R^{42})).
\]
There are $k^{O(1)}$ ratios and times, since $s\le4k^2$. Thus, for every outcome of step~\ref{it:equal-reserve} after which we continue, the probability of stopping in step~\ref{it:equal-draw} is $o(\exp(-2K/s^{12}))$.

By~\eqref{eq:norejection}, we can fix an outcome in which all draws pass, no vertex has more than $s^{-8}K$ failures and we do not stop.

Step~\ref{it:equal-finish} then gives $k$ independent $\ell$-sets. Deleting the new vertices gives the prescribed frequent sizes. Conditions (i) and (ii) of Section~\ref{subsec:palettes} now hold, and we assign the frequent colors as shown there. This proves Lemma~\ref{lem:palettes}.

\subsection{Proof of Lemma~\ref{lem:draw}}\label{subsec:drawproof}
\begin{proof}
We construct the draw by induction on the number $j$ of places still to fill. With $j$ places to fill and any set of $m$ available vertices, where $m$ is prescribed below, we want an independent $j$-set that contains each available vertex with probability exactly $j/m$ and, while $j'\ge3$ places remain, chooses each vertex next with probability at most $2/(j'Q)$. For $j=2$ Hall's theorem gives this. For $j\ge3$, we fix a set $Z$ of $h$ vertices, the number removed after the first choice, and avoid $Z$ in the first choice. We will arrange that the final probabilities are at most $j/m$ on $Z$ and at least $j/m$ elsewhere. The freedom to do this for \emph{any} $Z$ of size $h$ will give equality everywhere by taking a mixture.

\parhead{How many vertices to remove.}
We prescribe how many vertices to remove after each choice, independently of the choice. This number must cover the chosen vertex and its neighbors, at most $h_0=\lceil(1+2R^{-6})Q\rceil$ vertices, with some room to adjust the probabilities. We start with $m=\ell Q$ and $j=\ell$, and write $u=m/j$. At a step with $j\ge3$, we remove $h=h_0+\lceil 2(h_0-u)\rceil$ vertices in all, so that the next step has $u'=(m-h)/(j-1)$ in place of $u$. Initially $u=Q\le h_0$. As $h-u\le3(h_0-u)+1$, we have
\[
 u-u'=\frac{h-u}{j-1}\ge0,\qquad
 h_0-u'+1\le (h_0-u+1)\left(1+\frac{3}{j-1}\right).
\]
The product of these factors over $j$ from $\ell$ down to $3$ is $O(\ell^3)$. As $h_0-Q+1=O(R^{-6}Q)$ and $\ell\le R$, we obtain $0\le h_0-u=O(\ell^3)(h_0-Q+1)=O(R^{-3}Q)$ at every step, including $j=2$. In particular $u,h=(1+O(R^{-3}))Q$, and $m-h\ge jQ/2$ when $j\ge3$.

The extra removals give the inequality
\begin{equation}\label{eq:stepdraw}
                         \frac {h_0}{u'}\le\frac h u ,
\end{equation}
which will compensate for the increase of the target probability from $1/u$ to $1/u'$ at the next step. Indeed, $h-h_0\ge2(h_0-u)$ implies $h-u\le3(h-h_0)/2$, so $u-u'\le3(h-h_0)/4$ as $j\ge3$. As $h/u\le4/3$, we obtain $h(u-u')\le u(h-h_0)$, that is,~\eqref{eq:stepdraw}.

\parhead{The last two choices.}
Let $W$ be an available set of size $m=2u$. By the bound on $h_0-u$, each vertex of $W$ is nonadjacent to at least $2u-h_0>\omega(G)$ other vertices of $W$. Let $J$ be the complement of $G[W]$. By Hall's theorem, applied to two copies of $W$, there is a bijection $\varphi\colon W\to W$ with $v\varphi(v)\in E(J)$ for every $v\in W$. Indeed, let $S\subseteq W$. The set $S\setminus N_J(S)$ is independent in $J$, so it has at most $\omega(G)$ vertices. If it is empty, then $S\subseteq N_J(S)$. Otherwise all $J$-neighbors of one of its vertices lie in $N_J(S)\setminus S$, so
\[
         |N_J(S)\setminus S|>\omega(G)\ge |S\setminus N_J(S)|.
\]
In either case $|N_J(S)|\ge |S|$, even for odd $m$. We choose $v\in W$ uniformly and draw $v$ and then $\varphi(v)$. Each vertex is drawn with probability $2/m$.

\parhead{One more choice.}
Now let $W$ have size $m=ju$ with $j\ge3$, and suppose that we can draw the last $j-1$ vertices as required from any available set of size $m-h$. For each $h$-set $Z\subseteq W$, we first describe a draw from $W$ that gives each vertex of $Z$ probability at most $1/u$ and each other vertex probability at least $1/u$.

We choose $v$ uniformly from $W\setminus Z$ and draw it. We then remove from $W$ the closed neighborhood of $v$ and a uniform $(h-h_0)$-subset of $Z$, at most $h$ vertices in all, and further vertices of $Z$ until exactly $h$ vertices are removed. We draw the other $j-1$ vertices from the remaining $m-h$ vertices by the induction hypothesis. The vertices drawn form an independent set. Each vertex is drawn first with probability at most $1/(m-h)\le 2/(jQ)$. For a later choice the bound follows from the induction hypothesis, and averaging over the remaining sets given the earlier choices preserves it.

Let $p_x$ be the probability that $x$ is drawn. A vertex of $Z$ is not drawn first, and it lies outside the uniform $(h-h_0)$-subset of $Z$ with probability $h_0/h$. Hence it remains after the removal with probability at most $h_0/h$, and~\eqref{eq:stepdraw} implies
\[
                    p_x\le \frac{h_0}{hu'}\le \frac1u \qquad(x\in Z).
\]
A vertex $x\notin Z$ is drawn first with probability $1/(m-h)$, and it is removed only if $v$ is one of the at most $h_0$ vertices of $N_G[x]$. Using $m-h=(j-1)u'$ and~\eqref{eq:stepdraw}, we obtain
\[
 p_x\ge\frac1{m-h}+\frac{1-h_0/(m-h)}{u'}
            =\frac{j-h_0/u'}{m-h}\ge\frac1u
             \qquad(x\notin Z).
\]

\parhead{Equalizing the probabilities.}
A mixture of these draws over several sets $Z$ still satisfies the conditional bound, since given any earlier choices of positive probability, the law of the next vertex is a mixture of the corresponding conditional laws. Hence it suffices that the convex hull of the vectors $(p_x)_{x\in W}$, one for each $Z$, contains the constant vector with entries $1/u$. Otherwise a separating hyperplane gives coefficients $c_x$ with
\[
            \sum_{x\in W}c_x(p_x-1/u)<0\qquad\text{for every }Z .
\]
Let $Z$ consist of $h$ vertices with the smallest coefficients. As $\sum_x p_x=j=m/u$, adding a constant to all coefficients does not change the sum, so we may assume that the coefficients are nonpositive on $Z$ and nonnegative outside $Z$. Then every term is nonnegative, a contradiction. This completes the induction. At the start $u=Q$, which gives $\Pr(v\in I)=1/Q$.
\end{proof}

\section{Concluding remarks}\label{sec:conclusion}

\subsection{The threshold for every order}\label{subsec:calculation}
For fixed $d\ge\max\{1,\lceil\sqrt{n_0}\rceil\}$, the condition $db\le(1-\eps)n$ guarantees a packing for every $b\ge d$ and every $n$ exactly when $\eps>\eps_d$, where
\[
                       \eps_d=\frac{2d-1}{d^2+2d-1}
\]
and $\eps$ is again the parameter $0<\eps<1$ of Corollary~\ref{rem:threshold}. The same calculation gives the stated bounds on $d_0(\eps)$. Suppose $b\ge d\ge1$ and $db\le(1-\eps)n$. If $(d+1)(b+1)>n+1$, then $n\le db+d+b-1$ by integrality, whence
\begin{equation}\label{eq:chain}
   \frac{\eps}{1-\eps}
      \le\frac{n-db}{db}
      \le\frac1d+\frac{d-1}{db}
      \le\frac{2d-1}{d^2}
      =1-\Bigl(1-\frac1d\Bigr)^2 .
\end{equation}
The clique example with $b=d$ has $n=d^2+2d-1$ and attains equality in the last two inequalities.

The two ends of~\eqref{eq:chain} agree at $\eps=\eps_d$. For $\eps>\eps_d$ and $db\le(1-\eps)n$, the inequalities in~\eqref{eq:chain} cannot all hold, so $(d+1)(b+1)\le n+1$. As $n\ge db\ge d^2\ge n_0$, Theorem~\ref{thm:main} gives a packing for every $b\ge d$ and every such $n$. The clique example with $b=d$ satisfies $db=(1-\eps_d)n$ and does not pack, so for $0<\eps\le\eps_d$ the condition $db\le(1-\eps)n$ does not guarantee a packing. As $d\to\infty$, we have $\eps_d=(2+o(1))/d$.

\begin{proof}[Proof of Corollary~\ref{rem:threshold}]
The case $\eps>1/2$ and the lower bound $d_0(\eps)\ge r$ were shown after the statement of Corollary~\ref{rem:threshold}. Let $0<\eps\le1/2$. The last expression in~\eqref{eq:chain} decreases strictly for real $d\ge1$ and equals $\eps/(1-\eps)$ at $d=x<r$. Hence $d\ge r$ rules out~\eqref{eq:chain}, so $(d+1)(b+1)\le n+1$. If also $d\ge\lceil\sqrt{n_0}\rceil$, then $n\ge db\ge n_0$ and Theorem~\ref{thm:main} applies. Finally, $\eps=(2x-1)/(x^2+2x-1)$ gives
\[
                      2/\eps=x+5/2+1/(4x-2).
\]
Hence $r=2/\eps+O(1)$, and in particular $r\to\infty$ as $\eps\to0$, giving both assertions for small $\eps$.
\end{proof}

Any counterexample to the conjecture has both $n<n_0$ and $d\le s_0$, with $s_0$ and $n_0$ as in the proof of Theorem~\ref{thm:main}. Indeed, for $d>s_0$ the argument of Section~\ref{subsec:cases} works for every $n$, and only the appeal to Kim and Liu~\cite[Theorem~1.3]{KL} for $d\le s_0$ requires large order. If the conjecture holds for every $n$, then $d_0(\eps)=r$ throughout $0<\eps\le1/2$. For this it suffices that Theorem~\ref{thm:main} holds with $n_0\le4$, since then $\lceil\sqrt{n_0}\rceil\le2\le r$.

\subsection{How many neighborhoods can be far from complete?}\label{subsec:further}
The clique example with $b=d$ shows that $\delta=\delta(d)$ must exceed $1/d$ in~\ref{it:one}, and in~\ref{it:both} if the same $\delta$ is used in $L_\delta$ and in the lower bound $\delta n$. Indeed, its clique vertices have $t_G(v)=d(d-1)$, so for $0<\delta\le1/d$ both sets $L_\delta$ contain all vertices, yet $db<n$ and the graphs do not pack. How small can $\delta(d)$ be?

For one of the two graphs, the proof bounds the number of vertices in $L_\eta$ for every fixed $0<\eta<1$. Suppose that $db\le n$, the graphs do not pack and $d$ is large, and name the graphs as in Lemma~\ref{lem:obstruction}. The proof of Theorem~\ref{thm:stability} shows that $\bar t_H>(1-\delta^2)\Delta(H)^2$ with $\delta=d^{-1/100000}$, and hence
\[
      \eta |L_\eta(H)|\le\sum_{x\in V(H)}\left(1-\frac{t_H(x)}{\Delta(H)^2}\right)
                         <\delta^2 n .
\]
Moreover, the proof shows that disjoint nearly complete parts cover more than $(1-\delta)n$ vertices of $H$. Indeed, we take $s=d+1$ and $\eps$ as in~\eqref{eq:parameters} and apply Lemma~\ref{lem:parts} to $H$ with $\gamma=2\delta\le\eps^{100}$. By~\ref{it:part-disjoint}, every vertex $v$ outside the parts has $r(v)\ge2\delta$, so $t_H(v)\le(1-2\delta)B^2\le(1-\delta)(B-1)^2$ for $B=\Delta(H)+1\ge2/\delta$. Hence $v\in L_\delta(H)$.

Can the bound $\min\{|L_\eta(H)|,|L_\eta(F)|\}<\delta^2n/\eta$ be improved to $O_\eta(n/d)$? In the clique example with $b=d>1/\eta$ both sets consist of the $d-1=\Theta(n/d)$ isolated vertices.

In the other graph, almost all vertices can lie in $L_\eta$. Indeed, for $m\ge d$, let $H$ consist of $m$ disjoint copies of $K_{d+1}$, and let $F$ consist of a copy of $K_{m+1}$ and isolated vertices, where both graphs have $n=m(d+1)$ vertices. Then $db=dm<n$, and $H$ and $F$ do not pack, since $H$ has no independent set of size $m+1$. The set $L_\eta(F)$ contains all isolated vertices of $F$, and hence all but at most $m+1\le2n/(d+1)$ vertices of $F$. Thus, for large $d$, condition~\ref{it:both} does not guarantee a packing if we require the lower bound $\delta n$ for only one of the two graphs.

Finally, let $0<\eta\le1$ be fixed and suppose that $L_\eta(G)=V(G)$ for one of the two graphs $G$. How large can $db$ be while a packing is still guaranteed? If $\eta=1$, that is, if $G$ is triangle-free, and $d\ge2$, then the answer is $\Theta(n\log d)$ by Kang, Kim and Zhang~\cite[Theorems~1.2 and~1.3]{KKZ}. For every fixed $0<\eta<1$, the answer is $\Theta_\eta(n)$ if $d$ is sufficiently large in terms of $\eta$. Indeed, $db\le n$ suffices by~\ref{it:one}, and a result announced by Wu and Peng~\cite[Proposition~A.1(ii)]{WP} implies that even $db\le(1+c)n$ suffices for some $c=c(\eta)>0$. On the other hand, $db\le Cn$ does not suffice for $C=(1-\eta)^{-1/2}$. To see this, let $m\ge2$ and $k=\lceil(C-1)(m-1)\rceil$, let $G$ be the Cartesian product of $K_m$ and $K_{k,k}$, and let $F$ consist of a copy of $K_{2k+1}$ and isolated vertices, where both graphs have $n=2km$ vertices. Then $C(m-1)\le\Delta(G)=m-1+k<Cm$, and the neighborhood of every vertex $v$ of $G$ induces a copy of $K_{m-1}$ and $k$ isolated vertices. Hence $t_G(v)=(m-1)(m-2)\le(1-\eta)\Delta(G)^2$, so $L_\eta(G)=V(G)$. As $V(G)$ is the union of the vertex sets of $2k$ copies of $K_m$, the graph $G$ has no independent set of size $2k+1$, so $G$ and $F$ do not pack. However, $\Delta(G)\Delta(F)=2k(m-1+k)<Cn$, and $\Delta(G),\Delta(F)\to\infty$ as $m\to\infty$.

\subsection{Why divide into blocks?}
Can one drop the bound $\mu(\I(e)\cap B)\le q^{100}$ for each array $B$ in~\ref{it:array-inc}, which bounds $\mu$ of the entries of one array incompatible with $e$, if the bounds on $\Lambda_e$ are strong enough? Even $\Lambda_e=0$ everywhere does not suffice. Consider one array of large order $s$ with all entries allowed, $\mathcal T=\varnothing$ and $\zeta=\zeta'=(\log s)^{-2}$, so that $q^{-100}=(\log s)^{1000}\le s$. Let two entries be incompatible precisely if they lie in different columns and one lies in the first row and the other in the second. Then $\mu(\I(e))\le1-1/s$ and $\Lambda_e=0$, since $\I(e)$ lies on one line. Yet every set with exactly one entry on each line contains two incompatible entries, namely those in the first two rows.

For comparison, let $d$ be even and let both graphs be the union of $d/2$ disjoint copies of $K_{d,d}$. In the full matrix of order $n=d^2$, again $\Lambda_e=0$, as $K_{d,d}$ is triangle-free, but now $\I(e)$ is a $d$ by $d$ rectangle with $\mu(\I(e))=1$. The graphs pack by~\ref{it:one} for large $d$. The blocks of Section~\ref{subsec:graphsproof} ensure the second bound in~\ref{it:array-inc}, so the entries of such a rectangle in each array have total $\mu$ at most $q^{100}$.

\parhead{Use of AI tools.} The authors made substantial use of ChatGPT (OpenAI) and Claude (Anthropic) in developing the arguments and preparing the text and figures of this paper. All 23 numbered results of this paper have been formally verified in Lean~4. The formalization was carried out using Codex (OpenAI) and can be found in~\cite{KanLean}. The authors take full responsibility for the content of the paper.

\end{document}